\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs,tikz,needspace}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{143B5B}
\definecolor{accent}{HTML}{006964}
\definecolor{warm}{HTML}{A8481A}
\definecolor{quiet}{HTML}{556476}
\definecolor{pale}{HTML}{E8F4F1}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=ink,bookmarksnumbered=true]{hyperref}
\tikzset{
 dot/.style={circle,draw=ink,fill=white,inner sep=0pt,minimum size=5.5pt},
 piece/.style={rectangle,draw=accent,fill=pale,inner sep=0pt,minimum size=8pt},
 sel/.style={circle,fill=accent,draw=accent,text=white,font=\sffamily\scriptsize\bfseries,inner sep=0pt,minimum size=12pt},
 mainline/.style={draw=ink,line width=.85pt},
 pin/.style={draw=warm,densely dashed,line width=.9pt},
 txt/.style={font=\small\sffamily,text=ink},
 desc/.style={font=\sffamily\footnotesize,text=ink}}
\hypersetup{pdftitle={Counting sub-hypergraphs modulo fixed primes},
 pdfsubject={Parameterized counting of unlabelled copies and formal arithmetic circuits},
 pdfkeywords={subgraph counting, hypergraphs, parity, matching-split number,
 vertex cover, submodular width, arithmetic circuits}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Sub}{\operatorname{Sub}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tw}{\operatorname{tw}}
\newcommand{\vc}{\operatorname{vc}}
\newcommand{\subw}{\operatorname{subw}}
\newcommand{\shw}{\mathord{\#}\operatorname{subw}}
\newcommand{\emb}{\operatorname{emb}}
\newcommand{\con}{\operatorname{con}}
\newcommand{\Primal}{\operatorname{P}}
\newcommand{\Poly}{\operatorname{poly}}
\newcommand{\F}{\mathbb F}
\newcommand{\cH}{\mathcal H}
\newcommand{\bk}[1]{\left[ #1 \right]}
\newcommand{\one}{\mathbf 1}
\newcommand{\bd}{\partial}
\newcommand{\tr}[2]{{#1}\langle #2\rangle}
\newcommand{\om}{\omega_p}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\cor}[1]{Corollary~\ref{#1}}
\newcommand{\acts}{\mathcal P}
\newcommand{\faces}{\mathcal S}
\newcommand{\resid}{\mathcal D}
\newcommand{\clk}{K}
\newcommand{\ring}{\mathcal R}
\newcommand{\Zloc}{\mathbb Z_{(2)}}
\newcommand{\MZ}[1]{\mathbb Z/#1\mathbb Z}

\newcommand{\App}[1]{%
  \hyperref[app:#1]{Appendix~#1}}
\newcommand{\finishnote}{%
  \clearpage\phantomsection
  \addcontentsline{toc}{section}{References}
  \bibliographystyle{linkedtitles}
  \bibliography{references}}
\title{Counting sub-hypergraphs modulo fixed primes}
\author{Contributed by Radu Curticapean, with no claim of authorship}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}\LARGE\@title\par\smallskip\normalsize\@author\par\end{center}}
\makeatother
\maketitle
\begin{abstract}
We classify the complexity of counting unlabelled, non-induced copies
of a hypergraph modulo a fixed prime, parameterized by the number
of pattern vertices. At bounded edge size, two deletion numbers
govern the answer. Modulo two, bounded distance to a matching and
isolated vertices in the primal graph gives a fixed-parameter
algorithm. At odd primes the criterion is bounded vertex-cover
number. In each remaining prime case a single instance in either
direction preserves the answer for modular clique counting.
We extend the classification to every fixed integer modulus. For arbitrary edge sizes an integral expansion in orbits of
homomorphisms determines which part of the modulus requires a
clique count. One class is tractable at every prime yet encodes
clique parity modulo four. We also obtain unconditional lower
bounds for formal arithmetic circuits computing copy polynomials.
\end{abstract}

\section{Two tests on the pattern}\label{sec:main}
Counting matchings modulo eight is fixed-parameter tractable (FPT).
Modulo twelve it is equivalent to counting cliques modulo three.
Replace disjoint pairs by disjoint triples and the comparison
is with cliques modulo the full modulus in both cases.

A copy of $H$ in $G$ chooses vertices and whole edges of $G$
forming a hypergraph isomorphic to $H$. Count each choice once
and allow extra host edges. Thus a triangle contains three copies
of a two-edge path, and a single triple contains no ordinary edge.
Write $\Sub(H,G)$ for the count. All hypergraphs are finite and simple with nonempty edges. We allow
singletons, nested edges, isolates and disconnected patterns. The
rank is the maximum edge size, zero for an edgeless pattern.

In the \emph{primal graph} $\Primal(H)$ join vertices that share a hyperedge.
Write $s_2$ for the fewest vertices whose deletion leaves just
isolated vertices and disjoint pairs, and $s_{\rm odd}$ for the
fewest whose deletion leaves no edges. These are the matching-split
number and the vertex-cover number. Always delete in the primal
graph. Deleting one vertex of a triple leaves an adjacent pair.

\begin{theorem}[Bounded rank]\label{thm:bounded}
Fix $m=2^a u\ge2$ with $u$ odd. On any recursively enumerable
pattern class of bounded edge size, the following table classifies
counting modulo $m$ and formal circuit size over $\mathbb Z/m\mathbb Z$.
\begin{center}
\normalfont\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
On the class & Counting copies & FPT-size circuits\\
\midrule
$s_{\rm odd}$ bounded & FPT & Yes\\
$s_2$ bounded, $s_{\rm odd}$ unbounded & Cliques modulo $u$ & Exactly if $u=1$\\
$s_2$ unbounded & Cliques modulo $m$ & No\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
Each clique entry means equivalence under a constant number of
nonadaptive deterministic FPT queries. Modulo one the answer is
constant. When $m$ is prime and the indicated clique modulus is $m$,
one instance each way preserves the answer. Numerical intractability
requires a hardness assumption for modular clique counting.
The circuit lower bounds are unconditional.

\clearpage
\subsection*{What the classification says}
The two deletion tests tell us which part of the count we can compute
directly. To interpret the clique entries in the table, we specify the
input and what a reduction must preserve.

Both $H$ and $G$ are given by explicit lists. The pattern $H$
is promised to lie in the class. The parameter is $k=|V(H)|$.
An FPT bound for input size $N$ is $f(k)N^{O(1)}$ for computable
$f$. A reduction must also bound the output parameter by a
computable function of the input parameter. Write $\clk_j(X)$
for the number of unordered $j$-cliques in a simple graph $X$,
with parameter $j\ge1$.

For graphs, the parity and odd-prime statements in \thm{thm:bounded}
give the prime cases of Curticapean, Dell and Husfeldt's
Conjecture~14 \cite{cdh}. No closure assumption on the pattern
class is needed. A single input instance suffices in each direction
even when the hard patterns are disconnected. For composite moduli
we compare numerical residues. In the middle row one can compute
the power-of-two part directly and use a clique count for the
odd part. The last row retains both parts.

\paragraph{Previous results.}
For exact graph counts, Curticapean and Marx \cite{cm} obtained the
classification by vertex-cover number. Curticapean, Dell and
Husfeldt \cite[Theorems 1--3]{cdh} proved odd-modulus hardness for
matchings, gave the power-of-two algorithm for bounded matching-split
number and proved parity hardness for paths. Goldberg and Roth
\cite[Theorems 4 and 5]{modsub-gr} classified parity for hereditary
classes and classes of trees. We use the arXiv numbering.
For exact whole-edge hypergraph counting Bressan, Brinkmann, Dell,
Roth and Wellnitz \cite[Main Theorem 1]{bbdrw} give an ETH
classification using the fractional cost of covering a primal
vertex cover. \App{G} relates this cost to modular counting.

\paragraph{Why the prime matters.}
Three disjoint pairs can map onto a triangle or a three-leaf star.
In the expansion used here their coefficients are $-1$ and $2$,
respectively. The star vanishes modulo two and reappears modulo
four. \sect{sec:matching-wire} uses this difference to explain
why changing pairs to triples changes the complexity.

\paragraph{Proof strategy.}
For the upper bounds we place a small invariant set and count
the remaining components by a weighted matching sum.
For the converse we adapt the homomorphism method of
Curticapean, Dell and Marx \cite{cdm}. We first change the basis
so that the coefficients are integers. A term of large width
whose coefficient survives modulo a prime then lets us encode a
clique count on one host. The main structural step is to force
such a term. We sum coefficients over several identifications
of vertices, cancelling unwanted ways to undo the identifications
before choosing a single one. See \sect{sec:monotonicity} and the
\hyperref[proofguide]{proof guide on page~\pageref*{proofguide}}.

\paragraph{AI disclosure.}
AI systems contributed to the mathematical arguments, exposition,
computational checks and proof review. No claim of priority is made.

\clearpage
\subsection*{How large must the circuits be?}\label{sec:arithmetic}
The same deletion numbers also control circuit size. To measure it, we
keep track of which host edges each copy uses.

Give each host edge a variable. The \emph{copy polynomial} is
\[
      P_{H,G}=\sum_{\substack{C\subseteq G\\C\cong H}}
                     \prod_{e\in E(C)}X_e .
\]
Setting every variable to one recovers $\Sub(H,G)$.

Let $A$ be a field or $\mathbb Z/m\mathbb Z$. Use binary $+,-,\times$
gates with arbitrary constants in $A$, unrestricted depth and reuse. Equality
is coefficientwise. For each fixed pattern let $C_A(H,n)$ be the
maximum, over hosts of at most $n$ vertices, of the minimum number
of operations computing $P_{H,G}$. Put
\[
      \alpha_A(H)=\liminf_{n\to\infty}\log_n(2+C_A(H,n)).
\]
For $\alpha_A^{\rm list}$ instead bound $N=|V(G)|+|E(G)|$ by $n$.
The list of possible edges is fixed and only their weights vary.
Discard host edges of sizes absent from $H$, since their variables
never occur. At bounded rank the two size measures are then
polynomially related.
At growing rank even a single edge of size $r$ can require
$\Omega_r(n^r)$ inputs on the complete host.

\begin{theorem}[Circuit exponents]\label{thm:circuit}
Use $s_A=s_2$ in characteristic two and over $\mathbb Z/2^a\mathbb Z$,
and $s_A=s_{\rm odd}$ otherwise. At rank at most $R$ there are
$c_R,\delta_R>0$ such that for every pattern with an edge,
\[
 c_R\big(\log(2+s_A(H))\big)^{\delta_R}
 \ \le\ \alpha_A^{\rm list}(H)
 \ \le\ \alpha_A(H)
 \ \le\ 3s_A(H)+O_A(1).
\]
The upper bound gives circuits of size $f_A(k)n^{3s_A(H)+O_A(1)}$.
\end{theorem}

For $t$ disjoint triples the list exponent is at least
$\Omega(\sqrt t)$ over every such $A$. For $t$ disjoint pairs
this holds over $\mathbb Z/12\mathbb Z$ but the exponent stays
bounded over $\mathbb Z/8\mathbb Z$. Section~\ref{sec:matching-wire}
explains both estimates with the same cubic graph. The bounds
concern formal polynomials. For example, on Boolean inputs a
circuit could replace $X$ by $X^2$.

\paragraph{Isolates and rank.}
Removing all $b$ isolates to get $H'$ gives
$P_{H,G}=\binom{n-|V(H')|}{b}P_{H',G}$ on $n\ge|V(H')|$ vertices.
For a fixed signed reduction in the other direction, adjoin $b$
fresh isolated vertices and require all of them by inclusion--exclusion.
They must be the $b$ isolates, so with $I_i$ the edgeless graph
of order $i$ we get
\[
 P_{H',G}=\sum_{i=0}^b(-1)^{b-i}\binom bi P_{H,G\sqcup I_i}.
\]
For a single numerical query modulo $m$, return zero directly
if $n<|V(H')|$. Otherwise pad until $n-|V(H')|\equiv b\bmod mb!$,
making the binomial factor one modulo $m$. This costs $O_{H,m}(1)$
vertices.

Every variable of size $\operatorname{rank}(H)$ occurs in $P_{H',G}$
on large complete hosts with some coefficient-one monomial. A binary
circuit of size $S$ depends on at most $S+1$ inputs. This gives
$\alpha_A\ge\operatorname{rank}(H)$ and, on disjoint copies of
$H'$, a list exponent of at least one whenever $H$ has an edge.

With growing rank even a class that is easy at every prime may
require large circuits modulo four (\thm{thm:separation}).
The list bound matters here because a complete host may have many
more edges than vertices.

\clearpage
\section{One algorithm for counts and polynomials}\label{sec:small-circuits}
\paragraph{Place a small set.}
Average the indicator of an optimal deletion set over $\Aut(H)$.
For vertex cover keep vertices of average at least $1/2$.
For matching-split deletion use $1/3$. Every primal edge in the
first case, or three-vertex path in the second, is still hit.
This gives an invariant set $D$ of size at most $2s_{\rm odd}$
or $3s_2$, respectively.

Take one representative per orbit of injections of $D$ into $G$
under the induced group on $D$. Multiply the weights of edges
inside $D$, using zero for missing edges. Every remaining edge
touches just one residual component. The component and its
edges to the named vertices in $D$ determine its type.

\paragraph{Fill in the components.}
Give each type a marker. At an unused host vertex $i$ let $a_i$
sum, over singleton types, the marker times the product of the
required edge weights. Define $W_{ij}$ for pair types similarly,
counting both orientations exactly when exchanging endpoints
changes the required edges. Extract the coefficient with the
prescribed type multiplicities in
\[
      \sum_{M\ {\rm matching}}\prod_{ij\in M}W_{ij}
                             \prod_{i\notin V(M)}(1+a_i).
\]
Each term chooses literal components. The injections of $D$ in
a given copy form one orbit. Thus summing the weighted coefficients
over representatives gives $P_{H,G}$ without division.

For a vertex cover only the empty matching occurs. Otherwise work
modulo $2^a$, taking $a=1$ also in characteristic two. Truncate
marker degrees above $k$. Factor out $\prod_i(1+a_i)$ and use
pair weights $B_{ij}=W_{ij}/((1+a_i)(1+a_j))$. The inverses are
finite geometric series.

\paragraph{Remove Pfaffian signs.}
Order the unused vertices, padding to even order with a dummy
of zero pair weights. Write $c(M)$ for the number of crossings
in $M$, meaning pairs of edges with alternating endpoints.
Lieb's identity \cite{lieb68}, in the form of
\cite[Theorem 2.7]{gjl}, gives the signed sum below.
Compare Iwata \cite{iwata-matching-pfaffian} for outerplanar graphs.
\[
   \sum_M (-1)^{c(M)}\prod_{ij\in M}B_{ij}=\operatorname{Pf}(T),
       \qquad T_{ij}=1+(-1)^{j-i-1}B_{ij}\quad(i<j),
\]
with $T$ alternating. Indeed the constant matrix on any even
remaining set has Pfaffian one by first-row expansion. Moving
the marked endpoints to the front in order has sign
$\prod_{ij\in M}(-1)^{j-i-1}$, cancelling the entry signs and
leaving the crossing sign. Paired row and column elimination
takes $O(n^3)$ operations. Each pivot has constant term one, since
the constant matrix stays all ones above the diagonal.

Multiply each signed term by a second copy of its sign,
\[
    (-1)^{c(M)}=\sum_{S\subseteq\{\text{crossings of }M\}}(-2)^{|S|}.
\]
Only $|S|<a$ matters. Enumerate these $O_a(n^{4(a-1)})$ choices.
Skip those whose union $J$ is not a matching. To sum the signed
terms containing $J$, multiply $(-1)^{c(J)}\prod_{ij\in J} B_{ij}$
by the Pfaffian on the remaining vertices. Negate each remaining
weight once per crossing with $J$ and renumber in order.
Marker operations cost $f(k)$ each. Including the placements gives
the stated upper bound. Set weights to one for numerical counts.

\clearpage

\section{Which part of a residue needs a clique count?}\label{sec:upper}
When rank grows, the two deletion numbers can miss the effect of
a single extra prime digit. We give one test for every modulus.
The test separates an integer calculation on the pattern from a
width calculation on its images.

\paragraph{Compute the coefficients over the integers.}
A strong map sends each edge bijectively onto a host edge.
Its image keeps the vertices and edges used, suppressing duplicates.
Use one representative of every strong image of $H$, including $H$.
Let $M(F,B)$ count strong maps from $F$ onto all vertices and edges
of $B$, up to precomposition by $\Aut(F)$. In increasing vertex
order $M$ is unit lower triangular, since an onto map of equal
orders is an isomorphism. If $O_F(G)$ counts orbits of all strong
maps under $\Aut(F)$, grouping by the literal image gives
\[
      O_F(G)=\sum_B M(F,B)\Sub(B,G).
\]
Inverting yields the identity we use throughout,
\begin{equation}\label{eq:test-row}
       \Sub(H,G)=\sum_F c_H(F)O_F(G),
       \qquad c_H(F)=M^{-1}(H,F)\in\mathbb Z .
\end{equation}
Section~\ref{sec:monotonicity} explains why this change of basis matters for extraction.

\paragraph{Measure the images that survive.}
A bramble consists of nonempty connected vertex sets in the primal
graph, pairwise touching by intersection or adjacency. Pack them
with nonnegative weights. The total weight of members meeting
each hyperedge is at most one. For width only, add all singleton
edges as guards. The maximum total weight is the clique embedding
power $\emb(F)$ \cite{fkz,lanzinger}, zero for the empty pattern.
For $d\ge1$ set
\begin{equation}\label{eq:omega}
       \omega_d(H)=\max_{F:\,d\nmid c_H(F)}\emb(F),
                  \qquad \max\varnothing=0 .
\end{equation}
Enumerating images and solving finite linear programs computes
this number. For a class, boundedness means one bound for all its
members. Since $\omega_{\operatorname{lcm}(d,e)}=\max(\omega_d,\omega_e)$,
there is a largest divisor $L$ of $m$ of bounded width on the class.
No algorithm for deciding this property from an enumerator is assumed.

\begin{theorem}[All ranks]\label{thm:main}
Fix $m\ge2$. On every recursively enumerable class, counting copies modulo $m$
is equivalent to counting cliques modulo $D=m/L$ under a constant
number of nonadaptive FPT queries. In particular it is FPT for $L=m$.
In the forward direction one computes an offset $E$ and one instance
$(X,j)$ with
\begin{equation}\label{eq:offset}
                \Sub(H,G)\equiv E+L\clk_j(X)\pmod m .
\end{equation}
Conversely, for each prime $p\mid D$ one can construct from $(X,j)$
a pattern in the class and one ordinary host satisfying
\begin{equation}\label{eq:top}
                \Sub(H,G)\equiv (m/p)\clk_j(X)\pmod m .
\end{equation}
The host uses only edge sizes of $H$.
\end{theorem}

\paragraph{Example.}
To see the effect on one pattern, thicken every edge of a
four-vertex path by the same fifth vertex. The images are the
thickened single edge, two-edge path, triangle and original
pattern. In this order one obtains
\[
  M=\begin{pmatrix}
  1&0&0&0\\ 3&1&0&0\\ 0&0&1&0\\
  3&4&3&1
  \end{pmatrix},
  \qquad
  c_H=(9,-4,-3,1).
\]
The thickened triangle has embedding power $3/2$. Give each
noncentral singleton weight $1/2$. Conversely half of each
edge covers all vertices. The other three have power one
by decompositions into their edges. Thus $\omega_3(H)=1$ and
$\omega_9(H)=3/2$.
The triangle coefficient $-3$ disappears modulo three and returns
modulo nine. Section~\ref{sec:circuit-digits} turns this finite effect
into a separation on a class.

\paragraph{From copies to cliques.}
For each $F$ with $L\nmid c_H(F)$, compute $O_F(G)$ exactly.
Here we use the first technical input, proved in \App{A}.
At bounded embedding power one can count full assignments to
explicit tables in FPT time. A table lists allowed tuples for
one edge, with one domain per vertex. A strong map is an assignment
when the table lists every ordering of each host edge of the
right size. Burnside's formula averages these counts over the
patterns obtained by collapsing cycles of one automorphism.
A cycle meeting an edge twice gives zero. Otherwise the quotient
still has bounded power, by the projection argument in \App{A}.
Divide exactly before reducing. The sum of the computed terms
is $E$.

For the other terms factor out $L$ over the integers and substitute
the formula for $O_F$ in copies. To encode $\Sub(B,G)$, take each
distinct labelling of the edge set of $B$ once. A part for each
vertex chooses a host vertex in increasing order and a part for
each edge chooses an ordered host edge. Enforce all comparisons and
agreements pairwise by adjacency. Each copy has one sorted labelling,
so contributes exactly one clique. Pad with singleton parts to a
common positive order, take multiplicities modulo $D$ and sum by
disjoint union. This proves \eqref{eq:offset}. Applied directly to
$H$, the encoding preserves the whole answer at any modulus.

\section{Encoding cliques and circuit variables}\label{sec:table-capacity}
A bramble of large weight lets us store independent choices in small
tables. We will store the vertices of a clique for the counting
reduction, and labels of wires for the circuit bound.

\paragraph{Choose the tables.}
Suppose $\emb(B)\ge2h$ for $h\ge1$. Restrict to a component of
maximum power. Clear denominators in an optimal packing to obtain
$a$ pairwise touching sets with repetitions and at most $d$
meeting any edge, where $a/d=\emb(B)$. Choose $h$ distinct
edges, each with its own $s=\lceil d/2\rceil$ occurrences meeting it.
Indeed, after each choice remove all occurrences meeting that
edge. Before each choice more than $a/2$ remain, so some edge
meets more than $d/2$ of them by optimality. A guard may be
replaced by an actual edge containing its vertex. The component
has at least two vertices.

A digit stored on a connected set is assigned at each vertex
of that set. List only tuples giving consistent values to shared
digits. Connectivity enforces one global value per digit. The
union of any subfamily of our sets is connected because they
touch pairwise.

\paragraph{From cliques to copies.}
For a prime $p\mid D$, let $p^a$ be its full power in $m$.
Then $\omega_{p^a}$ is unbounded, by maximality of $L$.
We use the following extraction result proved in \App{B}.
From the class one can effectively select $H$ and a connected
table pattern $B$ of arbitrarily large embedding power such that
a table instance with $z$ assignments gives a single host $G$ with
\[
                        \Sub(H,G)\equiv(m/p)z\pmod m .
\]
This construction takes FPT time and uses only edge sizes of $H$.
The subtlety is that disconnected copies can span host summands.
Recording the counts of all submultisets of the components of
$H$ in one polynomial makes disjoint union into multiplication.
Two systems of incidence constraints then isolate a factor whose
deviation from one has square zero. Repetition becomes linear in
$z$, even at full precision $p^a$.

Take $h=\binom j2$ and use one selected edge for each pair of
positions of a clique \cite[Lemma 6.1]{lanzinger}. Encode a vertex
of an $n$-vertex graph in $s$ digits of base
$\max(2,\lceil n^{1/s}\rceil)$. For the pair $i,i'$ store digit
$r$ of both numbers on its $r$th occurrence, using the same
digit wherever that position occurs. The selected edge reads
both numbers and tests range, increasing order and adjacency.
Each scope sees at most $2d$ digits, so each table has
$O_B((1+n)^4)$ rows. Assignments are in bijection with unordered
cliques, proving \eqref{eq:top}. For $j=1$ count the edges of a
star with $n$ leaves instead.

\begin{lemma}[Recovering prime digits]\label{lem:digit}
One can represent $\binom{\clk_j(X)}{b}$ by a clique count in
FPT time in $(j,b)$. Sums and products of a parameter-bounded
number of such counts are also possible.
\end{lemma}
\begin{proof}
Use $b$ rows of $j$ parts each, with each row an increasing clique.
Order consecutive rows lexicographically by guessing their first
different position, enforcing equality before it and strict
increase there. These are pairwise tests. Every increasing list
chooses the guesses uniquely. Sum by padding and disjoint union,
and multiply by joining partite graphs on separate parts.
A singleton part represents one.
\end{proof}
To finish \thm{thm:main}, let $z=\clk_j(X)$. For each prime
power $p^r$ exactly dividing $D$, apply \eqref{eq:top} to the
clique instances for $\binom{z}{p^i}$, $0\le i<r$. Dividing each
integer reply in $[0,m)$ by $m/p$ gives the corresponding residue
modulo $p$. By Lucas's congruence these are the base-$p$ digits of $z$,
as one sees by expanding $(1+T)^z$ in $\F_p[T]$.
For this use of digits in counting complexity see \cite{beigel-gill}. The Chinese remainder
theorem recovers $z\bmod D$. Only the fixed modulus determines the
number of requests. At a prime \eqref{eq:top} already preserves
the answer.

\paragraph{An example modulo twelve.}
If the largest bounded divisor is six, compute the offset and
ask for clique parity. In the reverse direction a single copy
count returns either zero or six modulo twelve. If the largest
bounded divisor is four, the query is instead modulo three and
the possible returns are zero, four and eight. The patterns in
\sect{sec:circuit-digits} illustrate both cases.

\clearpage
\subsection*{From tables to circuits}
To turn the table construction into a circuit lower bound, we choose
tables that force two occurrences of each label to agree.

Give each allowed tuple its own variable. The assignment polynomial
is the sum over solutions of the product of their table entries.
We use a family of these polynomials built from equality constraints.
For a simple graph $J$ on $h\ge2$ nonisolated vertices put
\[
     Z_{J,q}=\sum_{\sigma:E(J)\to[q]}
                       \prod_{i=1}^{h} Y_{i,\sigma|_{\partial_J i}},
\]
where $\partial_J i$ denotes its incident edges in a fixed order.
The coefficient tensor has a leg for each oriented end of an edge.
It is a product of equality wires, each requiring the two labels on
one edge to agree. For $S\subseteq V(J)$ let $b_i(S)$ count the
edges incident to $i$ crossing from $S$ to its complement. Put
\[
     \lambda(J)=\min_{h/3\le |S|\le 2h/3}
                        \left(\tfrac12\sum_i b_i(S)^2\right)^{1/2}.
\]
We need a version of the wire bound that also works for a
coefficient divisible by the residue characteristic.

\begin{lemma}[Nonzero multiples]\label{lem:scaled-wire}
Fix $0\ne c\in A$. For $q=2^l$ the minimum size of a circuit
computing $cZ_{J,q}$ is at least
$q^{\lambda(J)-o(1)}$ as $l\to\infty$ at fixed $J,A,c$.
In particular $\lambda(K_h)\ge h^{3/2}/3$.
\end{lemma}
The proof in \App{C} uses the balanced product decomposition
of \cite{anthropic} and Euclidean tensor prices \cite{euclid}.
For a nonunit multiplier, reducing modulo a prime could erase
the target. Instead lift the circuit to the integers and take
the coefficient array of degree one in each variable block.
At a prime power where the multiplier survives, remove its common
prime factor from the array and normalize the unit part. The
result agrees with the wire tensor modulo the prime. Arithmetic
tensor geometry \cite{modsub-atg} gives the required lower bound
for this integral lift.

\begin{lemma}[Packing wires]\label{lem:capacity}
Suppose a fixed nonzero multiple of the assignment polynomial
on $B$ is a fixed linear combination of copy polynomials of $H$
with constants or variables substituted for edge weights. If
host size is linear in the number of domain values and listed
tuples, the corresponding copy exponent satisfies
\[
       \alpha\ \ge\ h^{3/2}/(6(h-1))
                 \qquad(2\le h\le\emb(B)/2).
\]
Here size can count vertices or the whole list.
\end{lemma}
\begin{proof}
Use one selected edge for each vertex of $K_h$. A wire label is
$s$ digits in base $2^l$, so $q=2^{ls}$. Store digit $r$ on the
union of the $r$th occurrences for the two ends of the wire.
The selected edge for $i$ reads every incident label and supplies
$Y_{i,\cdot}$. Give the other tables weight one. Use unique
assignments on unused components. This gives exactly $Z_{K_h,q}$.

Each scope sees at most $d(h-1)$ digits, hence the input size is
$O_B(q^{2(h-1)})$. Apply \lem{lem:scaled-wire}. Successive size
bounds have bounded ratio at fixed $B,h$, so monotonicity gives
the lower limit. The argument still works if forming substituted
weights costs at most the order of the available circuit size.
\end{proof}

\clearpage
\subsection*{Finishing the bounded-rank classification}
Both lower bounds need a wide table pattern whose coefficient
survives modulo $p$. Set $s_p=s_{\rm odd}$ for odd $p$. At fixed rank
$R\ge2$, \App{D} shows that unbounded $s_p$ forces unbounded
$\omega_p$. If $s_p(H)>2^{(w+2)^{C_R}}$ for an integer $w\ge1$,
it also gives a pattern $B$ of rank at most $R$ with $\tw(B)>w$
for the vertex version of \lem{lem:capacity}. Its multiplier
survives in characteristics $p$ and zero.

To control cancellation we sum the integer coefficients over
several identifications.
For three vertices, the three pairwise identifications and the
identification of all three give $-1-1-1+2=-1$ when the vertices
separate again. If just one pair stays together, its two
contributions cancel. The proof makes every graph in the sum
wide and places each table variable exactly once.

\paragraph{Counting.}
Since $\omega_{p^a}\ge\omega_p$, every prime required in the
last two rows of \thm{thm:bounded} is available by \eqref{eq:top}.
Use \lem{lem:digit} to recover its full power. Conversely count
directly by \sect{sec:small-circuits} at each bounded deletion
number and use the clique construction of \sect{sec:upper}
elsewhere. For a prime the multiplier in \eqref{eq:top} is one.
In fact \App{G} shows $\omega_{p^e}\le3s_p+O_e(1)$, so the exact
values of $L$ in the three rows are $m,2^a,1$, respectively.

\paragraph{Circuits.}
For a residue ring reduce modulo an odd prime divisor if possible,
otherwise modulo two. For fields use the characteristic, taking
$p=3$ in the combinatorial argument in characteristic zero.
Thus $s_p=s_A$. At fixed rank $\tw(B)+1\le O_R((1+\emb(B))^8)$
by \App{A}. Taking $w$ a small constant times
$(\log s_A)^{1/C_R}$ rounded down, \lem{lem:capacity} gives
a positive power of $\log s_A$ in the vertex exponent.
After discarding unused edge sizes, a host on $n$ vertices has list size $O_R(n^R)$, so the list
exponent loses at most a factor $R$. For bounded $s_A$ use
the elementary bound on page~\pageref{thm:circuit}. This finishes
Theorems~\ref{thm:bounded} and~\ref{thm:circuit}.

\section{Why pairs and triples differ}\label{sec:matching-wire}
\begin{proposition}\label{prop:wire-image}
Let $H$ have no isolates. For any strong image $F$ with
$|E(F)|=|E(H)|$, we can obtain $c_H(F)$ times the assignment
polynomial on $F$ by a fixed signed sum of substitutions into
$P_{H,G}$ with linear list size. If $c_H(F)\ne0$ in $A$, this gives
$\alpha_A^{\rm list}(H)=\Omega(\sqrt{\emb(F)})$, even after
adjoining isolates to $H$.
\end{proposition}
\begin{proof}
Use one host part per vertex of $F$ and one host edge per allowed
tuple, weighted by its variable. At each vertex $v$ partition the
incident tables into blocks. Make a separate copy of the part for
each block, directing tuples to the copies prescribed by their
incidences. For $b$ blocks give the partition sign and multiplicity
$(-1)^{b-1}(b-1)!$. Multiply over vertices and sum over partitions.
By inclusion--exclusion on tables also require every table to be used.

Apply \eqref{eq:test-row}, weighting each orbit by the product of
the variables on its distinct image edges. This identity still
holds by grouping by literal image. Every surviving source has
exactly $|E(F)|$ edges, one per table. In an unsplit map the
incidences at $v$ are partitioned by which source vertex supplies
them. The map lifts uniquely precisely when this partition refines
the chosen one. This remains true for orbits, since the source has
no isolates. By partition inversion the signed sum vanishes unless
all incidences at $v$ use one source vertex. Hence the source must
be $F$, and each assignment gives exactly one orbit with its
intended monomial. Apply \lem{lem:capacity} and the isolate argument.
For connected $F$, \App{B} implements the numerical version on
one ordinary host.
\end{proof}

\clearpage
\subsection*{The cost of one more incidence}
For disjoint edges, the image degrees determine the coefficient.
We use this to explain why triples can encode large wire polynomials
even modulo two.

For $M_{t,r}$ consisting of $t$ disjoint $r$-edges, the same
partition inversion gives
\[
           c_{M_{t,r}}(F)=
                 \prod_{v\in V(F)}(-1)^{\deg_F(v)-1}(\deg_F(v)-1)!
                       \qquad(|E(F)|=t).
\]
Indeed each surjection chooses a bijection of edges and arbitrary
bijections inside them. Their number cancels $|\Aut(M_{t,r})|$
in the integer coefficient formula of \App{B}. Here are two
images of three pairs.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,mainline]
\foreach \y/\col in {0/ink,.55/accent,1.10/warm}{
  \draw[\col,line width=1.3pt] (0,\y) node[dot]{} -- (1.35,\y) node[dot]{};}
\node[desc] at (.67,-.46) {pattern};
\draw[->,quiet] (1.78,.53)--(2.69,.53);
\draw[ink,line width=1.3pt] (3.17,0)--(4.63,0);
\draw[accent,line width=1.3pt] (4.63,0)--(3.90,1.20);
\draw[warm,line width=1.3pt] (3.90,1.20)--(3.17,0);
\foreach \x/\y in {3.17/0,4.63/0,3.90/1.20}\node[dot] at (\x,\y){};
\node[desc] at (3.90,-.46) {$c=-1$};
\node[desc] at (5.70,.52) {or};
\draw[ink,line width=1.3pt] (7.50,.50)--(6.69,0);
\draw[accent,line width=1.3pt] (7.50,.50)--(8.31,0);
\draw[warm,line width=1.3pt] (7.50,.50)--(7.50,1.32);
\foreach \x/\y in {7.50/.50,6.69/0,8.31/0,7.50/1.32}\node[dot] at (\x,\y){};
\node[desc] at (7.50,-.46) {$c=2$};
\end{tikzpicture}
\end{center}
The triangle survives at every modulus. The star disappears
modulo two and returns modulo four. In general a vertex incident
to two edges contributes $-1$, while a vertex incident to three
contributes $2$. We can arrange either degree at every vertex
by using the same cubic graph in two different ways.

\begin{corollary}\label{cor:match-wire}
For every field and every residue ring as above,
$\alpha_A^{\rm list}(M_{t,3})=\Omega(\sqrt{t})$.
For pairs, with $a\ge1$,
\[
  \alpha_A^{\rm list}(M_{t,2})\ \ge\
  \begin{cases}
  \Omega(\sqrt{\min(t,a)}) & A=\mathbb Z/2^a\mathbb Z,\\
  \Omega(\sqrt t) & 2\text{ is not nilpotent in }A .
  \end{cases}
\]
The second case includes every field of characteristic different
from two and every modulus with an odd factor greater than one.
The constants are absolute. For the first case
$\alpha_A(M_{t,2})=O(\min(t,a))$.
\end{corollary}
\begin{proof}
Take a simple cubic expander $J$ on $h$ vertices. Such graphs
exist at every sufficiently large even order
\cite[Theorem 1.3]{friedman}. See \App{C} for the simplicity
argument. Every balanced cut has $\Omega(h)$ edges, so
$\lambda(J)=\Omega(\sqrt h)$.
For triples take the edges of $J$ as vertices of $F$, and its
stars as triples. Each vertex occurs twice, giving a unit. The
assignment polynomial on this hypergraph is exactly $Z_{J,q}$
on $O_h(q^3)$ listed entries.

For pairs take $F=J$, giving coefficient $2^h$. At precision
$2^a$ take $h<a$. Otherwise the coefficient survives in the
indicated field or at an odd prime dividing $m$. Let each vertex
choose its tuple of three wire labels, and require equality on
each shared label. Write its variable on one designated incident
edge. Choose distinct edges for the vertices by orienting a
cycle and directing a spanning forest towards the cycle, then
using the outgoing edges. This realizes $Z_{J,q}$ with
$O_h(q^5)$ listed entries. These are variants of the cubic
fracture reduction for matchings \cite{fractures,cm}.

In both constructions pad $F$ by disjoint $r$-edges with single
allowed tuples of weight one until there are $t$ edges. Choose
the largest even $h$ permitted by the edge and precision budgets.
Apply the projection in \prop{prop:wire-image} and
\lem{lem:scaled-wire}. The elementary lower bound covers bounded
budgets. The upper estimate follows by taking the better of
enumeration and \sect{sec:small-circuits}.
\end{proof}

\clearpage
\section{What changes when the rank grows?}\label{sec:circuit-digits}
\begin{theorem}\label{thm:separation}
There is one class of connected rigid uniform patterns for which,
at every fixed $m$,
\[
                  L=\operatorname{rad}(m)=\prod_{p\mid m}p .
\]
One ordinary instance returns $L\clk_j(X)\bmod m$. On listed hosts
the copy polynomials have FPT-size circuits over $\mathbb Z/m\mathbb Z$
exactly for squarefree $m$.
\end{theorem}

For example, the following four classes give four different
comparisons at the same modulus.
\begin{center}
\begin{tabular}{@{}lcll@{}}
\toprule
Pattern class & $L$ at $m=12$ & Counting copies & FPT-size circuits\\
\midrule
Stars & 12 & FPT & Yes\\
Disjoint pairs & 4 & Cliques modulo 3 & No\\
Disjoint triples & 1 & Cliques modulo 12 & No\\
Class of \thm{thm:separation} & 6 & Cliques modulo 2 & No\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of \thm{thm:separation}]
The obstacle is visible in the coefficient $2^h$ for pairs. If
every new identification costs another factor of two, the image
eventually disappears at any fixed binary precision. We need to
make one common factor suffice for all the identifications.

Start from $2n^2$ disjoint triangles. The construction in \App{E}
adds vertices and edges, forcing all names by a rigid tree and
padding edges to the same size. For $\ell\ge1$, $b\ge2$ put
$t=b^\ell-1\ge2$. The crucial feature is a common multiplier in
the affine permutations $y_i\mapsto c y_i+d_i$ on copies of
$\mathbb Z/t\mathbb Z$. The slope $c$ has $\ell$ choices, and
the translations sum to zero. A merge releases the choice of
slope. Each further merged pair releases one translation.

Concretely, identifying $r\ge1$ disjoint pairs of corners from
different triangles gives an image retaining all edges with
coefficient $(-1)^r\ell t^{r-1}$. At any modulus dividing $\ell$,
the construction bounds the whole width by four and leaves only
the original disjoint triangles to evaluate after two anchor edges
are placed. This gives circuits of size $f(k)N^5$ in that case.

Take $\ell=\prod_{p\le n,\ p\ {\rm prime}}p$ and $b=2n!$.
Eventually $t$ is coprime to any fixed $m$. Give each vertex of
a cubic graph on $2n^2$ vertices one triangle and label its corners
by the incident edges. Merge the two corners for each edge. Now
$r=3n^2$ and the coefficient has gcd exactly $\operatorname{rad}(m)$
with $m$. A toroidal grid construction gives unbounded embedding
power. The one-host form of \prop{prop:wire-image} therefore
returns $\operatorname{rad}(m)\clk_j(X)$ after choosing a suitable
multiplicity. For circuits, using a cubic expander gives list
exponent $\Omega(n)$ whenever $m$ is nonsquarefree. The details
of both choices and the cancellation for all other images are in
\App{E}. Finitely many small patterns cost only a fixed exponent.
\end{proof}

For a prescribed $m$, the choice $\ell=L$, $b=2m$ realizes any
divisor $L\mid m$. For instance $\ell=2$, $b=8$ gives FPT-size
circuits modulo two and list exponent $\Omega(k^{1/4})$ modulo
four, with $k$ pattern vertices.

\paragraph{Scope.}
When edges merge, an ordinary count can ignore repetitions.
In a weighted construction the same substitution might instead
produce $X_e^2$ where one needs $X_e$. Whether bounded $\omega_m$ characterizes
FPT-size circuits on listed hosts for every class remains open.
For numerical reductions \App{F} studies how many digits a
single host can return. For a prime power, two nonadaptive requests
always suffice, and one suffices for connected patterns. We do
not know if a second request is ever necessary.

\clearpage
\section{What survives of complexity monotonicity?}\label{sec:monotonicity}
The principle behind \thm{thm:main} is that a difficult term in
the right expansion can make the whole sum difficult. The choice
of expansion and the precision at which we can extract a term
both matter.

\paragraph{Exact counting.}
Curticapean, Dell and Marx \cite[Lemma 3.6]{cdm} recover each
supported homomorphism count from a rational linear combination
$f(G)=\sum_F a_F\Hom(F,G)$ on graphs. Their queries have the form
\[
        f(G\times T)=\sum_F a_F\Hom(F,G)\Hom(F,T).
\]
Here edges in the product require adjacency in both coordinates,
so a map into it is a pair of maps. To see why this suffices,
close the finite support under surjective images and use its
members as tests $T$. Grouping by literal image factors the
evaluation matrix into the matrix of surjections and the matrix
of copy counts. Ordered by vertex count and then edge count,
both are triangular, with respective diagonal entries
$|\Aut(F)|$ and one. Over the rationals one can solve for
$a_F\Hom(F,G)$ and divide by every nonzero $a_F$.

\paragraph{What breaks.}
Already $\Hom(K_2,G)=2|E(G)|$ loses all information modulo two.
The orbit count in \eqref{eq:test-row} fixes this, since
$O_{K_2}(G)=|E(G)|$. But orbit counts need not multiply on products.
For example $K_2\times K_2$ has two edges, whereas the two factors
have one each. And even a perfectly isolated term $cz\bmod m$
determines $z$ only modulo $m/\gcd(c,m)$. Indeed two integers
give the same answer precisely when their difference is divisible
by this quotient.

\paragraph{What the reduction recovers.}
For a fixed prime power $p^a$, the relevant support consists
of images with $\nu_p(c_H(F))<a$, taking $\nu_p(0)=\infty$.
If their embedding powers are bounded, \App{A} evaluates the sum.
If they are unbounded, \App{B} selects a connected factor and
removes one root. The resulting table pattern $B$ satisfies
\[
    \omega_{p^a}(H)-1\le O\big((1+\emb(B))^4
                                      \log^4(2+\emb(B))\big)
\]
by \eqref{eq:Bbound} and \thm{thm:csp}. One ordinary host then
returns $p^{a-1}z_B(X)\bmod p^a$, where $z_B(X)$ counts assignments.
Thus large width in the surviving support forces a reduction
from clique counting modulo $p$. This argument needs no oracle
for recovering every individual $O_F(G)$.

\paragraph{When a specified image can be isolated.}
For a connected image retaining all edges of a pattern without
isolates, \prop{prop:all-edges} gives $c_H(F)z_F(X)$ on one host.
For the star on page~\pageref{cor:match-wire} the multiplier is two,
so modulo four this recovers parity. For circuits,
\prop{prop:wire-image} gives the scaled assignment polynomial
even for disconnected images. \lem{lem:scaled-wire} works directly
with any surviving scalar. Products of tests also reappear in
\lem{lem:projector}, where they isolate a class of coloured sources
that agree modulo $p$.

\paragraph{Where the wide term comes from.}
At bounded rank we can run this reasoning backwards. In \App{D}
a large deletion number lets us encode assignments on a graph
of large treewidth by a fixed sum of copy counts. If every
surviving orbit had small treewidth, expanding those queries
into homomorphisms would give only small treewidth terms on the
input. The incidence equations rule this out. The cancellation
in \eqref{eq:partial} is what lets us start this argument even
when a single identification has zero coefficient modulo $p$.

\clearpage
\appendix
\counterwithin{theorem}{section}
\counterwithin{equation}{section}
\setcounter{tocdepth}{2}
\phantomsection
\addcontentsline{toc}{section}{Guide to the proofs}
\label{proofguide}
\section*{Guide to the proofs}
For graphs at a prime, start with the algorithm in \sect{sec:small-circuits}
and the cancellation in \sect{sec:pieces}. Part D forces large
treewidth, A relates it to the surviving terms and B puts the
answer on one host. The digit argument is unnecessary in this case.

For \thm{thm:main} read A and B. The circuit bounds use C and D.
Part E separates primes from their squares. Parts F and G refine
the query counts and width bounds.

\newcommand{\route}[2]{%
\par\noindent\hyperref[#1]{#2}\enspace\dotfill\enspace\pageref{#1}\par}
\newcommand{\grouphead}[2]{\medskip\noindent
\textbf{\hyperref[app:#1]{#1\quad #2}}\par}
\grouphead{A}{Counting assignments and orbits}
\route{sec:degree}{Counting full assignments without overcounting}
\route{sec:orbits}{Why cyclic quotients have bounded width}
\route{sec:tri}{Burnside's formula and the treewidth of an integer lift}
\grouphead{B}{From tables to a single host}
\route{sec:local-host}{The polynomial for disconnected copies}
\route{sec:charge}{Incidence equations and extraction at a prime power}
\route{sec:split-power}{The coefficient when all edges survive}
\grouphead{C}{Circuit lower bounds}
\route{sec:integral-wire}{A nonzero multiple of the wire tensor}
\route{sec:expanders}{Cubic graphs for disjoint pairs and triples}
\grouphead{D}{One structural argument for counts and circuits}
\route{sec:bounded-intro}{Reducing the proof to three bounds on connected sets}
\route{sec:fractures}{Extracting an assignment polynomial from one projection}
\route{sec:pieces}{Cancelling all partial identifications}
\route{sec:small}{Repeated components and one spare copy}
\route{sec:large}{Three small components at one centre}
\route{sec:path}{Long paths with prescribed ends and variables}
\grouphead{E}{Growing rank}
\route{sec:affine}{One common factor for many merges}
\route{sec:joint-spectrum}{Prescribing the first unbounded prime powers}
\route{sec:affine-circuits}{The lower bound on listed hosts}
\grouphead{F}{Residues, decisions and query counts}
\route{sec:joint}{Which primes can use the same pattern?}
\route{sec:boolean}{One host with bounded automorphism valuation}
\route{sec:witt}{Two requests at arbitrary precision}
\grouphead{G}{Further width bounds}
\route{sec:lift}{Fractional covers and the bound at a prime}
\route{sec:power-two}{Powers of two and a list bound at every rank}
\route{sec:design}{Two examples on nine vertices}
\route{sec:information}{Exact counts of small treewidth and Weisfeiler--Leman}
\route{sec:short-cycles}{Which residues of eight- and nine-cycles does $2$-WL determine?}

\clearpage
\section{Counting assignments and orbits}\label{app:A}
\subsection{Counting assignments at bounded submodular width}\label{sec:degree}
The counting algorithm in \sect{sec:upper} needs exact homomorphism
counts before it can divide by automorphism orders. We compute these
counts as numbers of table assignments, with running time controlled
by embedding power.

Consider a hypergraph $B$ of scopes, with a finite domain at each
vertex and an explicit table of allowed tuples on each edge. An
instance $X$ specifies the domains and tables. Write $z_B(X)$ for
the number of assignments satisfying every table. Domains may be
empty. Tables have set semantics. We can intersect tables with
identical scopes and include the domain tables on all singleton
scopes. We count full assignments, with no projection of answers.
Write $N\ge2$ for the input length, $k=|V(B)|$ and
\[
             \Lambda(t)=(1+t)^4\log^4(2+t).
\]

A tree decomposition has bags of vertices on the nodes of a tree,
covers every hyperedge in a bag and has the bags of each vertex
forming a nonempty subtree. This coincides with a tree decomposition
of the primal graph by the Helly property of subtrees. Its
treewidth $\tw$ is the minimum largest bag size minus one,
with value zero on the empty graph. Treewidth is minor monotone,
and a graph of treewidth $w$ is $w$-degenerate. For a cost
function $b$ on subsets, its width on $B$ is the minimum over
decompositions of the largest bag cost. For $\subw(B)$ maximize
this width over monotone submodular functions with $b(\varnothing)=0$
and $b(e)\le1$ on every edge, including the singleton scopes. For
sharp submodular width $\shw(B)$ impose
\[
       b(X\cup Y)+b(X\cap Y)\le b(X)+b(Y)
\]
only when $X\cap Y$ is contained in an edge
\cite[Definitions 3.13--3.14]{sharp}.
Every packed bramble gives the admissible submodular function
measuring the total weight of members hit by a set. Some bag hits all
members, since the nodes whose bags meet a given connected set
form a subtree, and these subtrees pairwise intersect. Thus
$\emb(B)\le\subw(B)\le\shw(B)$.

\begin{theorem}\label{thm:csp}
For all $B$, including unbounded rank,
\[
   \emb(B)\ \le\ \subw(B)\ \le\ \shw(B)\
                    \le\ O\big(\Lambda(\emb(B))\big).
\]
The exact integer $z_B(X)$ can be computed deterministically in
$f(k)N^{O(\Lambda(\emb(B)))}$ time with computable $f$. The algorithm
also evaluates the sum of products of tuple weights in any
commutative semiring in that many elementary operations.
\end{theorem}

The significance of full assignments here is that a solution must
be counted only once even if two different decompositions both
work for it. This addresses the counting question discussed
in \cite[Section 5]{lanzinger}. We use the degree uniformization of Joglekar and R\'e
\cite[Section 3, especially Lemma 5]{jr}. Their partition is
inside each input relation. Theorem 3.15 of \cite{sharp} gives
a counting algorithm parameterized by $\shw$. We give the
assignment algorithm explicitly to keep the dependence on the
number of variables uniform and to make disjointness transparent.
The new step needed here is a bound on the width of the resulting
costs for general hypergraphs. It will apply also to the relaxation
used for $\shw$. The inequalities concern boundedness, leaving room
for strict gaps in exponents such as the graph examples of
Bringmann and Gorbachev \cite{bg}.

\subsubsection{Local costs for an ordered set}\label{sec:cost}
To count assignments efficiently we need bags with few candidate rows.
We bound the cost of listing a row one vertex at a time, allowing
earlier values to restrict the choices left.

For each vertex $v$ suppose we are given a nonnegative cost $g_v(P)$
for taking $v$ after the set $P$ of preceding vertices, $v\notin P$.
Assume the following three properties.
\begin{enumerate}
\item $g_v(P)$ depends only on the neighbours of $v$ in $P$.
\item Enlarging $P$ never increases $g_v(P)$.
\item In every order of every edge $e$,
$\sum_{v\in e}g_v(P_e(v))\le1$, where $P_e(v)$ is the set
preceding $v$ in this order.
\end{enumerate}
For $W\subseteq V(B)$ put
\[
    c(W)=\min_{\pi\text{ ordering }W}
               \sum_{v\in W}g_v(P^\pi_W(v)).
\]
Each bag can choose its own order. The three hypotheses need no
monotonicity of $c$ itself. They hold on restriction to any set $U$,
with edges the nonempty traces $e\cap U$. For the third property
order $e\cap U$ first and extend to $e$.

For any order of $W$, its charges
$\mu(v)=g_v(P^\pi_W(v))$, extended by zero off $W$, satisfy
$\mu(e)\le1$ on every edge. Indeed, deleting predecessors outside
$e$ can only increase the sum on $e\cap W$. Such a nonnegative
weighting is called a \emph{fractional independent set}. Concatenating
orders (skipping duplicates) gives $c(X\cup Y)\le c(X)+c(Y)$.
In particular adding a vertex raises $c$ by at most one.

Here are two ways to obtain the costs.
\begin{enumerate}
\item For $b$ in the definition of $\shw$, take
\[
  g_v(P)=\min_{\substack{U\subseteq P\\ U\cup\{v\}\subseteq e
                      \text{ for some } e}}
      \big(b(U\cup\{v\})-b(U)\big).
\]
The first two properties are immediate and the third telescopes
using all predecessors in $e$. Each difference in the minimum
is at least $b(P\cup\{v\})-b(P)$ by applying the restricted inequality
to $U\cup\{v\}$ and $P$ at their intersection $U$. Therefore
$c(W)\ge b(W)$ in every bag. In fact we used the inequality
only when one of the two sets is contained in an edge.
This also applies the bound to the corresponding relaxation
of submodularity, compare the graph formulation in
\cite[Definition 3.3]{bg}.
\item For a table $R_e$ and $t\in R_e$, let $d_{e,U}(t)$ be the
number of tuples of $R_e$ agreeing with $t$ on $U\subseteq e$.
Partition $R_e$ by the simultaneous values
\[
       D_{e,U}=2^{\lfloor\log_2 d_{e,U}(t)\rfloor}
                    \qquad(U\subseteq e).
\]
Choose one nonempty class per edge. Within this choice, after fixing
the values on $U\subseteq e\setminus\{v\}$, the number of possible
values at $v$ is at most
\begin{equation}\label{eq:degree-ratio}
                    2D_{e,U}/D_{e,U\cup\{v\}}.
\end{equation}
Indeed, for each such value at least $D_{e,U\cup\{v\}}$ tuples of
the \emph{original} relation lie over the extended assignment.
These fibres are disjoint and their union has size less than
$2D_{e,U}$ when there is any extension at all.
Use
\begin{equation}\label{eq:g}
      g_v(P)=\min_{e\ni v,\ U\subseteq P\cap e}
            \log_{2^k N}\big(2D_{e,U}/D_{e,U\cup\{v\}}\big).
\end{equation}
These costs are nonnegative, depend only on preceding neighbours,
and decrease weakly as $P$ grows. Along any order of $e$ the product
of \eqref{eq:degree-ratio} using its full prefixes is
$2^{|e|}D_{e,\varnothing}/D_{e,e}\le2^kN$. This proves the third
property.
\end{enumerate}

For an example of nonmonotonicity take two binary equality
constraints on a three-vertex path, with the same eight values
available everywhere. In binary logarithms before normalization
the two ends alone cost eight. Including the middle vertex and
taking it first lowers the cost to six.

\paragraph{Counting once the width is bounded.}
Find a decomposition minimizing the maximum $c$ of a bag by finite
search. Contracting a bag contained in a neighbouring bag never
increases the width, and after these contractions each nonroot bag
introduces a distinct vertex. Thus at most $k+1$ bags suffice. For
\eqref{eq:g}, comparisons of sums use just products of integer powers
of two. No precision in real optimization is required.

Here is an explicit search using $O(5^k\Poly(k))$ elementary steps
once the $g_v$ are tabulated. Compute $c$ by minimizing over the last
vertex in each set. For disjoint $P,U$ let $T(P,U)$ be the minimum
width \emph{below} an existing parent bag $P$ when $U$ is still to
be introduced in its child subtrees. Set $T(P,\varnothing)=0$.
Minimize over two kinds of continuations.
\begin{itemize}
\item Split $U$ into nonempty $U_1,U_2$ with no primal edge between
them and take $\max_i T(P,U_i)$.
\item Use a child bag $Y=X\cup R$ where
$\varnothing\ne X\subseteq U$ and $N(U)\cap P\subseteq R\subseteq P$.
Take $\max\{c(Y),T(Y,U-X)\}$.
\end{itemize}
Indeed two child subtrees introduce disjoint, mutually nonadjacent
sets. With one child, vertices of the parent adjacent to $U$ must
be retained. A child introducing nothing can be contracted into
its parent. Conversely both rules give valid continuations with
these boundary conditions. Start with $T(\varnothing,V(B))$.
The second rule has at most $5^k$ choices over all states combined,
by recording membership in $X,U-X,R,P-R$ or none.

For each bag $W$, follow its minimizing order. At a prefix use an
edge and a subset attaining \eqref{eq:g} to list the possible next
values from its chosen class. Use an index of the distinct extensions
on that subset. This generates at most $(2^kN)^{c(W)}$ candidates,
and the same bound holds at every prefix because the costs are
nonnegative. Discard assignments failing any table contained in the
bag. Every full solution survives in all bags. Agreement on neighbouring
intersections gives a unique full assignment from a consistent
choice of one row per bag. Standard bottom-up summation over these
intersections counts the solutions. For weights, multiply each table's
weight at just one bag containing it.

Each full solution belongs to exactly one choice of classes. The
number of choices is at most $(1+\log_2 N)^{\sum_e 2^{|e|}}$.
After intersecting repeated scopes, this is bounded by $f_1(k)N$
for computable $f_1$. Indices for all subsets can be built by sorting,
and partial integer counts have $O((k+1)\log N)$ bits. This proves the
algorithmic assertion once we bound the width of $c$ by $O(\Lambda(\emb(B)))$.
The empty vertex set and any empty table can be dealt with directly.

\subsubsection{Rounding a fractional separator}\label{sec:round}
We now find bags of small cost. Rounding fractional separators lets us
split the hypergraph recursively while keeping the cost of each
boundary under control.

For $A,B'$ in a hypergraph, a fractional separator is a nonnegative
weight $s$ on the edges such that for every primal $A$--$B'$ path
the total weight of edges meeting that path is at least one.
An edge counts just once, however often the path visits it. An
ordinary separator can contain endpoints.
The next two lemmas adapt Marx's proof
\cite[Theorem 5.7 and Lemma 5.10]{marx}. We include the details
because the costs above can be defined without a submodular function
on arbitrary vertex sets.

\begin{lemma}\label{lem:round}
A fractional separator of total weight $a$ gives an ordinary
separator $S$ with $c(S)\le32a$.
\end{lemma}
\begin{proof}
Ignore components missing $A$. Put
$x(v)=\min(1,\sum_{e\ni v}s(e))$. Every $A$--$B'$ path has total
vertex length at least one, since this is immediate if any term was
capped, and otherwise every meeting edge was counted. Let $d(v)$ be
shortest distance from $A$ including the lengths of both endpoints.
Give $v$ the interval
\[
                        I_v=[d(v)-x(v),d(v)] .
\]
Adjacent intervals intersect, since $d(v)\le d(u)+x(v)$ for
neighbours $u,v$. Every $A$--$B'$ path therefore meets all levels
$t\in[0,1]$ in the union of its intervals.

For positive lengths use dyadic scales $h$ with $h/2<x(v)\le h$.
Order the vertices by decreasing scale, and at one scale put even
$\lfloor d(v)/h\rfloor$ before odd, breaking ties arbitrarily.
Zero lengths come last. Direct every primal edge forward.
On a directed path at one scale, consecutive bucket indices differ
by at most one. Inside either parity they must be identical.
Thus this part of the path spans intervals of total union length at
most $4h$. Consecutive zero lengths occur at the same distance.
Summing the geometric series, the intervals on any directed path
starting at $v$ have connected union of length at most $16x(v)$,
also when $x(v)=0$.

At level $t$ take all vertices with $t\in I_v$ and close this set
under directed predecessors, obtaining $S_t$. It is a separator.
Every included vertex keeps all preceding neighbours. Hence the
cost of its restricted order uses the very same charges $\mu(v)$
as the full order. For uniform $t\in[0,1]$, membership of $v$
implies $|t-d(v)|\le16x(v)$. Consequently
\[
  \mathbb E c(S_t)
  \ \le\ 32\sum_v \mu(v)x(v)
  \ \le\ 32\sum_e s(e)\mu(e)
  \ \le\ 32a .
\]
\end{proof}

Fix $\lambda=1/1000$. For a fractional independent set $\mu$, call
$W$ \emph{$(\mu,\lambda)$-connected} if, for disjoint $A,B'\subseteq W$,
every fractional separator has weight at least
$\lambda\min(\mu(A),\mu(B'))$. Define $\con_\lambda(B)$ as the
maximum $\mu(W)$ over these choices, as in \cite{marx}.

\begin{lemma}\label{lem:recursion}
The minimum width using the bag costs $c$ is at most
$\frac32(\con_\lambda(B)+2)$.
\end{lemma}
\begin{proof}
Set $w=\con_\lambda(B)+1$. For any $U\subseteq V(B)$ consider the
trace $\tr BU$ with edges the nonempty $e\cap U$. We show by
induction on $|U|$ that for $W_0\subseteq U$ with $c(W_0)\le w+1$
there is a decomposition of the trace of width at most
$\frac32(w+1)$ with a bag containing $W_0$.

Use one bag if possible. Otherwise choose an inclusion-maximal $W_0\subseteq W\subseteq U$
with $w\le c(W)\le w+1$. This is possible by adding vertices one at
a time until first reaching $w$ if necessary. A minimizing order
of $W$ gives fractional independent charges $\mu$ on the original
hypergraph with $\mu(W)=c(W)$. Thus $W$ fails the connectivity test.
Take disjoint $A,B'\subseteq W$ and a fractional separator violating
its lower bound. Restrict its edges to $U$, summing weights of equal
traces and dropping empty traces. Every path in the trace is also
an original path and sees the same separating weight. By
\lem{lem:round} we obtain a separator $S\subseteq U$ with
\[
                  c(S)<\min(\mu(A),\mu(B'))\le (w+1)/2.
\]
For each component $C$ of $\Primal(B)[U]-S$ put
$W_C=S\cup(C\cap W)$. Order $S$ optimally, then use the old order
on $C\cap W$. All old preceding neighbours of each vertex of
$C\cap W$ remain available, so
\[
  c(W_C)\le c(S)+\mu(C\cap W)<\mu(W)\le w+1.
\]
Here $C$ misses at least one of $A,B'$. There are at least two
components. With none, $U=S$, contradicting the cost of $U$. With
just one, $W_C=W\cup S$ strictly contains $W$ since $c(W_C)<c(W)$.
If $c(W_C)<w$, add vertices until first reaching $w$. Either way we
get a strict superset of $W$ of cost in $[w,w+1]$, contrary to
maximality. This step matters because $c$ can decrease on adding
a vertex.

Recurse on $C\cup S$ with $W_C$, and connect the resulting designated
bags to a new bag $W\cup S$. This covers every edge and preserves
the subtree condition, since a vertex shared by two children is in
$S$, and the parent meets each child in $W_C$. Its cost is at most
$c(W)+c(S)\le\frac32(w+1)$. Start with $U=V(B)$, $W_0=\varnothing$.
\end{proof}

\paragraph{Finishing the bound.}
For clarity, we use the following two published or preprint results
in sequence. For $r=\con_\lambda(B)$ sufficiently large,
Marx \cite[Lemma 6.5]{marx} gives $l=\Omega(\lambda\sqrt r)$
pairwise disjoint primal cliques of mass at least $1/2$ each under
a new fractional independent set, with union
$(\mu,\lambda/6)$-connected for this new weighting $\mu$.
Lanzinger \cite[Proposition 6.5]{lanzinger} gives
$\emb(B)=\Omega(\lambda\sqrt{l}/\log l)$ from precisely these
hypotheses. Both use the path convention above. One may discard
excess cliques since the connectivity condition passes to subsets.
Thus $\emb(B)=\Omega(r^{1/4}/\log(2+r))$ for large $r$, whence
$r=O(\Lambda(\emb(B)))$. For the inversion, first bound the logarithm
by $O(r^{1/8})$, then substitute $\log(2+r)=O(\log(2+\emb(B)))$
into the original inequality.
Combining \lem{lem:recursion} with the two choices of costs proves
\thm{thm:csp}.\hfill$\square$

\subsection{Integral orbits and width under projection}\label{sec:orbits}
Evaluating an orbit count can require identifying vertices of its
source. We give a condition on the identification map that keeps the
resulting assignment problems within the width bound just proved.

For hypergraphs $A,B$ call a vertex map $f:A\to B$ a \emph{projection}
here if each source edge maps injectively into an edge of $B$.
For this definition include the extra singleton scopes. In particular
$f$ preserves primal adjacency. A \emph{strong homomorphism} has
to map each actual edge bijectively onto an actual edge.
We use $\Hom$ for the number of strong homomorphisms. This convention
gives the desired copies on injections. It differs from allowing
the cardinality of a hyperedge to shrink under a homomorphism, as in
\cite{bbdrw}.

\subsubsection{Conservation}\label{sec:cons}
The condition assigns weights to the fibres of a projection. We use
them to show that a large bramble in the target forces a large bag in
the source.

We use the bramble duality theorem \cite{sparse-bramble} that
on a nonempty graph of treewidth $w$ there is a bramble
requiring $w+1$ vertices to hit all its members. A projection satisfies \emph{conservation} over a field if there
are weights $a_x$ on vertices and $b_{xy}=b_{yx}$ on primal edges
of $A$, and $\alpha\ne0$, satisfying
\begin{equation}\label{eq:cons}
 \sum_{f(x)=v}a_x=\alpha\quad(v\in V(B)),\qquad
 \sum_{\substack{y\sim x\\f(y)=u}}b_{xy}=a_x
                         \quad(u\sim f(x)).
\end{equation}
These weighted conservation equations are related to the oddomorphism method \cite{modsub-roberson}.
The following form will allow arbitrary ranks and repeated projections.

\begin{lemma}\label{lem:conserve}
Suppose $f:A\to B$ satisfies \eqref{eq:cons}.
\begin{enumerate}
\item Every bramble of $B$ is hit by the image of some bag of every
tree decomposition of $A$. In particular
\[
             \tw(A)\ge\tw(B),\qquad \subw(A)\ge\emb(B).
\]
\item The condition composes over the same field. On taking the
trace of $B$ on any nonempty set and of $A$ on its preimage it
persists. When the target is connected one can keep just one
connected component of the source.
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose no bag image hits a fixed bramble. For each set $S$ that
misses a member, all members avoiding $S$ lie in a single component
$C_S$ of $\Primal(B)-S$, and these components nest in reverse order
of $S$. At an edge $ij$ of the decomposition tree with bags $X_i,X_j$,
remove $P=X_i\cap X_j$. The two sides give a partition of the remaining
source vertices with no primal edge crossing it. On one side sum
$a_x$ over $f(x)=v$ for $v\in C_{f(P)}$. The result is constant
in that component. For adjacent $v,u$ the two sums both count the
weights of the same primal edges by the second equation of
\eqref{eq:cons}. The constants on the two sides add to $\alpha$.

At node $i$, take $v\in C_{f(X_i)}$. The preimages of $v$ avoid
$X_i$, so they partition among the sides pointing away from $i$.
By nesting, these side constants also sum to $\alpha$. Summing
over nodes and over edges of the tree $T$ now gives
$|V(T)|\alpha=|E(T)|\alpha$, a contradiction.

Treewidth follows from bramble duality \cite{sparse-bramble} with
the empty graph given width zero. For a packed bramble use the
function on source sets $X$ equal to the weight hit by $f(X)$.
It is monotone and submodular as a nonnegative sum of indicators
of meeting fixed sets. Each source scope costs at most one by the
projection condition. The bag just obtained has the whole packing
weight.

For a second map with weights $a',b'$, the products
$a_x a'_{f(x)}$ and $b_{xy} b'_{f(x)f(y)}$ satisfy the two equations,
by summing over the intermediate fibres. Restriction over a target
subset retains all required neighbours. Within a source component
the fibre sums are equal across any target adjacency by the second
equation. For connected target, some component has nonzero sum
since the total is $\alpha$.
\end{proof}

The \emph{trace} $\tr A S$ on $S\subseteq V(A)$ intersects the
edges with $S$ and drops empty and duplicate intersections.
It induces the primal graph on $S$.
In particular $\subw$ cannot increase on taking traces. An
admissible function on a trace extends by intersecting with its
vertex set, and any decomposition restricts to the trace.

\subsection{Orbits and cyclic quotients}\label{sec:tri}
Burnside's formula converts each orbit count in \eqref{eq:test-row}
into ordinary homomorphism counts. We show that its quotient maps
satisfy conservation, so the assignment algorithm still applies.

Images are obtained by partitioning vertices into blocks independent
in the primal graph and suppressing duplicate projected edges.
They are closed under taking further images. In particular one
may perform the entire computation with edge sizes in
$\{|e|:e\in E(H)\}$.

Burnside's formula gives
\begin{equation}\label{eq:burn}
          O_F(G)=\frac{1}{|\Aut(F)|}
              \sum_{\sigma\in\Aut(F)}\Hom(F/\sigma,G).
\end{equation}
A term is zero if a cycle of $\sigma$ contains two vertices in
one edge. Otherwise the quotient collapses the cycles and suppresses
duplicate edges. Its primal graph is the corresponding simple graph
quotient. The projection to it satisfies \eqref{eq:cons} over
$\mathbb Q$ and over any prime field of characteristic greater than
$|V(F)|$. Give each vertex cycle total weight one, equally divided.
For each quotient primal edge choose one orbit of primal edges above
it and distribute total weight one equally on this orbit, using
zero on the others. Incidence is uniform above each endpoint by
transitivity. The orbit lengths divide the order of the permutation,
so all denominators used here are invertible in the indicated fields.

Consequently any nonvanishing iterated cyclic quotient $D$ of $F$
satisfies
\begin{equation}\label{eq:quot}
             \emb(D)\le\subw(F),\qquad \tw(D)\le\tw(F).
\end{equation}
The same holds when $F$ is a disjoint union, using the maximum over
components on the right. For submodular width this follows by
restricting the cost function to each component and joining the
decompositions. These bounds apply to arbitrarily many iterations
without repeated losses in the width.

\paragraph{Algorithm.}
Keep the nonzero terms of \eqref{eq:test-row} modulo $m$ and compute
their orbit counts exactly by \eqref{eq:burn}. If $\omega_m(H)$ is bounded,
so are the submodular widths of their sources by \thm{thm:csp}.
By \eqref{eq:quot} all the Burnside sources have bounded embedding
power. To evaluate $\Hom(D,G)$ use one table per edge of $D$, listing
all orderings of all host edges of the required size. A table has
size at most $k!|E(G)|$, with domains $V(G)$ also for isolated
vertices. Apply \thm{thm:csp}. The intermediate bit lengths are
bounded by a function of $k$ times $\log(2+|V(G)|)$. Divide exactly
before reducing modulo $m$. This proves the FPT part of
\thm{thm:main} and shows that in its boundedness criterion one may
replace embedding power by submodular width.

\paragraph{Primal treewidth of an integer lift.}
For use at bounded rank, set
\begin{equation}\label{eq:d}
   d_m(H)=\max\{\tw(F):c_H(F)\not\equiv0\pmod m\}.
\end{equation}
This is also the least $w\ge0$ for an integer-valued rational
combination of $\Hom(F,\cdot)$ with $\tw(F)\le w$ that agrees
with $\Sub(H,\cdot)$ modulo $m$ on every host. To see this, note
that \eqref{eq:burn} is rational triangular with a nonzero leading
coefficient. Solving it for $\Hom(F,\cdot)$ uses only $O_F$ and
smaller cyclic quotients, so \eqref{eq:quot} identifies the two
rational spans at each width bound. The evaluation matrix of
ordinary copy functions on hosts through any given order is unit
triangular when sorted by order and then by edge count. The same
matrix for the orbit basis is therefore unimodular. An integer-valued
rational combination has integral orbit coordinates and congruent
functions have congruent coordinates, by evaluating through the
largest order in either combination. The claimed characterization
follows, as does $\tw(H)\le d_m(H)$.

For rank at most $R\ge1$ we have
\begin{equation}\label{eq:rankcompare}
    \omega_m(H)\le d_m(H)+1,\qquad
    d_m(H)\le R\, O\big(\Lambda(\omega_m(H))\big).
\end{equation}
Indeed, submodular costs are bounded above by cardinality, and
$X\mapsto |X|/R$ is admissible. Use \thm{thm:csp} on the surviving
images. Boundedness of $d_m$ and of $\omega_m$ is therefore equivalent
at fixed rank.

\subsubsection{Covering selected vertices in a lift}\label{sec:anchor}
In \App{G} we will bound width after setting aside a few vertices.
Here we show how much to add back for them, even when the homomorphism
expansion has rational coefficients.

Write $\rho_A^*(S)$ for the least total weight of a nonnegative
weighting of the edges of $A$ giving incident weight at least
one at every vertex of $S$. Use the extra singleton scopes as
usual, only to measure width. By linear programming duality,
$\rho_A^*(S)$ is the maximum of $\mu(S)$ over fractional
independent sets $\mu$ of $A$.

\begin{lemma}\label{lem:anchor}
Suppose $\Sub(H,\cdot)\bmod m$ has an integer-valued rational lift
by strong homomorphism counts. For each source $A$ of the lift
suppose some $S\subseteq V(A)$ has $\rho_A^*(S)\le r$ and
there is a projection from a hypergraph of submodular width at
most $w$ to the trace off $S$ satisfying conservation over
$\mathbb Q$. In particular the identity suffices when that
trace itself has submodular width at most $w$. Then
\[
                            \omega_m(H)\le r+w.
\]
\end{lemma}
\begin{proof}
Convert to orbits as in \sect{sec:tri}. By unimodularity every
surviving term comes from an iterated cyclic quotient $A'$ of one
of the sources $A$. In a packed bramble on $A'$ discard all members
intersecting the image of $S$. Every such member
meets images of covering edges of total covering weight at least
one. The lost bramble weight is at most $r$ by the load constraints.
Restrict $A\to A'$ to the preimage of the complement of the image
of $S$. Its source is a trace off $S$, possibly with further
vertices removed. Restrict the given projection to this trace
and compose. By \lem{lem:conserve} and trace monotonicity the
remaining weight is at most $w$. Empty traces need no projection.
\end{proof}

\clearpage
\section{From tables to a single host}\label{app:B}
\subsection{Extracting one prime digit}\label{sec:local-host}

We build one host whose copy count encodes a clique count in the
top digit, as required by \eqref{eq:top}. We work one prime power
at a time and write $\nu_p$ for the $p$-adic valuation. A
disconnected copy in a disjoint union need not stay on one side.
The key is to keep every submultiset of the components in a
single polynomial. We will isolate one
factor, show that its deviation from one has square zero, and
choose a coefficient of the right valuation.

\subsubsection{The factors}
Disjoint union multiplies the generating polynomials for component
counts. Factoring these polynomials lets us isolate the contribution
of one connected source even when the pattern is disconnected.

Fix $p^a\Vert m$ and a nonempty pattern $H$ of order $k$. Give its
distinct connected component types variables $t_i$, of respective
multiplicities $h_i>0$ in $H$. Write $A\le H$ for component
submultisets, also denoting their unions. In the ring
\[
  \ring=(\MZ{p^a})[\mathbf t]/(t_i^{h_i+1}:i)
      \qquad\text{put}\qquad
  Z(G)=\sum_{A\le H}\Sub(A,G)t^A .
\]
Here $t^A$ records the multiplicities in $A$, and its weight is
$|V(A)|$. We have $Z(G\sqcup G')=Z(G)Z(G')$. For any $c$ with
$p^c>\max_i h_i$, every unit with constant term one has order
dividing
\begin{equation}\label{eq:exponent}
                             N_p=p^{a-1+c}.
\end{equation}
Indeed, modulo $p$ its $p^c$-th power is one by Frobenius.
Raising $1+p^j X$ to the $p$-th power gives one modulo $p^{j+1}$
for $j\ge1$, also for $p=2$. In particular negative powers are
implemented by nonnegative numbers of repetitions.

For any $F$ set $B_F=\sum_{A\le H}c_A(F)t^A$, using zero outside
the images of $A$. Then
\begin{equation}\label{eq:product}
 B_{F\sqcup J}=B_FB_J,\qquad
 Z(G)=\prod_{F\ {\rm connected}} U_F^{\,O_F(G)},
 \qquad U_F=(1-B_F)^{-1}
\end{equation}
with the last definition for connected $F$. For the first identity
compare $Z(G\sqcup G')$ in the orbit basis on each host. An orbit
out of a disjoint union is a multiset of orbits for each component
type, and each component uses one host summand. Thus the coefficient
at $O_F(G)O_J(G')$ is $B_{F\sqcup J}$. The comparison is valid
over the integers by unimodularity. Summing over multisets of
orbits for each connected type gives the second identity. Only
orders through $k$ matter.

Call $F$ relevant if it is connected and $B_F\ne0$ in $\ring$.
These are exactly the components of surviving images modulo $p^a$.
One direction follows from multiplicativity. For the other, choose
a nonzero term $t^A$ of $B_F$ of greatest weight, then greatest
edge count. For $D'=H-A$,
\[
 0\ne [t^A]B_F=[t^H]B_F Z(D')
         =\sum_J c_H(F\sqcup J)O_J(D').
\]
A smaller term needs too many vertices or edges in $D'$, and at
equality only the whole $D'$ is possible. This argument uses no
cancellation of scalars. Since embedding power takes the maximum
on components, $\omega_{p^a}(H)$ is the largest embedding power
of a relevant $F$.

\subsection{The incidence equations}\label{sec:charge}
We compare two systems of equations that differ by one unit of charge.
Only sources that cover every part and satisfy conservation can
distinguish them, which will let us isolate one orbit count.

We describe a version of the Cai--F\"urer--Immerman construction
\cite{modsub-cfi} with one equation per constraint. For related
uses of charges for extraction see \cite{modsub-cfi-count}.
Fix a prime $q>\max(k,p)$ for this pattern. The size of $q$ will
allow the composition in \lem{lem:conserve}, including through
automorphism quotients.

Take a finite set of parts $V$ and a list $I$ of nonempty scopes
$e_i\subseteq V$, allowing repetitions. Assume their incidence
graph is connected with at least one incidence. The underlying
hypergraph on $V$ is denoted by $B$. Each value in part $u$ receives
a vector of extra coordinates in $\F_q$, one per $i$ with $u\in e_i$,
whose sum is zero. At each scope require
\[
             \sum_{u\in e_i}z_{u,i}=\varepsilon\bk{i=i_*},
                   \qquad \varepsilon\in\{0,1\}
\]
for a distinguished index $i_*$. These requirements supplement any
given input relations. There are
\begin{equation}\label{eq:gamma}
          \gamma=q^{\sum_i |e_i|-|V|-|I|+1}
\end{equation}
solutions over one satisfying input assignment at charge zero,
and none at charge one. Negating the scope rows gives an oriented
incidence matrix. Its homogeneous solutions are free on the edges off
a spanning tree, and at charge one the equations sum to a contradiction.

We will also need the effect on a system with several vertices over
a part. Suppose each vertex $x$ is assigned a part $f(x)$ and carries
one vector of the indicated kind. Each constraint occurrence $h$
is assigned a scope index $i(h)$, with its vertices mapping
bijectively to $e_{i(h)}$. Several occurrences may have identical
vertex sets. Give each occurrence the corresponding charge equation.
A vertex still has coordinates for \emph{all} indices incident with
its part, even those with no occurrences at that vertex.

\begin{lemma}\label{lem:incidence}
If the extension counts at the two charges differ, one connected
component of this system projects onto every part and uses every
scope index. Its projection to $B$ satisfies conservation over $\F_q$.
\end{lemma}
\begin{proof}
The homogeneous system is consistent, and both systems have the
same left side. In an inconsistent component a linear combination
of rows has zero left side and nonzero right side. Write $a_x$ for
vertex multipliers and $-b_h$ for occurrence multipliers. Each column
gives
\[
     \sum_{h\ni x,\ i(h)=i} b_h=a_x\qquad (f(x)\in e_i).
\]
Summing over a part equates its total vertex weight to the total
occurrence weight at each incident index. By connectedness of the
base incidence graph these are all equal and the total at $i_*$
is nonzero, proving coverage. For every unordered adjacent base pair
choose one index containing both. On a source pair above it use the
sum of $b_h$ over occurrences of that index containing the pair.
Each occurrence through $x$ contributes at exactly one partner over
the other part. This gives \eqref{eq:cons}.
\end{proof}

\subsection{Turning assignments into an orbit count}
We now build hosts for the two charges. By choosing the source
carefully, we force every other orbit count in the factorization to
cancel from their ratio.

Use the prime $q$ from \sect{sec:charge}. All conservation
conditions in this construction are over $\F_q$. Call a vertex
noncut if its deletion leaves the rest of the connected graph
connected. Fix an increasing function $f(t)=O(\Lambda(t))$
with $\subw\le f(\emb)$, available by \thm{thm:csp}.

Choose $F_0$ of maximum relevant embedding power, assumed greater
than three. Delete a noncut vertex, taking the trace $D_0$ on
the rest. At most one unit of bramble weight is lost by discarding
members through that vertex. Among the relevant $F$ having a
proper nonempty connected trace with a conserving projection to
$D_0$, take one of maximum order. The identity witnesses eligibility
of $F_0$. Choose a noncut vertex $v$ outside the witness trace,
possible by extending a spanning tree of the trace. Over all
maximal choices minimize the flag $\bk{\{v\}\in E(F)}$.
Write $B=\tr F{V(F)-\{v\}}$. Then
\begin{equation}\label{eq:Bbound}
 f(\emb(B))\ge\subw(B)\ge\emb(D_0)\ge\omega_{p^a}(H)-1 .
\end{equation}
In particular the available values of $\emb(B)$ are unbounded if
$\omega_{p^a}$ is unbounded. All these choices can be searched
using finite tests.

Take a partite assignment instance on $B$, with domains and explicit
edge tables, and write $z$ for its solution count. Use a separate
index $i$ for each edge of $F$ other than $\{v\}$, on its scope
$e_i$ off $v$. Equal scopes use the same input table but separate
indices. Apply the system of \sect{sec:charge} at each of
the two charges. At charge zero each assignment lifts in
$\gamma$ ways as in \eqref{eq:gamma}. At charge one no assignment
lifts.

Let $L_\varepsilon$ consist of the expanded parts and the allowed
edges whose original edge missed $v$. Form $G_\varepsilon(T)$
by adding one literal root $v$, the other allowed edges with $v$
appended, and its singleton if present in $F$. Attach a fixed
rooted hypergraph $T$ at $v$ with no root singleton. The resulting
uncoloured hosts realize
\begin{equation}\label{eq:ratio}
  Z(G_0(T))Z(L_0)^{-1}
          =U_F^{\,\gamma z} Z(G_1(T))Z(L_1)^{-1}.
\end{equation}

\begin{proof}[Justification of the ratio]
For each relevant $A$, subtract the exponents in \eqref{eq:product}
in the order $G_0,L_0,G_1,L_1$ with signs $+,-,-,+$.
Only maps using the root and some expanded part can contribute.
In the integer Burnside calculation fix the images in $T$, the
parts and the unexpanded values for a valid cyclic quotient
$A/\sigma$. Every edge meeting the parts has a unique index.
If the two lift counts differ, \lem{lem:incidence} gives
a component on the expanded positions covering all parts and
indices and projecting to $B$ with conservation.

Restrict over the witness trace, pull back through $A\to A/\sigma$
and compose to $D_0$. A connected trace of $A$ witnesses eligibility,
and is proper because it omits the preimages of $v$. Thus
$|V(A)|\le |V(F)|$. Using all parts and the root forces at least
$|V(F)|$ quotient vertices, hence equality, $\sigma=1$ and a
bijection. All indices must occur. The source cannot require a root singleton absent in the host.
Conversely, if only $F$ has that singleton, the preimage of $v$
lies outside the pulled-back witness and is noncut since deleting
it leaves the connected trace $B$. This gives an eligible choice
of the same order with smaller flag, a contradiction. Therefore $A\cong F$. Each of its
$|\Aut(F)|$ isomorphisms contributes $\gamma z$ before the exact
Burnside division. This proves \eqref{eq:ratio} at full precision.
\end{proof}

\subsubsection{Why linearity survives}
The ratio still contains the assignment count as an exponent. We show
that the square of the chosen factor's deviation from one vanishes, so
the exponent becomes a linear multiplier.

Put $W=U_F-1$. Then $W\ne0$ and $W^2=0$ in $\ring$. We need the vanishing at
full precision. Take $z=1$ in \eqref{eq:ratio}. Since $\gamma$ is a
unit modulo $p^a$, the factor $1+U_F+\cdots+U_F^{\gamma-1}$ has
invertible constant term and is a unit. Hence $U_F^\gamma\ne1$.

Consider the largest order $s$ of a component type of $H$ that
can be rooted compatibly with the singleton status at $v$.
A root singleton of the component requires a host singleton,
whereas an unmarked component root allows either status. We must have
$s\ge2$ since otherwise the ratio on each side before the factor
$U_F^\gamma$ is independent of the charge with $T$ just the root.
Root any such largest allowed component and strip its root
singleton. Use the resulting $T$ in \eqref{eq:ratio}, alternating
over all spanning edge subsets to require all its edges. A copy
using them must use exactly a component on $V(T)$ by maximality,
with only the root singleton optional. Thus after division by
$Z(L_\varepsilon)$ the result is the sum $Q_T$ of the variables
of the allowed literal completions occurring in $H$. The contribution on either
side before multiplication by $U_F^\gamma$ is the same $Q_T$.
Thus $Q_T(U_F^\gamma-1)=0$, giving $Q_T W=0$ by the unit above.

If some $Q_T$ is a single variable, every monomial of $W$ saturates
its cap and $W^2=0$. Otherwise the host root is marked by a singleton
and all largest component types have their mates after toggling
any mark. Remove all marks, then add two at distinct vertices
successively. The three types give variables $x,y,z'$ with positive
caps $i,j,l$ and $(x+y)W=(y+z')W=0$. Modulo the two linear forms
every monomial in the three variables of degree above $\min(i,j,l)$
vanishes, so all these monomials annihilate $W$. Multiplying a
nonzero term of $W$ up to the three caps cannot cancel that term.
Its degree in the three variables is therefore at least
$i+j+l-\min(i,j,l)>(i+j+l)/2$. This again proves $W^2=0$.
All the annihilator arguments use only the free monomial basis
over $\MZ{p^a}$.

\subsubsection{Keeping the valuation}
To read that multiplier from copies of the whole pattern, we add the
missing components. The choice of components matters because an extra
factor of $p$ can erase the digit we want.

Take $T$ just the root and form the disjoint union $Y$ with
exponents $1,-1,-1,1$ as in the ratio, using \eqref{eq:exponent}.
Then $Z(Y)=1+\gamma z W$. Among coefficients of $W$ let $v_0<a$
be the least $p$-adic valuation, assigning valuation $a$ to
the zero residue. Choose $t^{A}$ of greatest weight and then
greatest edge count \emph{among those of valuation $v_0$}.
With $D'=H-A$ put
\[
        \lambda=[t^H]W Z(D').
\]
Modulo $p^{v_0+1}$, the complementary-component calculation gives
$\lambda\equiv [t^A]W$, so $\nu_p(\lambda)=v_0$. Compute $\lambda$
at full precision on the pattern side. Since $A$ is nonempty,
$[t^H]Z(D')=0$. With $b$ copies of $Y$ and one of $D'$ the answer
is $b\gamma\lambda z$. We can choose $b$ to give \emph{any}
multiple of $p^{v_0}z$ modulo $p^a$ by inverting
$\gamma(\lambda/p^{v_0})$ modulo $p^{a-v_0}$. In particular
$p^{a-1}z$ is always available.

\begin{example}
Let $H$ be one edge and one isolate, with variables $y,x$
respectively, both of cap one. For the connected edge $F$,
$B_F=W=y-2xy$. Indeed a vertex outside an edge can be chosen
in $n-2$ ways in a host of order $n$, while the disjoint-union
orbit count for these two types uses all $n$ choices.
Modulo eight the greatest-weight term alone gives six, losing
a digit. The minimum-valuation choice is $y$. Its complement
is a single isolate, and $[xy](y-2xy)(1+x)=-1\equiv7\bmod 8$.
This illustrates both the choice of a term and the need to
compute the entire scalar after padding.
\end{example}

\paragraph{Chinese remaindering of hosts.}
All the local constructions for a fixed $H$ use the same component
monomials. For each prime divisor $p$ and a desired local host $Y_p$
take $n_p$ copies, where $n_p\equiv1\bmod N_p$ and
$n_p\equiv0\bmod N_{p'}$ at all other prime divisors. These
conditions are consistent since the $N_p$ are powers of distinct
primes. Their disjoint union has exactly the desired local $Z$
at every prime power. An unused prime gets the empty host.
In particular at $p$ request the scalar $m/p$, and at the others
request zero. Thus the selected $B$ gives exactly the
assignment reduction used in \sect{sec:table-capacity}. All
objects except the input values and tuples are bounded in terms
of $H$ and $m$. In particular the charge choices and repetitions
are parameter bounded. Indexing the lifted edges and parts
takes linear size in the input tables and domains, up to these
factors. By \eqref{eq:Bbound} an enumerator reaches the required
power when $\omega_{p^a}$ is unbounded.

\subsection{When all edges survive}\label{sec:split-power}
Here we prove the coefficient formula used for disjoint edges
and the single-host form of \prop{prop:wire-image} used in
\thm{thm:separation}.

\begin{lemma}[No loss of edges]\label{lem:noloss}
Suppose $H$ and $F$ have the same number of edges and the same
number of isolated vertices. Then
\begin{equation}\label{eq:noloss}
   c_H(F)=\frac{1}{|\Aut(H)|}
       \sum_{\phi:H\twoheadrightarrow F}
          \ \prod_{v\in V(F)}
           (-1)^{|\phi^{-1}(v)|-1}(|\phi^{-1}(v)|-1)!,
\end{equation}
where the strong homomorphisms are surjective on vertices and edges.
\end{lemma}
\begin{proof}
Partition inversion on equality of vertices gives
$|\Aut(H)|\Sub(H,G)=\sum_\pi\mu(\pi)\Hom(H/\pi,G)$.
A block collapsing a pair in an edge gives zero and duplicate
image edges are suppressed. The partition coefficient is the
product in \eqref{eq:noloss} on the blocks. Indeed, it is the signed
sum over permutations whose cycles are those blocks. Summing over
refinements gives zero for any nondiscrete partition by a
transposition, and one at the discrete partition. Each interval
is a product of partition lattices on the blocks to be grouped.
Thus these weights give the inverse of the refinement matrix
on one side and hence also on the other. In particular summing
$\mu(\pi,\mathbf 1)$ over all $\pi$ coarser than $\delta$
gives $\bk{\delta=\mathbf 1}$.

Images cannot gain edges or isolates. In \eqref{eq:burn} a
nonidentity permutation either collapses a pair inside an edge,
identifies two distinct edges, or reduces the number of isolates.
Indeed, preserving each edge setwise without internal collisions
requires fixing all nonisolated vertices. Thus converting
$\Hom(H/\pi,\cdot)$ to orbits can contribute at both full counts
only from the leading term $|\Aut(H/\pi)|O_{H/\pi}$.
There are $|\Aut(F)|$ maps with kernel $\pi$ for each quotient
isomorphic to $F$. This proves \eqref{eq:noloss} over the rationals,
with integral result.
\end{proof}

\begin{proposition}\label{prop:all-edges}
Let $H$ have no isolates, and let $F$ be a connected strong image
with $|E(F)|=|E(H)|>0$. For any partite table instance on $F$
with $z$ assignments one can build one ordinary host $Y$ with
\[
                        \Sub(H,Y)\equiv c_H(F)z\pmod m.
\]
Any integer multiple of the right side is available. The runtime
is linear in the domain and table lengths times a function of $H,m$.
\end{proposition}
\begin{proof}
Work in the component ring of \sect{sec:local-host} over $\MZ{m}$.
Use the product of the exponents \eqref{eq:exponent} to implement
signed repetitions. Take the hosts of \prop{prop:wire-image}
in a disjoint union, using the signed coefficients as repetition
counts modulo that product. For clarity, for partitions at the
vertices with $j_v$ blocks and retained tables $S\subseteq E(F)$,
the coefficient is
\[
  (-1)^{|E(F)|-|S|}\prod_{v\in V(F)}(-1)^{j_v-1}(j_v-1)! .
\]
By \eqref{eq:product} this adds orbit counts in the exponent
of each $U_A$ for a connected relevant source $A$. Every such
source has at most $|E(H)|$ edges. The same inversion as in
\prop{prop:wire-image} leaves precisely $A\cong F$, with exponent
$z$. Here connectedness of $F$ is what lets us apply that
argument to one factor.

We have obtained $Z(Y)=U_F^z$. Every proper component submultiset
of $H$ has fewer edges than $F$, so $B_F=c_H(F)t^H$ and
$U_F=1+c_H(F)t^H$. This proves the claim, also for integer
multiples by repeating the entire construction.
\end{proof}

For isolates use the padding on page~\pageref{thm:circuit}.

Thus a connected full-edge image of large embedding power with
$\gcd(c_H(F),m)=g$ can return $g$ times a clique count modulo
$m$ in one host. Use the same partite clique construction on $F$
as in \sect{sec:table-capacity} and solve a linear congruence for the
multiplicity. In particular a unit gives the whole answer.
The condition allows a composite modulus and does not depend on
bounded rank.

\clearpage
\section{Circuit lower bounds for scaled wire tensors}\label{app:C}
\subsection{Keeping a nonunit coefficient}\label{sec:integral-wire}
The table reduction may multiply the wire polynomial by a nonzero
scalar that has no inverse in the coefficient ring. We prove that the
wire lower bound still holds by lifting the coefficients to integers
in the prime-power case.

We specify the external inputs. We use the Euclidean prices of
OpenAI \cite[Theorems 1.1 and 5.3]{euclid}. On a fixed Euclidean
space, legs at the same site are grouped. A wire with $q$ labels
costs the distance times $\log_2 q$. A common label on a finite
set $S$ of sites costs $\Delta(S)\log_2 q$, where $\Delta$ is
Gaussian mean width normalized to give distance on a pair.
Prices add on products and cannot increase under local linear
maps. Consequently the price of a sum of $r$ tensors is at most
the largest price plus $\Delta(S)\log_2 r$, by first taking the tensor direct sum (a shared summand
label) and then forgetting the label locally. Here spectral
functionals are additive on direct sums before taking logarithms. Nonzero scalar multiplication does not change price.
These bounds also hold with subadditivity on products for the
supremum $\mathcal P$ of ordinary complex log prices on the whole
flat, in the notation of \cite[Section 6]{modsub-atg}.
Use price zero for a zero error below.

\paragraph{The modular input.}
We use Theorems 5.8 and 8.1 of OpenAI \cite{modsub-atg} at radix
two. If a product $Y$ of wires of price $w$ has
$Y=Z+L+G$ with $Z$ entrywise in $2^{-B}\mathbb Z$ and $G$ in
$2^Q\mathbb Z$, $B\ge0$, $Q\ge1$ integers, put
\[
 \alpha=\log_2(1+3\|L\|_F/\|Y\|_F),\quad
 \beta=B/(B+Q),\quad \theta=1-\alpha-\beta .
\]
Here the norm is Frobenius. For $\theta>0$ their inequality gives
\[
 \theta(w-\mathcal P(Z))\le
 \alpha(\mathcal P(L)-w)_++\beta(\mathcal P(G)-w)_+
             +\Delta(S)H_2(\theta,\alpha,\beta),
\]
with positive parts and entropy in bits. The existence theorem there
allows every finite dimension.

\begin{lemma}\label{lem:integer-price}
If an integer tensor $T$ agrees with $Y$ entrywise modulo a prime
$p$, then $\mathcal P(T)\ge w$.
\end{lemma}
\begin{proof}
At two take $B=0,Q=1,L=0$. For any prime, suppose
$\mathcal P(T)<w$. Put $E=Y-T$. In $(T+E)^{\otimes n}$ keep
the terms with fewer than $r=\lfloor\delta n\rfloor$ error factors,
calling their sum $T_n$. For sufficiently small fixed
$\delta\in(0,1/2)$ and some $\eta>0$,
\[
 \mathcal P(T_n)\le n\mathcal P(T)
   +\delta n(\mathcal P(E)-\mathcal P(T))_+
   +n\Delta(S)H_2(\delta,1-\delta)\le n(w-\eta).
\]
Indeed the entropy bounds the number of summands, with all copies
grouped on the original sites. The remainder is divisible by $p^r$.
By the triangle inequality $\|T_n\|_F/\|Y\|_F^n\le 2^{Cn}$
for some $C>0$. Put $Q=\lfloor r\log_2(p)/2\rfloor$ and let $t$
be a nearest multiple of $2^Q/p^r$ to one. Round $t$ to a multiple
$t'$ of $2^{-B}$ with $B=\lceil(C+2)n\rceil$. Use the modular input
on $Y^{\otimes n}$ with
\[
 Z=t'T_n,\qquad G=t(Y^{\otimes n}-T_n),\qquad
 L=(1-t)Y^{\otimes n}+(t-t')T_n .
\]
Now $\alpha$ tends to zero exponentially and $1-\beta$ is bounded
away from zero. Both errors have price at most $nw+\Delta(S)$
by the two-term sum bound. The right side stays bounded while
the left side grows linearly.
\end{proof}

\begin{proof}[Proof of \lem{lem:scaled-wire}]
In a field use the coefficient tensor directly. In the ring case
choose $p^a\Vert m$ at which $c$ is nonzero and write
$c=p^s u\bmod p^a$ with $s<a$ and $p\nmid u$. Lift the circuit
constants to integers. Its coefficient array in degree one in each
block agrees with $p^suY$ modulo $p^{s+1}$, where $Y$ is the product
of equality wires. Scale the output array by $p^{-s}$ times an
integer inverse of $u$ modulo $p$. This gives an integral array
agreeing with $Y$ modulo $p$. By \lem{lem:integer-price} its complex
price supremum is at least the wire price at every placement.
The scaling was on the lifted array over $\mathbb C$.

Use the balanced products of \cite[Lemma E.4 and Proposition E.5]{anthropic}.
For a circuit with $L$ operations, the selected tensor is a sum
over balanced sets $S$ of tensors of matrix rank $O(1+L)$ across
$S$ and its complement. Indeed retain one variable in each selected
block and none elsewhere. At sums expand both summands. At products
expand over ordered disjoint splits of the selected blocks, following
the larger side while the current set has more than $2h/3$ blocks.
The first set of size at most $2h/3$ has size greater than $h/3$.
For a fixed stopping gate and set, collect all complementary
factors before multiplying. The number of used input nodes is also
$O(1+L)$. The argument applies to the lifted circuit before scaling.

Place the end $ij$ of each wire at
$u_{ij}=(e_i-e_j)/\sqrt2$ in $\mathbb R^h$ and the other end at
$-u_{ij}$. The target price is at least $2|E(J)|l$.
For a balanced cut let $v=\sum_{i\in S}\sum_{j\sim i}u_{ij}$.
Internal terms cancel, so $\|v\|^2=\sum_i b_i(S)^2/2$.
Assume $\lambda(J)>0$. Supply the two factors from the sites
$\pm t v/\|v\|$, the positive one for $S$. A wire between the
sites selects a common rank index. From each site use $q$-valued
wires to its assigned ends. Local maps at the two sites supply the
two factor arrays for that index. The price is at most
\[
  2t\log_2(O(1+L))+
          l\big(2|E(J)|-2t\|v\|+O_J(t^2)\big)
\]
by expanding the distances at $t=0$. The finite sum over cuts costs
only $O_J(1)$ more than the maximum on the original end sites.
Compare with the lower bound, divide by $2tl$, let $l$ tend to
infinity and then $t$ decrease to zero. This proves the claimed
exponent. For $K_h$ one has $\|v\|^2=h|S|(h-|S|)/2$.
\end{proof}

\subsection{Cubic graphs for \texorpdfstring{\cor{cor:match-wire}}{the matching bounds}}\label{sec:expanders}
The matching construction needs a cubic graph with many edges across
every balanced cut. We verify that such graphs exist at the required
orders and give the resulting wire exponent.

Take a simple cubic graph $J$ on $h$ vertices with second largest
eigenvalue bounded away from three. Such graphs exist for every
sufficiently large even $h$ by Friedman \cite[Theorem 1.3]{friedman}.
In the three-perfect-matching model simplicity has probability
bounded below. Indeed when avoiding one or two disjoint previous
matchings the factorial moments of the number of forbidden edges
tend to $(d/2)^j$ at each order $j$, for $d=1,2$ previous
matchings. There are $(dh/2)^j+O_j(h^{j-1})$ ordered disjoint
choices, each present with probability
$1/((h-1)(h-3)\cdots(h-2j+1))$. Inclusion--exclusion gives
limiting avoidance probability $e^{-d/2}$. Testing the Laplacian
on a centred indicator gives $\Omega(h)$ edges in every balanced
cut. Thus $\lambda(J)=\Omega(\sqrt h)$.

\clearpage
\section{The structural proof at bounded rank}\label{app:D}
\subsection{How to force a large table pattern}\label{sec:bounded-intro}
We prove the structural step behind both bounded-rank lower bounds. A
large deletion number lets us encode tables of large treewidth while
keeping their coefficient nonzero modulo $p$.

Fix a rank bound $R\ge2$ and a prime $p$. All degrees, boundaries,
paths and deletions refer to the primal graph $P=\Primal(H)$.
In particular, two vertices can remain adjacent after deleting a
third vertex of their only common hyperedge. Put $a_2=2$ and
$a_p=1$ for odd $p$. Thus $s_p(H)$ is the least number of deletions
leaving components of order at most $a_p$. Recall $d_p$ from
\eqref{eq:d}.

\begin{theorem}\label{thm:structure}
For a computable constant $C_R$ depending only on the rank bound,
\begin{equation}\label{eq:struct}
   \tw(P)\le d_p(H)\le
   \begin{cases}
     3s_2(H)+2 &p=2,\\
     s_p(H)&p>2 ,
   \end{cases}
   \qquad
   s_p(H)\le 2^{(d_p(H)+2)^{C_R}} .
\end{equation}

Moreover, if $s_p(H)>2^{(w+2)^{C_R}}$, $w\ge1$, there is
a table pattern of rank at most $R$ and treewidth greater than
$w$ as in \lem{lem:capacity} for the vertex exponent. The
multiplier survives in characteristic $p$ and in characteristic
zero. We allow products of a bounded number of input entries
on a host edge as in the final sentence of that lemma.
\end{theorem}

The diagonal of \eqref{eq:test-row} gives $\tw(P)\le d_p(H)$,
and \sect{sec:lift} gives the two upper bounds on $d_p(H)$.
The problem is to deduce a bound on $s_p$ from a bound on $d_p$.

Here is the obstruction. Identifying vertices in different regions
of $P$ creates a wide graph on which we can put tables. A copy of
$H$ can undo the identifications in several ways. Even two ways
may be fatal at the prime two. For instance, identify positions
$2$ and $5$ in a seven-vertex path, fixing the other labels.
Pairing the four neighbours as $13\mid46$ or as $14\mid36$ restores
the path. Each pairing contributes $-1$ in the calculation below.

We will vary the identification itself. In the main case we group
vertices and sum over all ways of identifying at least two vertices
in each group. Each unwanted partial identification then has
total coefficient zero over the integers. This works even if a
change in one region has to be compensated by a change elsewhere.
The proof has to ensure that every graph used in this sum is wide.

We work with the primal graph. The extra issue for
hypergraphs is to recover literal sets of hyperedges. Replacing
each primal clique by all possible hyperedges could introduce
a factor $|\Aut(P)|/|\Aut(H)|$ divisible by $p$.

\paragraph{Transferring width.}\label{sec:pull}
Suppose the number of assignments on a connected graph $B$ modulo
$p$ is a fixed function of a fixed list of $H$ counts modulo $p$.
Each host vertex is a tag with at most $\nu\ge1$ input values.
For fixed tags, membership
and hyperedges are tested by Boolean combinations of sorts, equalities
and input relations on those values. Then
\begin{equation}\label{eq:pull}
                      \tw(B)+1\le \nu(d_p(H)+1).
\end{equation}
Indeed, use the rational lift of \sect{sec:tri}, fix the image tags
in a homomorphism count and replace each vertex in its bags by its
value positions. Expand the Boolean tests into products of atoms.
Fix sorts and contract equalities within bags. The remaining terms
count partite maps to the input on $B$ with bag size at most
$\nu(d_p(H)+1)$. For $B$ with an edge take the two incidence systems
of \sect{sec:charge} with one initial value per part and all pairs
allowed. Their assignment counts differ by a power of $q\ne p$.
Some query must differ modulo $p$, so some homomorphism term
must differ over the integers. By \lem{lem:incidence} and
\lem{lem:conserve} it has treewidth at least $\tw(B)$. This proves
\eqref{eq:pull}. For a single vertex the bound is immediate.

\paragraph{One reduction for counts and circuits.}
Fix an integer $w\ge1$. We seek a table reduction as in the
theorem that also proves $d_p(H)>w$. If $\tw(P)>w$, the identity
image in \prop{prop:wire-image} gives the polynomial reduction
after removing isolates, which we restore by inclusion--exclusion on
page~\pageref{thm:circuit}. The width follows from the diagonal.
Otherwise we seek an ordinary graph $B$ with
$\tw(B)+1>\nu(w+1)$ for which the same substitutions give both the
assignment polynomial and, on setting weights to one, the count
in \eqref{eq:pull}. We use $\nu=1$ except on long paths, where $\nu=2$.
All multipliers will be integers prime to $p$.

\paragraph{Three ways of finding the tables.}\label{sec:regions}
A region is a connected vertex set of $P$. Its boundary consists of
its outside neighbours. Below, a singly exponential bound in $x$
means $2^{\Poly_R(x)}$ with a computable polynomial independent
of $p$. We use the sum of the parameters when there are several.

\begin{proposition}\label{prop:three}
In the absence of the reductions just described, the following
bounds hold.
\begin{enumerate}
\item\label{small} For $|A|\le b$, the number of components of $P-A$
of order in $[a_p+1,a]$ is singly exponential in $w,b,a$.
\item\label{medium} There is a polynomial $a=a(w,b)\ge3$ such
that for each $N$ the number of disjoint regions of orders in
$(a,N]$ and boundary size at most $b$ is singly exponential in
$w,b,N$.
\item\label{large} Given $a,c$ there is $N_0$ polynomial in
$w,b,a,c$ such that at most singly exponentially many disjoint
regions of boundary size at most $b$ and order above $N_0$ can
each be reduced to components of order at most $a$ by deleting
at most $c$ of their own vertices.
\end{enumerate}
\end{proposition}

\begin{proof}[Derivation of \thm{thm:structure}]
Assume we have found none of the reductions, so $\tw(P)\le w$.
Set $b=2(w+1)$, $L=b+1$, and take $a$ from part~\ref{medium},
\emph{before} choosing the upper size bound $N$.
Pack disjoint connected $(a+1)$-sets maximally in $P$. Let $Z$
be their union and mark one vertex per set. Every component
outside $Z$ has order at most $a$.

Root a width-$w$ tree decomposition, duplicating bags to give
each node at most two children. Assign each vertex to its highest
bag. Repeatedly remove a remaining rooted subtree with at least
$L$ marks but fewer than $L$ in each child subtree. This partitions
the tree into connected parts with between $L$ and $2L+w+1$ marks
except for a possible final smaller part. On contracting the parts,
at least half the nodes of the resulting tree have degree at most two.

Consider such a part with at least $L$ marks. Its interior consists
of the vertices occurring only in that part. The bag intersections
at the at most two cuts have total size at most $b$. They contain
all outside neighbours of the interior and meet every packed set
straddling a cut, since the bags meeting a connected set form
a subtree. Thus some marked set lies wholly inside, and at most
$2L+w+1+b$ packed sets meet the interior. An interior component $U$
containing a whole packed set satisfies
\[
 |U|>a,\qquad |\bd U|\le b,\qquad |U\cap Z|\le c=(a+1)(2L+w+1+b).
\]
Removing $U\cap Z$ leaves components of order at most $a$.
Apply part~\ref{large} above $N_0(w,b,a,c)$ and part~\ref{medium}
up to this threshold. These regions are disjoint, so their number,
the number of parts and $z=|Z|$ are singly exponential in $w$.

At most $wz$ components of $P-Z$ have more than $w$ neighbours
in $Z$. Indeed, contracting the $l$ such components gives
$(w+1)l\le w(l+z)$ by $w$-degeneracy of every minor.
Each remaining component with exact outside neighbourhood $A$
is a component of $P-A$, with at most $(z+1)^w$ choices of $A$.
Write $m$ for the bound in part~\ref{small} with $b=w$. Deleting
$Z$ and all components of order greater than $a_p$ gives
\[
                  s_p(H)\le z+a\big(wz+(z+1)^w m\big).
\]
This is singly exponential in $w$. Taking the contrapositive
gives both required lower bounds, using $w=\max(1,d_p(H))$
for \eqref{eq:struct} and increasing $C_R$ if necessary.
\end{proof}

\subsection{The coefficient of a projection}\label{sec:fractures}

To use a projection for either lower bound, we need its coefficient
after all ways of splitting the labels have been counted. We adapt
the fracture calculation of \cite{fractures,modsub-gr}, using
partition inversion to extract assignments that keep the labels
intact.

\paragraph{The host.}
Keep a set $D$ of vertices fixed, and write $J=P-D$.
Identify some vertices of $J$ to obtain $Q$, with no loops or
repeated edges. Leave isolates fixed. Choose a set $K$ of nonisolated
labels in $Q$ to carry variable domains. Each other label and each
vertex of $D$ has one available representative. Permit specified hyperedges on $D\cup V(Q)$, each using
a clique of $Q$ outside $D$. Include all realizations using one
representative per label and satisfying the input relations on
all pairs of that clique. Pairs outside $Q[K]$ have the full
relation. We may also use full relations within $Q[K]$.

Require all fixed vertices, all labels and every primal pair of
$Q$. We may also require particular hyperedge classes or unions
of classes. A class consists of all realizations of one permitted
hyperedge. To require a primal pair, require the union of the
classes witnessing it. Each requirement means at least one use,
implemented by inclusion--exclusion on deleting the indicated
vertices or edges. Overlap between classes causes no problem.

In each application we check that every surviving $H'$ satisfies
\begin{equation}\label{eq:recognized}
                         \Primal(H')-D\cong J .
\end{equation}
Thus every pair of $Q$ occurs on exactly one pair of actual
vertices, by the edge count. Several hyperedges may witness it.
The fixed isolates exhaust the isolates, so every variable
representative carries an incidence.

\paragraph{Restorations.}
At each $x\in K$, partition the incident edges of $Q$ into $j_x$
nonempty blocks, one per representative. Such a system $\lambda$
is a \emph{fracture}. A restoration also specifies the literal
hyperedges on the split vertices and $D$. They must obey the
permissions and requirements, give exactly the split primal graph
off $D$, and form a copy of $H$. Let $a(\lambda)$ count these
choices, ignoring the input values. Count each edge set once,
regardless of its isomorphisms to $H$.

\begin{lemma}\label{lem:fracture}
The assignment polynomial on $Q[K]$ can be obtained with multiplier
\[
  \kappa=\sum_{\lambda}a(\lambda)\prod_{x\in K} f(j_x),
                   \qquad f(j)=(-1)^{j-1}(j-1)! ,
\]
by a fixed integer combination of copy polynomials of $H$.
Setting the weights to one gives the corresponding count on
ordinary hosts. If $\kappa\ne0\bmod p$ and $\tw(Q[K])>w$,
this gives the required reduction.
\end{lemma}
\begin{proof}
First ignore weights. Order partitions by refinement and take
products over the labels. For a test partition $\pi$ give every
value at $x$ one tag per $\pi_x$-block, even for a singleton
domain at an active label. Every hyperedge witnessing an incidence
requires its designated tag there. If a hyperedge tests several
incidences at the same label, all required tags must agree.
Ignore tags on edges without
such a test.

Fix one restoration $\lambda$. It is compatible precisely when
$\lambda\le\pi$, before testing values. Different representatives
of a label must use distinct tagged values. Excluding coincidences
within each tag by M\"obius inversion gives
\[
                  \sum_{\lambda\le\delta\le\pi}
                         \mu(\lambda,\delta)z_\delta ,
\]
where $z_\delta$ counts assignments of unrestricted base values
to the $\delta$-blocks subject to the pair relations.
Sum over $\pi$ with weights $\mu(\pi,\one)$, where $\one$ is the
one-block partition at every label. Only $z_{\one}$ survives,
with coefficient $\mu(\lambda,\one)=\prod_x f(j_x)$ by the
partition formula in \lem{lem:noloss}. This proves the assertion
for counts.

\smallskip\noindent
\emph{One variable per pair.}\label{sec:mark-pair}
Refine the query by the exact set of projected hyperedge classes
used, requiring those classes and forbidding all others. Sum
over the refinements. A used class with at least two labels
outside $D$ has just one realization in the copy, since its
primal pairs determine all representatives and the remaining
vertices lie in $D$. For each edge of $Q[K]$ choose one witnessing
class in this refinement. On each host edge in that class put
the variable of the chosen tuple, multiplying the variables if
several pairs chose this class. All other weights are one.
Thus each tuple factor occurs exactly once and the same inversion
applies coefficientwise.

For the last assertion use a component of maximum width, putting
singleton domains and weights one elsewhere. The host order is
linear in the listed input size at fixed $H$, and each vertex
uses at most one input value. The bounded products cost at most
$O_H(n^{\operatorname{rank}(H)})$ operations on an $n$-vertex
host, absorbed by the rank bound on page~\pageref{thm:circuit}.
Apply \eqref{eq:pull} and \lem{lem:capacity}.
\end{proof}

\paragraph{What a projection remembers.}\label{sec:pair}
When we permit the images of the original hyperedges, a class
using at least two labels of $Q$ has a unique original hyperedge.
Indeed, each low pair determines its original ends. Requiring
such a class fixes its realization once the incidence blocks
are given. Keep hyperedges wholly in $D$ fixed. The \emph{mask}
of a nonempty set $S\subseteq V(J)$ is
\[
      \mathcal M_S=\{A\subseteq D:S\cup A\in E(H)\}.
\]
Write $\mathcal M_v$ and $\mathcal M_{uv}$ for unary and pair masks.
In particular $\varnothing\in\mathcal M_v$ records a singleton edge.
A neighbour in $D$ may come from a hyperedge with several vertices
in $J$, so we record primal neighbours as well as unary masks.

\paragraph{Short cycles.}
Suppose the simple cycles of $Q$ of length at most $\ell$ are
exactly the projections of the old ones, each projected simply.
Every restoration keeps each such cycle intact. Indeed a restored
cycle projects to a closed trail of distinct edges. A repeated
label before closure would cut out a strictly shorter simple cycle
with two end incidences split, impossible by induction on length.
Projection at the current length is therefore injective on cycles,
then surjective by \eqref{eq:recognized}. In particular incidences
related by a chain of short cycles at a vertex stay together.

\paragraph{Two elementary choices.}
We use a simple cubic bipartite graph $F$ with a proper three-edge
colouring and a $K_k$ minor, for $k=w+2$. Replace each clique
vertex by a cycle of length $2(k-1)$ alternating colours one and
two. Allocate one disjoint consecutive pair per other cycle.
For each two cycles join the allocated pairs by two edges of
colour three respecting the bipartition. Write $h=2k(k-1)$ and
$q=3h/2$ for the vertex and edge counts.

We also use sunflowers, lists of sets whose pairwise intersections
are all the same. From more than $(2u)^{b+1}b!$ sets of size at
most $b$, repetitions allowed, we can select $u$ such sets. Take
$u$ disjoint sets if possible. Otherwise the union of a maximal
disjoint family has size at most $(u-1)b$ and hits all nonempty
sets. Discard fewer than $u$ empty sets, keep sets through a most
frequent element, remove that element and induct on $b$.
A directed conflict graph of maximum outdegree $l$ costs at
most a factor $2l+1$ in selecting independent indices, by
the average degree bound in every induced subgraph.

\subsection{Cancelling partial identifications}\label{sec:pieces}

For part~\ref{medium} of \prop{prop:three}, a partition identity
ensures that some projection has a nonzero coefficient. A density
bound gives every candidate large treewidth, so the surviving
projection supplies the required tables.

\paragraph{A second partition sum.}
Mark vertices called ports in disjoint regions. Divide the ports
into groups of $M$ and identify them in each group $e$ according
to a partition $\theta_e$. A block becomes a label. All other
vertices stay distinct. Write $\mathbf0$ for the discrete partition
and $\one$ for the one-block partition of a group. Use all
projections for which $\theta_e\ne\mathbf0$ in \emph{every} group.

Suppose that in every restoration the $J$-incidences of each
original port stay together. The restoration then specifies a
partition $\rho_e\le\theta_e$ according to which ports still
share a representative. Fix this entire restoration, including
the other incidence blocks and the hyperedges. Suppose it is
allowed under every projection coarser than $\rho$. A block
of $\theta_e$ containing $j$ blocks of $\rho_e$ contributes $f(j)$
to the coefficient in \lem{lem:fracture}. The product at $e$ is
therefore $\mu(\rho_e,\theta_e)$. Summing gives
\begin{equation}\label{eq:partial}
 \sum_{\theta_e\ge\rho_e,\ \theta_e\ne\mathbf0}
      \mu(\rho_e,\theta_e)
       =\bk{\rho_e=\one}-\bk{\rho_e=\mathbf0}.
\end{equation}
For three ports the two relevant rows, provided a full join
is impossible, look as follows up to relabelling.
\[
\begin{array}{c|rrrr|r}
 &12\mid3&13\mid2&23\mid1&123&\text{sum}\\ \hline
 1\mid2\mid3&-1&-1&-1&2&-1\\
 12\mid3&1&0&0&-1&0
\end{array}
\]
The product of \eqref{eq:partial} over groups is valid even when
the allowed restorations in different groups are coupled. We sum
over projections of a \emph{fixed} restoration. If full joins are
impossible and there is a unique restoration with all groups
separate, the sum of the coefficients is a sign, provided that
restoration has no other split. It suffices that every projection
in the sum have width greater than $w$ on its variable labels.
Only the coefficients are being added. The assignment problems
may differ. Enumerate restorations to find a coefficient nonzero
modulo $p$ and use that one projection in \lem{lem:fracture}.

\paragraph{Choosing ports that cannot all stay together.}
Take disjoint regions $U$ of order at most $N$ and boundary size
at most $b$. Put
\[
  d=N+b,\qquad D=\{x:\deg_P(x)>d\},\qquad J=P-D,\qquad \ell=d+2 .
\]
All the regions lie in $J$. At $v$ let $c(v)$ count the classes of
incident edges of $J$ under the equivalence generated by belonging
to a common simple cycle of length at most $\ell$ through $v$.
This number is intrinsic to $J$.

Take a spanning tree of $P[U]$ with a maximum number $L$ of leaves.
Adjoin each low outside neighbour as a leaf by one edge, obtaining
$T$. Two neighbours of $v\in U$ in the same component of $T-v$
lie on a short cycle with $v$. The tree degree sum gives
\begin{equation}\label{eq:leaves}
 c(v)\le\deg_T(v),\qquad
       \sum_{v\in U}(c(v)-2)_+\le L+b-2 .
\end{equation}

Set $L_0=256(w+b+1)^2$. If $L<L_0$, take a diametral path in
$P[U]$. It is induced and has at most $L$ neighbours in the
rest of $U$, since attaching them as leaves and extending to a
spanning tree never decreases the leaf count. A breadth-first tree
also shows $|U|\le1+L\operatorname{diam}(P[U])$. By the path
argument in \sect{sec:path}, a path with boundary size at most
$b+L_0$ and order above a polynomial $P_0(w,b+L_0)$ gives the
required reduction. Thus we can take
\[
                 a(w,b)=3+L_0 P_0(w,b+L_0)
\]
and assume that all regions of order greater than $a$ have
$L\ge L_0$. This fixes $a$ independently of $N$.

Choose an integer
\[
     3\le M\le 3+\lceil\sqrt{2(L+b)}\rceil
        \quad\text{absent among the } c(v),\quad v\in U .
\]
Otherwise summing $1+2+\cdots$ over the required values contradicts
\eqref{eq:leaves}. For each high neighbour of $U$ reserve one
of its neighbours in $U$ as a witness. At least $L-2b$ original
leaves are still leaves in $T$ and are unreserved. Since
$M\le3\sqrt L$, we may choose
\[
                          t=2(w+1)M\le L-2b
\]
of them as ports, with roles $1,\ldots,t$. Each has $c=1$.
Removing all chosen leaves still leaves a connected nonempty tree
in $U$, with one tree edge to each port.

\paragraph{Separating the regions.}\label{sec:separate}
Thin to common $M$ and mutual distances greater than $2\ell$
in $J$. Each distance exclusion costs at most $N(d+1)^{2\ell+1}$
regions. Thin the sets $D_U=\bd U\cap D$ to a sunflower. Call
the names in its core common and those outside the core private.
Reserve $d+1$ neighbours per common name and discard regions
meeting them. Thin again so that ports of each role have the
same common primal neighbours and the same unary masks restricted
to subsets of the core. There are at most
$2^{t(b+\sum_{i=0}^{R-1}\binom bi)}$ choices.

Ensure also that no name private to another retained region
touches the closed $\ell$-neighbourhood of $U$ in $J$.
Draw a conflict from $U$ to the owner of every such name.
The outdegree is at most $N(d+1)^{\ell+2}$, since these low
vertices have total degree at most $d$ and private sets are disjoint.
Use the independent selection above.

\paragraph{Every projection is wide.}
Take $r>2M(t+1)^{2\ell+1}$ remaining regions. We build a bipartite
incidence graph with the regions on the left and the groups on
the right. In each role repeatedly select $M$ regions still unused
in that role, pairwise at current incidence distance greater than
$2\ell$. Make a group of their ports in that role. The new
incidence graph still has girth greater than $2\ell$. Its maximum
degree is at most $t$, so a ball of radius $2\ell$ has at most
$(t+1)^{2\ell+1}$ vertices. While at least $r/2$ regions are
unused in a role, greedy selection of the next $M$ succeeds.
Leave any unused ports unmarked. There are at least
$tr/(2M)=(w+1)r$ groups. In particular two regions occur together
in at most one group. Working backwards through the selections,
including the sunflower bound, requires only singly exponentially
many initial regions in $w,b,N$.

Make all labels of these $r$ regions variable. For each nondiscrete
partition in each group choose one identified pair. Keep the
two tree edges from this pair to the two remaining trees in its
regions. Deleting other port edges and contracting the trees
exhibits a subdivision of a simple graph on $r$ vertices with
one edge per group. Even if more ports share the chosen label,
the two kept edges suffice. The simple graph has more than $wr$ edges,
so its treewidth exceeds $w$ by degeneracy.

\paragraph{Hyperedges common to the projections.}
Every projection is bijective on the edges of $J$. A loop or
a collision at one identified end would contradict distance.
A collision at two identified ends would put two regions together
in two groups, since adjacent ports lie in one region.

Keep and require all hyperedges in $D$ and the projections of all
hyperedges with at least two low vertices. At ungrouped labels
allow and require each original unary mask entry. At a label of
group $e$ allow the union of the masks of \emph{all} ports of
$e$. Require each entry somewhere in the \emph{whole group},
even if its ports project to several labels. Thus the requirement
does not change when labels merge. Forbid all other hyperedges.

These requirements preserve all adjacencies within $D$, including
those witnessed only by edges meeting $J$. Each common name has
its reserved neighbours. A private name has at most one original
port neighbour per group, so retains at least as many distinct
neighbours. Other high names keep all contacts. Hence $D$ remains
the high set by isomorphism, proving \eqref{eq:recognized}.

\paragraph{Why a full join is impossible.}
Every original short cycle projects simply by distance. If a
short cycle in $Q$ changes preimages at a grouped label, record
a step from one region through the group to the other region.
Between changes the lifted segment stays between ports of the
same region by distance. We obtain a nonempty closed incidence
walk of length at most $2\ell$ with no immediate reversal, even
at closure. Indeed a region has only one port in a given group
and the cycle cannot repeat a label. A group can recur at
different labels, but the walk still contradicts girth.

By the short-cycle observation all original classes stay together
in a restoration, and distinct classes stay distinct even on the
same representative. In particular every port star is indivisible.
At ungrouped vertices the class counts can only split into
positive parts. At grouped ports the new counts are the actual
block sizes, at most $M$. Consequently the invariant
\[
                          \sum_v(c(v)-M)_+
\]
cannot increase anywhere and would strictly decrease if a vertex
with more than $M$ classes split. No such split occurs. No original
variable vertex had exactly $M$ classes, and fixed vertices keep
their class counts. Invariance of the number with exactly $M$
classes therefore excludes every full join.

\paragraph{The surviving restoration.}
Name every low edge by its original edge of $J$. A restoration
records its blocks of incidences at ungrouped labels, the actual
port partitions $\rho_e$ and the literal hyperedges on these
representatives and $D$. Before choosing any input values or witnesses for variables,
this list determines one fracture for each coarser projection.
Every low pair still identifies its original ends. Merging unary
classes at the projected label leaves the literal edges on
distinct representatives distinct. Both the permissions and the
requirements for these classes refer to whole groups. Thus \eqref{eq:partial}
applies.

When all $\rho_e$ are discrete, the vertex count leaves no room
for another split. In the resulting fixed $J$ compare the invariant
\[
 \sum_{\{x,y\}\subseteq V(J),\ 1\le\operatorname{dist}_J(x,y)\le\ell}
               |N_P(x)\cap N_P(y)\cap D| .
\]
A gained neighbour at a port must be private to another region
of its group. It forms no new pair with an old contact by
separation. Two nearby gains of the same name would occur in
one region and repeat a pair of regions in two groups. Each loss
destroys a pair with the distinct reserved witness in the same
region, at distance at most $N-1$. Hence there are no losses and
the primal edge count excludes gains. A transferred unary entry
using only common names was already allowed by agreement on the
core. All other transfers would introduce a new neighbour.
The total hyperedge count now forces the original decoration.

There is exactly one surviving list. The sum of the coefficients
is $(-1)^{\#\text{groups}}$. This proves part~\ref{medium}.

\subsection{Repeated components and one spare copy}\label{sec:small}

Small components can have too few ports to force large treewidth
by the preceding construction. For part~\ref{small} of
\prop{prop:three} we use spare copies to cancel unwanted joins
and retain the prescribed cubic graph.

\paragraph{Forcing one type.}
Let $|A|\le b$ and consider components of $P-A$ of orders in
$[a_p+1,a]$. Put $d=a+b-1$, $D=\{x:\deg_P(x)>d\}$ and $J=P-D$.
These components avoid $D$. At most $bd$ touch $A-D$. The others
are whole components of $J$ with outside neighbours in $D_0=A\cap D$.

For a component of $J$ record its shape $B$ as an ordinary graph
and its type $T$ by recording all hyperedges meeting it, up to
automorphisms of $B$ fixing the high names pointwise. Types using
only $D_0$ form a short list. There are singly exponentially many
choices of shape and listed type in $a+b$, since the relevant
edges have size at most $R$ on at most $a+b$ vertices.

For a frequent shape $B$ let $m_U$ count its components of each
type $U$ on \emph{all} of $D$. Let $r_0$ be a polynomial upper
bound on the number of copies needed below. Sort the multiplicities
on the short list for $B$, adjoining zero. If any entry exceeds
the list length times $d+r_0+1$, two consecutive entries differ
by more than $d+r_0$. Fix a type $T$ at the upper end of such
a gap. A singly exponential initial supply suffices by pigeonholing.

Replace $r\le r_0$ copies of this type by variable labels,
projecting their primal edges bijectively. Require these primal
pairs, and allow the projections of the original hyperedges
of the $r$ copies, using only $D_0$ as high names. Force every
remaining vertex and hyperedge of the background. Spare copies
of $T$ keep each affected high name above degree $d$ and preserve
even high pairs witnessed through removed components. Thus
\eqref{eq:recognized} holds. Cancelling fixed components leaves
exactly $rB$ on the variable vertices.

An isomorphism can permute $D$, so the variable type vector is
$m^\sigma-m+r\mathbf e_T$ for a permutation of the full vector.
It vanishes off the short list. Hence the entries on the short
list have the same multiset in $m^\sigma$ and $m$. A decrease at
$T$ would be larger than $r$ by the gap. All $r$ variable
components therefore have type $T$. Conversely any such
restoration gives $H$.

\paragraph{The exceptional shape.}
If $B$ is a single edge we are at an odd prime. Place one copy
on each edge of the cubic bipartite graph $F$ of \sect{sec:fractures},
with the same orientation of the type by the bipartition. Each
label must split into three singleton incidences to restore the
matching. Each edge has precisely its original permissions on
the pair and at both ends, so type $T$ forces the original edge
set. The coefficient is $f(3)^h=2^h$, a unit at every odd prime.
This explains the different cutoff at two.

\paragraph{Three ports.}
Let $B$ have at least three vertices and $m$ edges. Place a
central copy at each vertex of $F$, with three distinct ports
indexed by edge colour. If $B$ is not a path, choose all three
noncut. This is possible on a cycle, and otherwise a three-edge
star extends to a spanning tree with at least three leaves.
For a path choose both ends and one internal vertex.

Along each edge of $F$ insert a chain of $l=2m$ further copies
with two distinct noncut ports each. Consecutive copies, including
the central ends, share one label at the corresponding ports.
Call each shared label an interface. No other vertices are
identified. Independently at any subset of the $q(l+1)$ interfaces
we may attach one more copy of $B$ by a noncut port. Thus
$r_0=h+q(2l+1)$ suffices, using $m\le\binom a2$ for a uniform
bound. Every resulting label graph contains $F$ as a minor.
The central copies are disjoint and the chains give internally
disjoint connecting paths.

Cycles of length at most $m$ stay in individual copies, since
a cycle using several must traverse a whole chain. Hence all
cycles internal to the copies survive every restoration by
\sect{sec:fractures}. At a noncut port the original star stays
together, since any two neighbours are connected avoiding the
port. In particular an attached copy has only one block through
which it can reach the rest. Any fragment away from that block
would be a whole restored component with fewer than $m$ edges.
Thus the attachment lies in one component. Its $m$ edges exhaust
that component and its order excludes any internal split.
It contributes one separate block at the interface.

\paragraph{Choosing the masks.}
Use a fixed realization of $T$ in every copy. When two noncut
ports meet, give them the same role in this realization. Along
a chain alternate the central role with a second noncut role at
successive interfaces. Since $l$ is even the last role matches
the first. Attach a spare by that same role. This adds no unary
permission to an existing label. Hyperedges with at least two
low vertices are confined to their original copy by the low pairs.

For a path the internal role $i$ meets a chain endpoint $u$.
Writing $\bar v$ for the reflected position, choose $i$ and $u$
within their respective pairs so that
\[
           |\mathcal M_i|\ge|\mathcal M_{\bar i}|,\qquad
           |\mathcal M_u|\ge|\mathcal M_{\bar u}|.
\]
On that chain alternate the endpoints starting and ending at $u$.
At the two exceptional interfaces permit
$\mathcal M_i\cup\mathcal M_u$ and attach spares by $u$.
Each individual copy now has at most one position $v$ with
enlarged permissions. An intact path has only its original
decoration. Indeed a different decoration of type $T$ must be
the reflection, and must add an entry somewhere since the total
number of hyperedges is unchanged. It can add only at $v$.
Since $|\mathcal M_v|\ge|\mathcal M_{\bar v}|$, such a gain
under reflection requires a loss at $v$ and hence a gain at
$\bar v$, whose permissions were unchanged. A fixed middle
position cannot gain at all. Without enlarged permissions
the edge count alone forces uniqueness for every intact copy.

\paragraph{Summing over the attachments.}
We can now delete or insert any of the spares in a restoration
uniquely. The original copies retain exactly their permissions.
The unused spares are fixed in the background. At an interface
with $j$ blocks before attachment the two choices give
\[
                 f(j)+f(j+1)=(1-j)f(j).
\]
This vanishes at $j=1$ and equals one at $j=2$. In the sum over
all subsets, every interface between noncut ports therefore
separates the two stars. At an internal path port the two arms
end at already separated endpoints. If the two arm incidences
split and at least two blocks remain, one arm is left alone at
the interface. Its component would have fewer than $m$ edges.
Thus here too the original two stars separate intact.

All original copies are now separate. Each has exactly $m$
edges so cannot split further, and its decoration is forced.
The sum of the coefficients is one. Some projection with
the required width therefore works by \lem{lem:fracture}.
This proves part~\ref{small}.

\subsection{Three small components at one centre}\label{sec:large}

For part~\ref{large} of \prop{prop:three}, the components are
small only after a separate deletion inside each region. We use
one vertex of that deletion as a centre and connect the centres
according to the same cubic graph $F$. This time the primal
graph itself will force the unique restoration.

\paragraph{Selection.}
Put $k'=b+c$, $d=a+k'$, $m=(q+1)d+b+3h+1$. Call
$Y=\{v:\deg_P(v)>d\}$ the high vertices. In region $U_i$ let
$A_i=\bd U_i$, let $Z_i$ be the deletion of size at most $c$,
and put $B_i=A_i\cup Z_i$. For $|U_i|>a$ every component of
$P[U_i-Z_i]$ touches $Z_i$. Each has order at most $a$, has
outside contacts only in $B_i$ and consists entirely of low
vertices. We call these components units.

Discard the units touching low vertices of $B_i$, at most $k'd$.
The remaining units are whole components of $P-Y$. Discard any
of these touching a name or pair of names in $B_i$ witnessed by
fewer than $m$ such units, counting before this second discard.
This costs at most $(k'+\binom{k'}2)(m-1)$ units. Thus
\[
             N_0=a+c+a\big(k'd+(k'+\tbinom{k'}2)m+3ac\big)
\]
suffices to find in each larger region three remaining units of
one order $s$ touching a common $z_i\in Z_i$, by pigeonholing
on order and contact. If $c=0$ no such region exists. Assign the
three units the three colours of $F$. For $s=1$ the port is the
unit itself. Otherwise choose a vertex $u$ of each unit touching
$z_i$ and a noncut port different from $u$, possible by taking
a leaf of a spanning tree.

Thin so that no $A_i$ meets another selected $U_j$ (conflicts
of outdegree at most $b$), then so that the $A_i$ form a sunflower
with core $A_*$. Now $B_i\cap B_j=A_*$ for distinct indices.
Put $D=A_*\cap Y$. Thin to common $s$ and identical primal
neighbours in $D$ and unary masks on $D$ at each port colour.
As in \sect{sec:pieces}, a singly exponential supply suffices
to retain $h$ regions.

\paragraph{Projection.}
Here $J=P-D$ includes the private high vertices, in particular
the centres $z_i$. Make each centre and its three chosen units
variable. Pair ports of the corresponding colour along each edge
of $F$, and identify the two ports in each pair. The only possible
collisions of primal pairs are at a paired port and a common
high name in $D$. Indeed the units are disjoint low components,
all private contacts belong to just one region and $F$ is simple.
Thus the edges of $J$ project bijectively. Permit and require
every projected hyperedge class. The variable graph contains
a subdivision of $F$, following paths through the chosen units
from each centre to its three ports.

We verify \eqref{eq:recognized} directly, since the centres
themselves might in principle split. In a surviving copy there
are $q$ vertices beyond one per label. Each fixed high vertex
stays high. Any losing distinct neighbour labels had at least
$m$ witnesses and loses at most $q$. Each centre retains at least
$m$ distinct neighbouring labels since it is private. It has at
most $q+1$ representatives, hence a high one. By isomorphism
each high label has exactly one high representative and all
remaining representatives are low.

The distinct compulsory low-low pairs exhaust the number of
edges between low vertices. In particular any extra low
representative of a centre is isolated among the low vertices.
Every compulsory high-low pair uses the high representative.
The possible high-high pairs exhaust the required number as well.
All unselected low components remain intact with their contacts.

\paragraph{No new private contact.}
For high $x,y$ let $n_{xy}$ count low components touching both.
Compare, via the high labels, the invariant
\[
                     \sum_{\{x,y\}\subseteq Y}\min(b+1,n_{xy}).
\]
A pair losing a witness in a selected unit had at least $m$
witnesses, so remains saturated since $m-3h\ge b+1$. No summand
can decrease, hence none can increase. For $y\in Y-B_i$ we had
$n_{z_i y}\le b$, since every witnessing component must meet
$A_i$ on its way out of the region. All those witnesses are
unselected. Thus no new low component made from the chosen units
can touch both $z_i$ and such a $y$.

When $s=1$, the two centre contacts at each paired label must
therefore separate, exhausting the $q$ extra vertices. When $s>1$,
cancel the unchanged low components. All remaining ones have order
$s$. Each link has $2s-1$ low labels with no low edges to other
links, so uses at least $2s$ vertices. Again the budget is exhausted.
The split must be at the port, since otherwise the intact opposite
unit of size $s$ would be connected to an extra low vertex. Each
side minus its port is connected, so the two sides attach to
separate representatives. The chosen vertex $u$ retains its
contact to the centre.

Any new high neighbour on side $i$ would belong to $B_j-B_i$
by agreement on common names. This is forbidden by the preceding
invariant. Edge count thus restores all contacts. We have
recovered the literal primal graph, including \eqref{eq:recognized}.
Hyperedges with two or more vertices in $J$ are now forced by
their pairs, and the unary masks on $D$ agree at paired ports.
The total hyperedge count forces the original decoration.
There is just one fracture, with coefficient $(-1)^q$.
This proves part~\ref{large} by \lem{lem:fracture}.

\subsection{Long paths with small boundary}\label{sec:path}

The one remaining case in \sect{sec:pieces} is a region with few
leaves in every spanning tree. Here we adapt the path construction of
\cite[Lemmas 11--13]{cdh}. We keep the signs integral so that
the same construction works for the counts and the polynomials.

\begin{lemma}\label{lem:path}
There is a polynomial $P_0(w,b)$ such that an induced path in $P$
of order greater than $P_0(w,b)$ with at most $b$ outside neighbours
gives the required reduction with $\nu=2$ in \eqref{eq:pull}.
\end{lemma}
\begin{proof}
\emph{Partite assignments from paths with prescribed ends.}
Let $B$ be the four-regular torus $C_n\square C_n$ with one
wraparound edge removed, $n=2w+8$. It contains an $n$ by $n$
grid and has treewidth at least $n-1$. An Euler trail
$v_0,\ldots,v_m$ between its two degree-three vertices visits
each vertex exactly twice.

For a partite input on $B$, at position $i$ and value $x$ for $v_i$
make a directed entry $a_{i,x}$ and exit $b_{i,x}$ with an arc from
entry to exit. Connect the two entries for the same vertex and value
in both directions, and similarly the two exits. Give the exit-exit
arcs weight $-1$ and all others weight $1$. Add arcs
$b_{i,x}\to a_{i+1,y}$ for allowed pairs. A source $s$ points to
the first entries and the last exits point to a sink $t$.
Figure~\ref{fig:signs} shows the two cancellations.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.18cm,y=.8cm,mainline,>=Latex]
\foreach \x/\lab in {0/{\text{Direct}},4/{\text{Both switches}},8/{\text{One switch}}}{
 \begin{scope}[xshift=\x cm]
 \draw[->] (0,1.3)--(1.9,1.3);\draw[->] (0,0)--(1.9,0);
 \draw[<->] (0,0)--(0,1.3);\draw[<->] (1.9,0)--(1.9,1.3);
 \node[desc] at (2.24,.65) {$-1$};
 \node[txt] at (.95,1.95) {$\lab$};
 \end{scope}}
\begin{scope}[draw=accent,line width=1.6pt]
\draw[->] (0,1.3)--(1.9,1.3);
\begin{scope}[xshift=4cm]\draw[->] (0,1.3)--(0,0)--(1.9,0)--(1.9,1.3);\end{scope}
\begin{scope}[xshift=8cm]\draw[->] (0,1.3)--(0,0)--(1.9,0);
\draw[->,draw=warm,densely dashed] (0,1.3)--(1.9,1.3)--(1.9,0);\end{scope}
\end{scope}
\foreach \x in {0,4,8}{
 \begin{scope}[xshift=\x cm]
 \foreach \a/\b in {0/0,0/1.3,1.9/0,1.9/1.3}\node[dot] at (\a,\b) {};
 \end{scope}}
\end{tikzpicture}
\caption{Two positions of the same value. Entries are on the left.
A single visit at the same position cancels across lengths (first
two pictures). A visit that changes position cancels at the same
length (right).}\label{fig:signs}\end{figure}

Sum the products of weights on simple directed $s$--$t$ paths of
lengths $2m+3$ through $4m+5$ edges. A visit changing position inside
a four-vertex group uses three vertices, leaving no room for any
other visit there. The first such change can switch at either end,
with equal lengths and opposite signs. After this cancellation the
paths visit all positions in order. They are in the stated interval,
using $m+2$ external arcs and one or three internal arcs per position.
A singly visited group allows a direct route and a detour of
opposite weight. Two visits force both direct arcs. Thus for each
sequence of values the possibilities cancel unless the same value
is used at both occurrences of every vertex, in which case there
is a single route of weight one. The total is $z_B(X)$.

For the polynomial version give each arc from position $i$
to $i+1$ the variable of its allowed tuple. Call these arcs
transitions of colour $i$. The cancellations preserve the
transition sequence, so the same argument gives the assignment
polynomial. We force each colour to occur once in the undirected
queries. This does not affect the answer since all paths remaining
after the first cancellation already have this property.

\medskip\noindent
\emph{One undirected simulation for counts and weights.}\label{sec:mark-path}
Fix the directed length $l$ in the stated interval. Replace
each directed vertex $z$ by the single edge $z^-z^+$ and each
arc $z\to y$ by a private path from $z^+$ to $y^-$. A transition
has length $L+1+D'$ and any other arc has length $L+1$. Request
a simple $s^-$--$t^-$ path of length
\[
       l(L+2)+mD',\qquad D'=l+1,\qquad L=(l+1)(D'+2).
\]
With $b'$ whole arc paths, $t'$ transitions and $a'$ single edges,
the length is $b'(L+1)+t'D'+a'$, where $a'\le b'$ since single
edges cannot be consecutive and the last edge belongs to an arc
path. If $b'<l$ even the maximum falls short. If $b'>l$ the minimum
exceeds the request since $m\le l$. Hence $b'=l$. Reducing modulo
$D'$ after subtracting $l(L+1)$ gives $a'=l$, then $t'=m$.
Alternation forces the correct direction and simplicity on
directed vertices, since each intermediate visit uses both signs
and $t^+$ cannot be reached without $t^-$. Require all transition
colours by inclusion--exclusion. Each now occurs exactly once.

Replace each negative arc by $z$ internally disjoint private paths
of the indicated length, for $0\le z\le l$. The resulting count
$g(z)$ has degree at most $l$ in $z$, since each traversal has
$z$ choices independently and there are only $l$ traversals.
The vanishing $(l+1)$st finite difference at $-1$ gives
\[
                g(-1)=\sum_{z=0}^l(-1)^z\binom{l+1}{z+1}g(z).
\]
This holds with the transition variables still present.

Each query vertex needs at most two input coordinates. The terminals
are fixed tags. The required path orders $j=l(L+2)+mD'+1$ are
polynomial in $w+1$.

\medskip\noindent
\emph{Finding a uniquely completable interval.}
Let $P'$ be the long induced path in $P$, $A=\bd V(P')$,
$d=b+2$, $D=\{x:\deg_P(x)>d\}$ and $J=P-D$.
Mark both ends of $P'$ and all neighbours on it of $A-D$.
For each vertex of $A\cap D$ choose $d+1$ distinct neighbours
and one witnessing hyperedge for each such pair. Mark every path
vertex in these witnesses. There are at most
$2+bd+2b(d+1)$ marks since a hyperedge contains at most two vertices
of an induced path. Thus each affected high vertex keeps at least $d+1$ neighbours
even if a chosen witness for a high pair uses the path.

If $P'$ exceeds a polynomial bound, for each required $j$ there is
an unmarked interval $I$ of
$n'=(j+b+12)^4$ consecutive vertices. These vertices have degree
two in $J$. No hyperedge involving one of them can contain three
vertices of $J$, since its two neighbours on the path are nonadjacent.
Record the masks on the $n'$ vertices and the $n'-1$ intervening
pairs, alternating in their order. Allow replacements by families
of subsets of $A\cap D$ respecting rank, with the pair masks
nonempty. Keep all other edges fixed. Retain only words giving a
hypergraph isomorphic to $H$. In these models $D$ remains the high
set because of the protected witnesses, and $J$ is unchanged.

We bound the number of literal words. On every component induced
in $J$ by the vertices of degree two, record the alternating word
of all vertex and successive pair masks. These components are
lines or circles, allowing a one-vertex line. Allow independent
renamings of $D$ and reversal in each word, and rotations of
circles. The multiset of word orbits is invariant. Only one word
was altered, hence its orbit is unchanged.

Put $N'=2n'-1$. On a line there are at most two restrictions up to
renaming. On a circle write $u$ for the original word and also use
$I$ for its $N'$ consecutive positions. At most $2N'-1$ rotations
$g$ have $gI\cap I\ne\varnothing$. For two other admissible rotations
$g,h$, the word $hu$ agrees with $u$ up to renaming off $I$. Thus
$ghu$ agrees with $gu$ up to renaming on $I$, which avoids $gI$.
The same reasoning for $hgu$ and commutation imply that $gu,hu$
agree up to renaming there. For reflections take any admissible
reflected model as a new reference and repeat for rotations.
This gives at most $4N'$ restrictions up to renaming. At most
$b!$ literal name assignments are possible for each since all
names on the interval must belong to $A\cap D$.

Among $M$ distinct words some word is specified by at most
$\lfloor\log_2 M\rfloor$ positions. At a varying position keep a
least frequent occurring symbol and iterate. Use this isomorphic
model of $H$, marking the specified vertices, both ends of each
specified pair, and both ends of $I$. Since $M\le8n'b!$, there
are at most $2(j+b+12)^2$ marks, leaving a run $K$ of $j$ unmarked
vertices. All masks at $K$ and on its two connecting pairs to
the adjacent vertices $u,v$ in $I$ are uniquely determined
when the rest of the model is fixed.

\medskip\noindent
\emph{Inserting an input path.}
To count paths of order $j$ with prescribed distinct ends $x,y$
in an ordinary graph, put it disjoint from the fixed vertices
off $K$ and add connectors $ux,vy$. Keep and require every fixed
vertex and every hyperedge disjoint from $K$. Allow all unary
masks at input vertices and all pair masks on input edges and
the two connectors, using names from $A\cap D$ up to rank $R$.
Require the connectors as primal pairs. These instructions describe
ordinary hypergraph queries by inclusion--exclusion.

In any surviving copy $D$ is still high and exhausts the high
vertices by isomorphism. In the primal graph off $D$ all fixed
vertices have their original degrees, including $u,v$ because
of the connectors. Exactly $j$ selected input vertices remain, all
of degree two including the connectors. On the input side they
form an $x$--$y$ path and possibly cycles. The path alone restores
the original connectivity on fixed vertices. Extra cycles would
increase the component count of $J$. Reading the path from $x$ to
$y$ now leaves one literal completion by the word argument, and
every path admits it.

\medskip\noindent
\emph{Placing the variables.}
For each transition path designate one private pair of consecutive
internal vertices. Split by the exact nonempty pair mask used
on the selected designated pair of each colour. This uses only
a pattern-dependent number of queries. For a chosen mask forbid
all other entries on all designated pairs of that colour and
require each chosen entry somewhere on those pairs. Only one
designated pair is used, so each requirement concerns that pair.
On one selected mask entry put the variable for the transition's
allowed input pair. This puts exactly one variable per colour.

The signed paths therefore realize the assignment polynomial
on $B$, including exactly one variable per table. The number of
host vertices is linear in the listed input size for fixed $H$,
since the private paths are needed only for a listed pair or a
single value. With all tuple weights one the same queries give
$z_B(X)$ over the integers. Each host vertex uses at most two
input values and $\tw(B)+1>2(w+1)$, as required.
\end{proof}

All parts of \prop{prop:three} are now proved. Together with
\eqref{eq:rankcompare}, \thm{thm:structure} gives the claimed
implication from unbounded $s_p$ to unbounded $\omega_p$.
The single edge in \sect{sec:small} is the only component shape
for which our coefficient requires an odd prime. At two we may
leave precisely these edges and isolated vertices after deletion.

\clearpage
\section{Separating primes from their powers}\label{app:E}
\subsection{One common factor for arbitrarily many merges}\label{sec:affine}
At bounded rank, unbounded width at a prime power forces
unbounded width already at the prime. To see the opposite
behaviour, we need images of large width with coefficients
divisible by $p$ but not by $p^2$. If every vertex identification
contributes a separate factor of $p$, we lose the term after
two such identifications. We construct a rigid pattern where
the first identification releases a group of order $\ell$,
and all further ones release factors coprime to the primes
we are tracking.

\subsubsection{The permutation calculation}
We first realize the common factor $\ell$ as the number of choices for
a single permutation parameter shared by all merges. Counting the
remaining choices gives the multiplier for each image.

Fix $\ell\ge1$ and $b\ge2$ with $t=b^\ell-1\ge2$. In the cyclic
group $V=\MZ{t}$ let $J=\{1,b,\ldots,b^{\ell-1}\}$. These are
$\ell$ distinct units forming a multiplicative subgroup. In
particular $b$ has order $\ell$. Take $N\ge3$ distinct named
copies $Y_i$ of $V$ and distinguish the values
\[
             w_1=1,\qquad w_2=\cdots=w_N=0 .
\]
We want the permutations of these sets to be precisely
\begin{equation}\label{eq:affine}
         y_i\longmapsto c y_i+d_i,\qquad
         c\in J,\quad d_i\in V,\quad \sum_i d_i=0,
\end{equation}
before the distinguished values are required fixed.

Here is a short list of ternary relations realizing this action.
Use $P_1=Y_1$, and take separate named copies $P_i$ of $V$ for
$2\le i\le N-2$. Write $u_i$ for their values, with $u_1=y_1$.
Use all tuples in each of
\begin{align}
 u_{i-1}+y_i&=u_i && (2\le i\le N-2),\label{eq:prefix}\\
 u_{N-2}+y_{N-1}+y_N&=0 ,\qquad
 u_{N-2}+y_{N-1}+y_N\in J .\label{eq:final}
\end{align}
The last two are separate relations. For $N=3$ there is no prefix
relation. The sum of the numbers of tuples is
$T=(N-2+\ell)t^2$.

\begin{lemma}\label{lem:action}
The permutations respecting the named sets and the relations are
exactly \eqref{eq:affine}, with unique action on the prefix sets.
The subgroup fixing the distinguished values in all but $r$
specified sets $Y_i$ has order
\[
            g(r)=\begin{cases}
                      1&r=0,\\
                      \ell\, t^{r-1}&r>0 .
                  \end{cases}
\]
\end{lemma}
\begin{proof}
For permutations satisfying $f(x)+g(y)=h(x+y)$, subtract the
values at zero and set either argument to zero. The three
normalized permutations coincide and are additive, so they are
multiplication by a common unit of $V$. A zero-sum relation gives
the same conclusion by replacing $h(z)$ by $-h(-z)$. The relations
share successive prefix sets, so all multipliers agree. The
translations at prefixes are the partial sums of the $d_i$ and
the last zero-sum relation requires total zero. The last relation
with $J$ requires $cJ=J$, exactly $c\in J$. All these choices work.

Fixing the distinguished value means $d_i=(1-c)w_i$. When all
are fixed, summing gives $1-c=0$, so the action is trivial.
Otherwise choose $c$ freely and all but one of the $r$ free
translations. Their total determines the last.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=.73cm,draw=ink,font=\small]
\foreach \x/\lab in {0/1,1/2,2/3,3/4}{
 \node[ink] at (\x,.74) {$Y_{\lab}$};
 \foreach \y in {0,1,2}{
  \draw[fill=pale,draw=accent] (\x,-\y) circle (.20cm);
  \node[accent] at (\x,-\y) {$\y$};}
}
\foreach \x/\y in {0/1,1/0,2/0,3/0}{
  \draw[warm,very thick] (\x,-\y) circle (.25cm);
}
\node[anchor=west,align=left,text=quiet] at (3.65,-1) {
$t=3,\ \ell=2,\ J=\{1,-1\}$\\[2pt]
All four points fixed gives $1$ choice.\\
Free one point and there are $2$ choices.\\
Free two points and there are $6$ choices.\\
Free all four and there are $54$ choices.};
\end{tikzpicture}

\small The four named sets illustrate the action alone. Every positive
number of released constraints costs exactly one factor of two.
\end{center}

\subsubsection{An ordinary rigid uniform hypergraph}
We now encode the named sets and relations by edges of one size. The
encoding must fix every vertex before any merge and allow exactly the
intended permutations afterwards.

Let $B$ be an arbitrary simple base hypergraph on an ordered set $X$
of $k\ge3$ vertices with $h$ edges. Index the $N=\binom k2$ pairs
$x_i<x'_i$ by $i$. Use the construction above. All naming will
be forced by edges. For a partition $\pi$ of $X$ into blocks
independent in $\Primal(B)$ set
\[
 r(\pi)=\sum_{A\in\pi}\binom{|A|}{2},\qquad
 \mu(\pi)=\prod_{A\in\pi}(-1)^{|A|-1}(|A|-1)!,
 \qquad z(\pi)=\mu(\pi)g(r(\pi)).
\]
Write $B/\pi$ for the block image, with duplicate edges suppressed.

\begin{theorem}\label{thm:affine}
There is a connected rigid uniform hypergraph $H=H(B,\ell,b)$
with $O(1+k+h+Nt+T)$ vertices and edges, linear in its rank.
For every such partition the strong image $F_\pi$ identifying
just those blocks satisfies
\begin{equation}\label{eq:coordinate}
                           c_H(F_\pi)=z(\pi).
\end{equation}
For every integer $d\ge2$,
\begin{equation}\label{eq:squeeze}
  \max_{\pi:\ d\nmid z(\pi)}\emb(B/\pi)
      \ \le\ \omega_d(H)\
      \le\ 2+\max_{\pi:\ d\nmid z(\pi)}\subw(B/\pi).
\end{equation}
\end{theorem}
\begin{proof}
We enforce names by a rigid tree, and pad the resulting
edges to the same size.
There are $g_0=(2N-3)t$ vertices in the sets $Y_i$ and the new
prefix sets. Take a further set $R$ of
\[
       r_0=20+k+h+2N+g_0+T
\]
vertices and on it the tree with three arms of lengths
$1,2,r_0-4$ at a common centre. This is rigid. Allocate distinct
tree vertices $a_x$ for $x\in X$, $a_e$ for base edges, one name
for each $Y_i$ and each new prefix set, and three tags
$\alpha,\beta,\eta$. Use a fixed order on the arms.
Write $U$ for the union of $R$ and all the named sets of values.
The rank will be $M=|U|=r_0+g_0$. Take a new ordered set $C$ of
$M-2$ vertices, and let $C_j$ denote its initial segment of length
$j$. The vertex set is the disjoint union of $C,U,X$.

\paragraph{Edge list.}
Include $U$. Pad each of the following pairs by all of $C$.
\begin{itemize}
\item All tree edges, each $a_x x$, and every pair between a
value and the name of its set.
\item In $Y_i$, join the distinguished value $w_i$ to $x_i$,
and every other value to $x'_i$.
\end{itemize}
For each $v\in C$ include $(C-\{v\})\cup T_v$ where the $T_v$
are distinct triples of $R$ covering $R$, for example the first
$M-2$ triples in lexicographic order. The first $r_0-2$ suffice
to cover and $\binom{r_0}3\ge M-2$.
For each tuple of \eqref{eq:prefix} and the zero-sum relation of
\eqref{eq:final}, include its three values with $\alpha,\beta$
and $C_{M-5}$. For the last relation with $J$ use $\alpha,\eta$
instead. The three named sets of a tuple determine the positions
and the index. Finally include
$C_{M-1-|e|}\cup\{a_e\}\cup e$ for each edge $e$ of $B$.
All are ordinary sets of size $M$. The names prevent duplicate
edges, even if base edges coalesce on the blocks of $\pi$.
The construction is connected, covers all vertices, and has
the claimed size.

\paragraph{Recognizing a surjection.}
Consider a strong map $H\twoheadrightarrow F_\pi$ onto vertices
and edges. No edge was lost, so the edge map is bijective. Each
element of $C$ misses at most $T+h+2$ edges. Every other vertex
in $F_\pi$ misses at least $r_0-4$ padded tree edges. Degrees
cannot drop under the map, so $C$ maps to $C$, and bijectively
since it lies in an edge. Then $U$ is forced by the only edge
avoiding $C$. All edges on $C\cup U$ have been used, so $a_x x$
forces the image of $x$ outside $C\cup U$.

Within $C\cup U$ the edges missing just one vertex of $C$ recover
$R$ by the union of their triples. The padded pairs within $R$
fix the tree pointwise, and the distinct triples fix $C$
pointwise. The pairs to $a_x$ now force each $x$ to its block.
In particular different partitions yield different image types.
The names recover all sets of values. The tuple edges enforce
exactly the relations of \lem{lem:action}. For a pair in distinct
blocks its distinguished value must be fixed. For a pair in one
block that condition disappears, because every value in the set
is now joined to that block. Thus the number of maps is precisely
$g(r(\pi))$. For the discrete partition this proves rigidity.

\paragraph{The coordinate.}
The pattern and the image have the same number of edges
and no isolates, so \lem{lem:noloss} applies.

Our maps all have
the same kernel. This gives \eqref{eq:coordinate}, and the trace
on the blocks is $B/\pi$ up to singleton guards, giving the lower
bound in \eqref{eq:squeeze}.

\paragraph{All the other images.}
Count injective maps of the rigid $H$ to an arbitrary host. Keep
the vertices of $C\cup U$ injective and keep $X$ off their images.
Remove injectivity on $X$ alone by partition inversion. The term
for $\pi$ has multiplier $\mu(\pi)$ and counts all maps constant
on each block, with no restriction between blocks. A block meeting
a base edge twice gives no maps. Otherwise the group in
\lem{lem:action} fixing the distinguished values for the pairs
in distinct blocks acts freely on these maps by permuting the
values in $U$. All tests are respected because vertices in one
block have equal images, and injectivity on $U$ gives freeness.
The count is therefore divisible by $g(r(\pi))$ on every host.
Omit all summands with $d\mid z(\pi)$ to obtain an integer lift.

Expand the remaining inequalities. Each equality involves at
least one anchor in $C\cup U$. The images of the anchors in
every nonzero source are covered by $U$ and one padded tree
edge. After deleting them the residual source is a trace of
$B/\pi$ up to singleton guards. Apply the lift bound of
\lem{lem:anchor} to prove \eqref{eq:squeeze}. This argument
controls even identifications involving the anchor vertices and
images with edge losses.
\end{proof}

\subsection{Realizing prescribed precisions}\label{sec:joint-spectrum}
We use the common factor to choose the first power of each prime at
which width becomes unbounded. The following theorem describes exactly
which choices one class can realize.

\begin{theorem}[Precision thresholds]\label{thm:threshold}
A set of prime powers occurs as
$\{p^a:\sup_{H\in\cH}\omega_{p^a}(H)=\infty\}$ for a recursively
enumerable class exactly when it is upward closed along each
prime and membership has the form
$\forall j\ge1\ \exists t\ge1\ R(p,a,j,t)$ for a total computable
predicate $R$. Polynomial-time recognizable classes of connected
rigid uniform hypergraphs suffice. The rank may grow and the
vertex and edge counts are linear in the rank.
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1.03cm,y=.66cm,font=\small]
\foreach \x in {1,...,6}{
\node[text=quiet] at (\x,.15) {$\x$};
}
\node[anchor=east,text=quiet] at (.3,.15) {exponent};
\foreach \y/\p/\start in {1/2/2,2/3/4,3/5/7}{
\node[anchor=east] at (.3,-\y) {$p=\p$};
\foreach \x in {1,...,6}{
\ifnum\x<\start
\draw[rounded corners=2pt,draw=accent,fill=pale] (\x-.40,-\y-.39) rectangle (\x+.40,-\y+.39);
\node[accent] at (\x,-\y) {$\p^{\x}$};
\else
\draw[rounded corners=2pt,draw=ink,fill=ink] (\x-.40,-\y-.39) rectangle (\x+.40,-\y+.39);
\node[white] at (\x,-\y) {$\p^{\x}$};
\fi}
\node at (6.8,-\y) {$\cdots$};}
\node[right,accent] at (7.4,-1) {\strut bounded at $2$};
\node[right,ink] at (7.4,-2) {\strut unbounded from $81$};
\node[right,accent] at (7.4,-3) {\strut always bounded};
\end{tikzpicture}

\small A possible class. Light cells have bounded width, dark cells
have unbounded width.
\end{center}

\subsubsection{The wide image}\label{sec:wide}
To make a precision threshold visible, we need an image whose width
grows while the base stays simple. Joining disjoint triangles along a
grid gives such an image with a coefficient we can control.

Use $B_n$ consisting of $2n^2$ disjoint triangles, $n\ge3$. At
each cell of an $n$ by $n$ toroidal grid place a minus and a plus
node. Join each minus to the plus at its own cell, one cell north
and one cell east. This gives a connected simple cubic graph $J_n$.
Assign one triangle to each node and its vertices bijectively to
the incident edges. Identify the two vertices for each edge of
$J_n$. This independent-block partition $\pi_n$ has $3n^2$ pairs
and the image is the line graph of $J_n$.

For every row and column take the edges of $J_n$ internal to their
union of cells, including links between cells there. They give a
connected set in the line graph. The $n^2$ sets pairwise intersect
at in-cell edges. Any one edge of $J_n$ lies in at most $2n$ sets,
by looking at one endpoint. Weight $1/(4n)$ per set respects every
binary edge of the line graph and the singleton guards. Thus the
image has embedding power at least $n/4$.

In $H_n=H(B_n,\ell,b)$ the image $F_{\pi_n}$ is connected and
preserves the full edge count. By \thm{thm:affine},
\begin{equation}\label{eq:stair}
 c_{H_n}(F_{\pi_n})=(-1)^{3n^2}\ell\,t^{3n^2-1},\qquad
 \begin{cases}
  \omega_{p^a}(H_n)\le 4 &p^a\mid\ell,\\
  \omega_{p^a}(H_n)\ge n/4 &p^a\nmid\ell,\ p\nmid t .
 \end{cases}
\end{equation}
Indeed, in the first case only the discrete partition survives
in \eqref{eq:squeeze}, and two edges cover each triangle. For all
parameters another upper bound is $2+6n^2$. Both upper bounds are
independent of the size of the affine sets. For example $b=2$,
$\ell=2$ gives $t=3$. The binary valuation of the coefficient
is exactly one for every $n$. The class is FPT modulo two, and
\prop{prop:all-edges} gives the answer $2\clk_j(X)\bmod 4$
on one host.

\begin{corollary}\label{cor:fixed-affine}
For a fixed $m\ge2$ and any $L\mid m$ there is a class of
connected rigid uniform patterns for which $L$ is the greatest
divisor of $m$ of bounded width. On this class the upper reduction
\eqref{eq:offset} to cliques modulo $m/L$ has a converse returning
$L\clk_j(X)\bmod m$ on one host. The two numerical problems are
equivalent by one FPT query each way with FPT postprocessing.
The rank of $H_n$ is $O_m(n^4)$.
\end{corollary}
\begin{proof}
Use $\ell=L$ and $b=2m$. Then $t$ is coprime to $m$ and the
coefficient in \eqref{eq:stair} has gcd $L$ with $m$. Apply
\prop{prop:all-edges}. The size follows from $N=\binom{6n^2}2$
and the fixed sizes $t,\ell$. The case $L=m$ is the constant
clique problem modulo one and an FPT copy problem.
\end{proof}

A varying choice also shows the phenomenon at all primes at
once. Set $\ell_n=\prod_{p\le n,\ p\ {\rm prime}}p$ and
$b_n=2n!$. At each fixed prime only finitely many stages fail
the divisibility $p\mid\ell_n$, while $p^2\nmid\ell_n$ and
$p\nmid b_n^{\ell_n}-1$ at every sufficiently large stage.

Thus on this single class, for each fixed $m$, the largest
divisor of bounded width is $L=\prod_{p\mid m}p$ by
\eqref{eq:stair}. Indeed the displayed coefficient there has
gcd exactly $L$ with $m$ for all sufficiently large $n$.
By \prop{prop:all-edges} one host returns $L\clk_j(X)\bmod m$.
In particular the class is FPT at every fixed prime $p$, and
one answer modulo $p^2$ recovers $\clk_j(X)\bmod p$.

\subsubsection{Joint unboundedness}
Two widths can be unbounded on different sequences of patterns. For
reductions that use one pattern at several primes, we need to know
when the widths can grow together.

A request $A$ is a nonempty finite list of prime powers, at
most one per prime, ordered by prime. Say $A'$ is weaker than
$A$ if it can be obtained by deleting entries and increasing
exponents, retaining at least one entry. Define
\[
  \mathcal J(\cH)=
   \left\{A:\ \sup_{H\in\cH}\min_{p^a\in A}\omega_{p^a}(H)
                            =\infty\right\}.
\]
Thus $\faces$ and $\resid$ of \sect{sec:joint} are read from
$\mathcal J$ by retaining the specified precisions.
\begin{theorem}\label{thm:joint-spectrum}
A family $\mathcal J$ occurs for a recursively enumerable class
exactly when it is closed under weakening and for some total
computable predicate $R$,
\begin{equation}\label{eq:joint-arith}
              A\in\mathcal J
        \quad\Longleftrightarrow\quad
          \forall j\ge1\ \exists u\ge1\ R(A,j,u).
\end{equation}
The pattern restrictions of \thm{thm:threshold} suffice.
\end{theorem}

\begin{proof}
Necessity follows from monotonicity and the finite width test.
For $R(A,j,u)$ ask whether within time $u$ an enumeration and
width calculation has exhibited a common pattern with all the
listed widths at least $j$.

Conversely, fix an effective code for requests, for example binary
strings of unary entries with delimiters, with decoding in polynomial
time and each prime and exponent at most the code number.
At stage $s\ge2$ use every valid request $A$ of code at most $s$.
Choose the length of the initial segment to test as follows.
Testing all weaker requests of code up to $s$ at every stage
could obstruct progress through new requirements arriving too
quickly. We bound their code by the segment length instead.
Define
\[
 v(s,A)=\max\left\{0\le v\le s:
 \begin{array}{l}
  \text{for }A'=A\text{ or any weaker }A'\text{ of code }\le v,\\
  \text{each }j=1,\ldots,v\text{ has an accepting witness}\\
  u\le s\text{ within }s\text{ steps}
 \end{array}\right\}.
\]
Use $n=3+v(s,A)$, $b=2s!$ and
\[
           \ell=\prod_{p\le s,\ p\ {\rm prime}}p^{d_p},
    \qquad d_p=
       \begin{cases}
          a-1 &p^a\in A,\\
          s   &p\text{ absent from }A.
       \end{cases}
\]
Output $H(B_n,\ell,b)$. If $A\in\mathcal J$, for every fixed $v$
only finitely many true requirements must be met to attain this
$v$. Thus $v(s,A)$ tends to infinity. Each requested prime is
coprime to $t=b^\ell-1$ and the lower bound in \eqref{eq:stair}
works simultaneously.

If $A_0\notin\mathcal J$, choose $j_0$ with no witness in
\eqref{eq:joint-arith}. At all stages large enough to include
its primes and their exponents, an output for $A$ has some width
in $A_0$ at most four unless $A_0$ is weaker than $A$. In that
remaining case $v(s,A)<\max\{j_0,\operatorname{code}(A_0)\}$
since any greater or equal value would require the missing witness.
The bound $2+6n^2$ now works uniformly. Only finitely many earlier
patterns remain. This proves equality with the specified family.

\paragraph{Recognition.}
Given a hypergraph on $w$ vertices, only stages $s\le w$ need
be tested, since $t\ge 2s!-1>s$. The bounded simulations and
parameter calculations are polynomial in $w$. The exponents in
$\ell$ are at most $s$ and its bit length is polynomial in $s$.
Use repeated squaring capped at $w+2$ to reject oversized values
of $b^\ell$ before constructing any sets. Check the exact vertex
and edge counts before generating a candidate.

For a matching candidate size recover $C,U,R$ by degree, the
edge avoiding $C$, and the triples in the proof of
\thm{thm:affine}. Order the tree and read the names. The markers
give the base vertices and the sets of values, and the attachments
to $x_i$ identify the distinguished elements of the $Y_i$.
It remains to label the cyclic groups in polynomial time.
For each prefix use as origin the value obtained by propagating
the distinguished elements using \eqref{eq:prefix}. Thus the
origins have original coordinates $1$ in $Y_1$ and the prefix
sets and $0$ in the other $Y_i$. In these shifted coordinates
the prefix relations still give addition. Of the two final
relations, use the zero-sum one, which now has sum $-1$ in the
shifted coordinates.

Try all $t-1$ possibilities for the image of $1$ in the shifted
$Y_1$ with its origin known. In the first addition relation,
comparison of the rows for $0$ and $1$ induces the successor
permutation on the second set. Indeed the output on $(1,y)$
equals that on $(0,y+1)$. The same comparison works for a
constant-sum relation, including the case $N=3$. Starting at
the known origin, this labels the second set, and then the row
for $0$ labels the output set. The column for $0$ now labels
all of the first set. Repeat using the newly labelled prefix
and the next input. In the last relation give the output at
$(0,0)$ shifted label $-1$. Reject inconsistent guesses and
verify the complete edge list for each surviving guess. All
steps are polynomial in the explicitly listed size. A correct
isomorphism supplies a successful guess. This proves recognition.
\end{proof}

\begin{proof}[Proof of \thm{thm:threshold}]
Given the specified set of prime powers take all requests whose
entries belong to it. This family is closed under weakening and
satisfies \eqref{eq:joint-arith} by coding the finitely many
witnesses together. Conversely take singleton requests.
\end{proof}

For instance, take two distinct primes and allow either alone
at all exponents, but forbid a request containing both. Each
can then have unbounded width with the minimum of their two
widths uniformly bounded. This explains the simultaneous
hypothesis in \prop{prop:splice}. It gives no general impossibility
result for unrestricted reductions.

\subsubsection{The list exponent}\label{sec:affine-circuits}
The same thresholds govern circuit size for these examples. For the
lower bound we replace the grid by an expander without changing the
number of merges or the coefficient.

\begin{corollary}\label{cor:affine-circuit}
On the class in \sect{sec:wide} with
$\ell_n=\prod_{p\le n,\ p\ {\rm prime}}p$ and $b_n=2n!$,
the formal copy polynomials on listed hosts have fixed-parameter
size over $\mathbb Z/m\mathbb Z$ exactly for squarefree $m$.
At every fixed nonsquarefree $m$ the list exponent for the
$n$th pattern is $\Omega(n)$ for all sufficiently large $n$.
More generally, on the classes constructed in
\thm{thm:joint-spectrum}, bounded $\omega_m$ is equivalent to
fixed-parameter circuit size on listed hosts.
\end{corollary}

\begin{proof}
Keep the patterns of \sect{sec:wide} unchanged. To obtain a stronger
lower bound change only the partition witnessing hardness.
Take the cubic expander $J$ in the proof of \cor{cor:match-wire}
on $h=2n^2$ vertices. Assign a base triangle to each vertex,
labelling its corners by the three incident edges. Merge the two
corners for each edge of $J$. There are still $3n^2$ pairs, so
the coefficient of this image is the same as in \eqref{eq:stair}
by \eqref{eq:coordinate}. For fixed $m$ and sufficiently large $n$
its gcd with $m$ is $\prod_{p\mid m}p$. Thus the coefficient
survives if $m$ is nonsquarefree.

The image retains all edges. Give the parts on $C\cup U$ one
value each. For an edge $ij$ of $J$, its merged corner stores
the two triples of wire labels at $i$ and $j$, agreeing on $ij$.
There are $q^5$ possible values. The three padded pairs of the
triangle at $i$ enforce equality of the three records for $i$.
One of these pairs also carries the variable $Y_{i,\cdot}$.
All remaining constraints are full with weight one. Thus every
wire labelling gives exactly one assignment and conversely.
The table sum is $Z_{J,q}$ with at most $O_{H_n}(q^{10})$ listed
entries. The projection in \prop{prop:wire-image} and
\lem{lem:scaled-wire} give exponent $\Omega(\sqrt h)=\Omega(n)$.

For the converse, the action in \thm{thm:affine} preserves the
entire multiset of edge images. On a merged pair every value
in $Y_i$ is paired once with the common block, and on an unmerged
pair the distinguished value stays fixed. All other edge lists
are permuted. Hence the free action cancels a partition term
coefficientwise if $m\mid z(\pi)$. When $m\mid\ell$ this leaves
just the discrete partition. Enumerate the injective placements
of $C\cup U$ using the two edges $U$ and one padded tree edge.
For a host of list size $N'$ there are at most
$f(k)(N')^2$ placements. Off their images, the discrete term
allows unrestricted assignments to the base vertices with
injectivity within edges. The base is a disjoint union of
triangles, so one can sum the weighted choices for each triangle
separately in $O_H((N')^3)$ operations and multiply. Include
the anchor weights once. For squarefree $m$, $m\mid\ell_n$
eventually, and finitely many exceptional patterns cost only a
fixed exponent.

For the general assertion, every $F_\pi$ in \thm{thm:affine}
retains all edges. Its trace on the blocks has the power of
$B/\pi$, since the extra singleton guards are already present.
Thus if $\omega_m$ is unbounded, \eqref{eq:squeeze} and
\thm{thm:csp} give unbounded $\emb(B/\pi)$ on surviving terms,
and \prop{prop:wire-image} applies. Here passing from a trace
to the full hypergraph preserves feasibility of the packing.
If $\omega_m$ is bounded, every surviving $B/\pi$ has bounded
embedding power by \eqref{eq:squeeze}. After placing the anchors,
compile its weighted assignment sum by \thm{thm:csp}, multiplying
table entries when scopes coalesce. All tables are obtained by
listing compatible host edges in all orders with the anchors fixed.
This costs $f(k)N'$ entries per table. The algorithm's partitions
and decompositions depend only on the list, so it yields an
arithmetic circuit. Sum with the integer multipliers $\mu(\pi)$.
\end{proof}

The same calculation with fixed $m$ and a proper divisor $L$
in \cor{cor:fixed-affine} gives a list exponent
$\Omega_m(k^{1/4})$ in the number $k=|V(H_n)|$ of pattern vertices,
since $k=O_m(n^4)$. For instance take $\ell=2$ and $b=8$.
The polynomials then have fixed-parameter size modulo two and
this lower bound modulo four.

\section{Simultaneous residues and the number of queries}\label{app:F}
\subsection{Simultaneous widths and testing for zero}\label{sec:joint}
A single query must use the same pattern at every prime. We track
which widths can grow together and use this information to classify
the decision problem of testing a count for zero.

For each $p^a\Vert m$ set
\[
 b_p=\min\{1\le b\le a:\ \omega_{p^b}\text{ is unbounded on }\cH\},
 \qquad r_p=a+1-b_p ,
\]
using $b_p=a+1$ for an empty set. Define
\[
 \acts=\{p\mid m:\ p\text{ prime and }r_p>0\},\qquad
 D=\prod_{p^a\Vert m}p^{r_p},\qquad L=m/D,\qquad P=\prod_{p\in\acts}p.
\]
We call the primes in $\acts$ active. In $p^a\Vert m$, the
exponent is $a=\nu_p(m)$, where $\nu_p$ is the $p$-adic valuation.

These expressions agree with $D=m/L$ from \thm{thm:main}.
The power of $p$ in $L$ is $p^{b_p-1}$. Counting copies modulo
$m$ is also equivalent to counting cliques modulo the squarefree
$P$. Indeed a clique count modulo $D$ gives its residue modulo $P$
directly. Only the clique modulus changes here.
When $P>1$, at most $\max_p r_p$ queries modulo $P$ give the
requested clique count modulo $D$. At index $i$ use \lem{lem:digit}
and Chinese remainder coefficients to ask for the $i$th digit
simultaneously at each $p$ with $r_p>i$. Signed coefficients at
a fixed modulus are implemented by disjoint repetitions.

Two primes can have unbounded widths on disjoint parts of the
class. The following finite family records which primes can be
handled with one choice of $H$. For fixed $m$ let
\[
  \faces=\{\varnothing\}\ \cup\
  \left\{S\ne\varnothing:\ S\subseteq\acts,\
       \sup_{H\in\cH}\ \min_{p\in S}\omega_{p^{a(p)}}(H)=\infty\right\},
       \qquad a(p)=\nu_p(m).
\]
It is closed under taking subsets and contains every singleton
of $\acts$. For a nonempty member $S$ write $P_S=\prod_{p\in S}p$.

\begin{proposition}[One request at several primes]\label{prop:splice}
For $S\in\faces$ nonempty one ordinary instance in the class can
return $(m/P_S)\clk_j(X)\bmod m$. One can also supply different
clique problems for the different primes, asking for an arbitrary
multiple of $p^{a(p)-1}$ times the corresponding count modulo
$p^{a(p)}$ at each $p\in S$ and zero elsewhere.
\end{proposition}
\begin{proof}
Search for one pattern where all the independent choices in
\sect{sec:local-host} give enough power on $B$ for their respective
orders. The lower bound \eqref{eq:Bbound} proves termination. Perform
the reductions and Chinese-remainder the resulting hosts. For the
first assertion choose the common scalar $m/P_S$ at all $p\in S$.
\end{proof}

Thus a cover of the multiset with $r_p$ copies of each $p$ by
members of $\faces$, repetitions allowed, suffices to obtain
cliques modulo $D$ from copy counts, with one query per member
of the cover. The same pattern may be used for all the queries
with a given member. This is an upper bound on the number of
queries, without any oracle lower-bound assumption. If $m$ is
squarefree and the full set of its prime divisors belongs to
$\faces$, we obtain residue-preserving many-one equivalence with
cliques modulo $m$. If $m=p^a$ and $b_p=a$, one query each way
with FPT postprocessing suffices for equivalence to cliques
modulo $p$. For general $a$ the selected factor at full precision
need not be a unit. The proof of \thm{thm:main} guarantees the
last digit, and does not infer a full-precision many-one reduction
merely from nonzero support.

All active primes in the table of \thm{thm:bounded} are available on a common pattern
in the sense of \prop{prop:splice}. Along a sequence with
$s_2\to\infty$ every $s_p$ tends to infinity, and all odd-prime
parameters coincide. The quantitative lower bound in
\thm{thm:structure} gives simultaneous divergence.

\subsubsection{Which part of a residue needs a clique instance?}
For numerical counts we also need the number of digits at each prime.
We determine which divisors of $m$ suffice as clique moduli after we
evaluate the bounded-width terms directly.

For a divisor $d\mid m$ and $p\mid d$ put
$e(p,d)=a(p)-\nu_p(d)+1$. Define
\[
 \resid=\{1\}\ \cup\
   \left\{1<d\mid m:\ \sup_{H\in\cH}
      \min_{p\mid d}\omega_{p^{e(p,d)}}(H)=\infty\right\}.
\]
It is closed under divisibility, every member divides $D$, and
its squarefree members correspond to $\faces$. There exists
a finite constant $C$ such that
\begin{equation}\label{eq:divisor}
 d_H=\frac{m}{\gcd(m,\{c_H(F):\emb(F)>C\})}\in\resid
 \qquad(H\in\cH),
\end{equation}
where the gcd with the empty list is $m$. Indeed for each excluded
divisor the minimum in its test has a finite bound. Take $C$
at least all those bounds. If $p\mid d_H$ some source of power
greater than $C$ has coefficient of valuation $a(p)-\nu_p(d_H)$.
Thus $d_H$ cannot be excluded. Compute the low-power terms in
FPT time and factor $m/d_H$ from the rest as in \sect{sec:upper}.
This gives \eqref{eq:offset} with $D$ replaced by $d_H$. Conversely
for each $d\in\resid$, $d>1$, and every finite cutoff $C$ some
$d_H$ is a multiple of $d$, directly by the minimum test. Hence
$\resid$ specifies exactly the necessary divisors for this
coefficient decomposition. This is an arithmetic assertion about
the decomposition, with no claim of optimality among algorithms.

The proof can avoid knowing $C$. Among the finitely many $d\in\resid$
choose one minimizing $\omega_{m/d}(H)$. The minimum is uniformly
bounded by \eqref{eq:divisor}. As in \thm{thm:main}, the fixed
family of divisors is a class constant.

\subsubsection{An exact decision version}
For the zero test we can combine all the digits at one prime into a
single indicator. This reduces the choice of clique modulus to a set
of primes that one pattern can handle together.

Consider the following single decision problem for a fixed family
$\faces$ having a nonempty member. The input specifies a nonempty
$S\in\faces$ and a clique instance. It asks whether
$\clk_j(X)\not\equiv0\bmod P_S$.
\begin{theorem}\label{thm:decision}
If $\acts\ne\varnothing$, deciding whether
$\Sub(H,G)\not\equiv0\bmod m$ is equivalent to this problem under
FPT many-one reductions. In particular at one prime power it is
equivalent to nonzero clique count modulo its prime. The same
holds with both nonzero questions replaced by zero questions.
\end{theorem}
\begin{proof}
One direction follows from \prop{prop:splice}. For the other,
use the preceding decomposition $\Sub(H,G)\equiv E+(m/d)z\bmod m$
with $d\in\resid$ and $z$ a clique count. If $m/d\nmid E$, the
answer is nonzero. If $d=1$ the answer is known. Encode constant
answers at any active singleton by zero or one clique.

Otherwise put $u=E/(m/d)$ reduced modulo $d$. It remains to test
$z+u$ modulo $d$. Add $u$ copies of the complete graph of the
query order in disjoint union, so $z+u$ is a clique count.
For each prime $p\mid d$ form the count polynomial
\[
       1-\prod_{i=0}^{\nu_p(d)-1}
          \left(1-\binom{z+u}{p^i}^{p-1}\right).
\]
Its residue modulo $p$ is the indicator that at least one of
the required digits is nonzero. Apply \lem{lem:digit} and combine
the polynomials by the Chinese remainder idempotents modulo $P_S$
for $S=\{p:p\mid d\}\in\faces$. The resulting clique count is
nonzero modulo $P_S$ exactly in the desired case.
\end{proof}

If $\acts=\varnothing$, \thm{thm:main} already computes the
numerical answer in FPT time. All classifications here concern
fixed moduli and promised classes. They do not require a procedure
for inferring the class constants from an enumeration program.

\subsection{One host with bounded automorphism valuation}\label{sec:boolean}
We recover several digits from one host even when edges merge
and the pattern is disconnected. In place of the full-edge
condition in \prop{prop:all-edges} we bound the power of $p$
dividing the order of the automorphism group. Every rigid
hypergraph satisfies this bound.

\begin{theorem}\label{thm:boolean}
Let $p^a\Vert m$ and $p\in\acts$. Suppose $\nu_p(|\Aut(H)|)$
is bounded on $\cH$. From a clique instance with count $z$ one can
construct one ordinary instance with answer
\[
                        (m/p^{r_p})z\pmod m .
\]
More generally, let $d\in\resid$, $d>1$. If
$\nu_p(|\Aut(H)|)$ is bounded for every $p\mid d$, one instance can
return $(m/d)z\bmod m$. These constructions use only the edge
sizes of the chosen pattern.
\end{theorem}

For $m=p^a$ with $b_p=1$ the first assertion gives the entire
clique count modulo $p^a$ on one host. With $b_p>1$ it gives
the prime-power residue from \eqref{eq:offset}, with the
known scaling. In particular for every class of rigid patterns
and every fixed modulus the numerical classification admits
the following one-query formulation.

\begin{corollary}\label{cor:boolean}
Assume the valuations are bounded at all primes dividing $m$.
Counting copies modulo $m$ is equivalent, by one FPT query each
way with FPT postprocessing, to the problem of counting cliques
modulo an input divisor $d\in\resid$. If $D\in\resid$, the
single fixed modulus $D$ suffices for this equivalence.
\end{corollary}
\begin{proof}
Use \eqref{eq:divisor} in one direction and \thm{thm:boolean}
in the other. The case $d=1$ is constant. Every $d\in\resid$
divides $D$.
\end{proof}

\subsubsection{Selecting a partite homomorphism count}
To recover several digits we first isolate the assignment count modulo
$p$. Small test structures let us select the maps that agree with the
desired count on every test.

We prove the second assertion of \thm{thm:boolean}. For each
$p\mid d$ put $e=e(p,d)=a-\nu_p(d)+1$. Use the construction of
\sect{sec:local-host} at precision $p^e$, through the selection of
$F,v,B$. The common pattern will be chosen sufficiently far out
by the simultaneous condition. The desired scalar $m/d$ is a
multiple of $p^{e-1}$. In the local component ring modulo $p^e$,
$U_F-1$ has a nonzero coefficient. Let $s<e$ be the minimum
valuation of its coefficients. Its nonzero monomials have the
stronger property
\begin{equation}\label{eq:support-square}
  \text{the product of any two of their monomials, including
  a square, is truncated.}
\end{equation}
This is exactly what the cap argument of \sect{sec:local-host}
proved. We will lift this particular factor even if larger
sources become relevant at precision $p^a$.

An $F$-partite structure has a finite set for each vertex of $F$
and an explicit relation on the parts of each edge of $F$. Its
underlying ordinary hypergraph has disjoint parts and one edge
per allowed tuple. A coloured source $(A,\phi)$ consists of a
hypergraph with a strong map $\phi:A\to F$, and
$h_\phi(X)$ counts strong maps to $X$ respecting these parts.
Write $h_*(X)$ for the count from $(F,\mathrm{id})$, exactly
the partite assignment count. Allow empty parts and relations.
Products take Cartesian products separately in each part and
relation. Therefore $h_\phi(X\times T)=h_\phi(X)h_\phi(T)$.

Say $\phi$ passes the test if $h_\phi(T)=h_*(T)\bmod p$ for
every partite $T$ of total order at most $k$. For $|V(A)|\le k$
this implies the equality for all finite $T$. Group maps by
literal coloured image. On types of total order through $k$,
the evaluation matrix of the coloured literal copy functions is
unit triangular as before. Both homomorphism counts are integral
linear combinations of these functions, proving the implication.

\begin{lemma}\label{lem:projector}
For any positive precision $R$ there are finitely many partite
templates $T_i$ and integer weights $n_i$ such that simultaneously
for all these coloured sources,
\[
              \sum_i n_i h_\phi(T_i)
               \equiv \bk{\phi\text{ passes}}\pmod {p^R}.
\]
The templates and weights are computable from $F,k,p,R$ alone.
\end{lemma}
\begin{proof}
Take representatives $T$ through order $k$ and form
\[
          \left(\prod_T
           \big(1-(h_\phi(T)-h_*(T))^{p-1}\big)\right)^{p^{R-1}} .
\]
The product is the indicator modulo $p$. Raising to the given
power lifts zero and one modulo $p^R$ by the binomial theorem.
Expand using products of templates. The constant one is represented
by one value per part and full relations.
\end{proof}

If $\phi$ passes, its projection to $F$ is conserving over
$\F_q$ and uses every part and every edge. Indeed take the
charge systems on all of $F$ from \sect{sec:local-host} without
the root reservation, with one initial value per part. On the
identity source their counts differ by a power of $q$ and
therefore differ modulo $p$. The same is true on $(A,\phi)$.
The incidence proof gives conservation on a component, extended
by zero on any others, and full coverage. This argument needs
no classification of the equivalences between coloured sources.

\subsubsection{Lifting a Boolean input}
We turn a zero or one modulo $p$ into a choice between two fixed
component polynomials modulo $p^a$. Taking a power of the input
supplies enough precision to survive the automorphism denominators.

Let $u=\nu_p(|\Aut(H)|)$, $N=p^{a+u-1}$, and choose
\[
    R\ge \max\{a+u,\ a-1+c+\nu_p(k!)\},
             \qquad p^c>\max_i h_i .
\]
The large template precision is allowed to depend on $k$.
The input power $N$ is bounded independently of $k$ under the
hypothesis of \thm{thm:boolean}. For an $F$-partite input $X$
form the signed product
\[
               V(X)=\prod_i Z(X^{\,\times N}\times T_i)^{n_i}.
\]
It is realized modulo $p^a$ by disjoint union and nonnegative
repetitions using \eqref{eq:exponent}. Let $X_1$ have one value
per part and full relations, and put $V=V(X_1)$.

\begin{lemma}\label{lem:boolean}
For $h_*(X)$ congruent to $\epsilon\in\{0,1\}$ modulo $p$,
\[
                  V(X)\equiv V^\epsilon\pmod {p^a},
           \qquad V\equiv U_F\pmod {p^e}.
\]
\end{lemma}
\begin{proof}
For the first congruence work before reducing repetitions, in
the truncated polynomial ring over $\mathbb Q$. Its positive
degree ideal is nilpotent. Each coefficient of $\log Z(G)$ at
$t^A$ is a rational combination of ordinary strong homomorphism
counts with denominator dividing $|\Aut(A)|$. To see this,
partition inversion gives that denominator for each $\Sub(A,G)$.
In the logarithm a term from $j$ nonempty component submultisets
has denominator $j$ times the product of their automorphism
orders before grouping. Group equal summands by their multiset
of submultisets with multiplicities $l_Q$. The factor from
ordering them is $j!/\prod_Q l_Q!$. The product
\[
                  \prod_Q |\Aut(Q)|^{l_Q}l_Q!
\]
divides $|\Aut(A)|$ since it is the order of the subgroup
respecting the grouping of components, allowing permutations
of identical groups. The remaining factor $(j-1)!$ is integral.
Products of homomorphism counts are counts from disjoint unions.
Also $|\Aut(A)|$ divides $|\Aut(H)|$ by fixing excluded
components. The claimed denominator bound follows.

A term from an ordinary source $A'$ in this logarithm expands
on partite hosts as a sum over strong maps $\phi:A'\to F$.
All the sources have order at most $k$. For each $\phi$ its
contribution before its rational coefficient is multiplied in is
\[
                     h_\phi(X)^N\sum_i n_i h_\phi(T_i).
\]
For a failed test this is zero modulo $p^{a+u}$. For a passed
test $h_\phi(X)\equiv\epsilon\bmod p$, and the displayed
quantity is $\epsilon$ modulo $p^{a+u}$. Here $p^{a+u-1}$
suffices to lift both zero and one. For $X_1$ the corresponding
quantity equals the selector. Consequently
$\log V(X)-\epsilon\log V$ has coefficients in $p^a\mathbb Z_{(p)}$,
where $\mathbb Z_{(p)}$ permits denominators prime to $p$.
Exponentiating a positive-degree series with these coefficients
gives one modulo $p^a$ since $\nu_p(j!)\le j-1$. The original
signed products are integral. This proves the first assertion
even when the individual logarithms have denominators divisible
by $p$.

For the second assertion use \eqref{eq:product} at precision $p^e$.
For each relevant connected source $A$ the exponent in $V$ is
$\sum_i n_i O_A(T_i)$, since $X_1$ is neutral. Apply Burnside
to this sum. For each valid cyclic quotient $A/\sigma$, expand
its homomorphisms by their part maps $\phi:A/\sigma\to F$.
The selector replaces each by the indicator of passing modulo
$p^R$. After division by $|\Aut(A)|$ the errors vanish modulo
$p^{a-1+c}$, enough for the unit exponent.

A passing map is conserving and uses all parts and edges.
Compose with the cyclic projection from $A$. Restrict over the
proper witness trace of $F$ and compose to the original target
$D_0$. This gives a proper witnessing trace of $A$ after component
selection, so maximality at precision $p^e$ gives $|V(A)|\le|V(F)|$.
Coverage gives the reverse inequality even on the quotient.
Thus $\sigma=1$ and the map is an isomorphism. Conversely every
isomorphism passes, so exactly the $|\Aut(F)|$ maps for $A\cong F$
survive before division. Hence $V\equiv U_F\bmod p^e$.
\end{proof}

\subsubsection{Reading any requested value}
We can now test each possible residue separately. By choosing how
often to repeat each test host, we make the unique successful test
contribute the requested value to one copy count.

In the ring modulo $p^a$ write $V=1+W_0+p^eW_1$ by lifting just
the nonzero monomials of $U_F-1$ modulo $p^e$. By
\eqref{eq:support-square}, $W_0^2=0$ at full precision.
For $0\le i<a-s$,
\[
               V^{p^i}\equiv 1+p^i W_0
                          \pmod {p^{\min(a,e+i)}} .
\]
Indeed $V=(1+W_0)(1+p^e(1-W_0)W_1)$ since $W_0^2=0$.
Raising the second factor to $p^i$ gives one modulo $p^{e+i}$
by the binomial argument of \sect{sec:local-host}, and the first
factor gives exactly $1+p^iW_0$.
Choose $D'$ by minimum-valuation padding for $U_F$ at precision
$p^e$, so $\lambda=[t^H]W_0 Z(D')$ has valuation $s$.
Put $A(n)=[t^H]V^n Z(D')$. We have $A(0)=0$ and
\[
              A(n+p^i)-A(n)\equiv p^i\lambda
                                          \pmod {p^{s+i+1}} .
\]
Here $V^nW_0\equiv W_0\bmod p^e$ and $s<e$.
Choosing successive digits of $n$ therefore attains every
multiple of $p^s$ modulo $p^a$. This is an entirely pattern-side
calculation. In particular for each $0\le l<p^{\nu_p(d)}$
compute $n_l$ giving $A(n_l)=(m/d)l\bmod p^a$.

For each $l$ use \lem{lem:digit} to construct a clique input whose
count modulo $p$ indicates $z\equiv l\bmod p^{\nu_p(d)}$. Multiply
the digit equality indicators $1-(z_i-l_i)^{p-1}$ in $\F_p$,
using the binomial counts for $z_i$. Choose the common pattern
in the search large enough for all resulting clique orders
over all the primes. Use the digit construction on $B$ to
turn each indicator instance into assignments, and restore $v$
as a part with one value to get an $F$-partite instance $X_l$.
On edges containing $v$ append the unique value to the trace
table, using the full singleton table when needed. This keeps
the assignment count.

Take the host for $\prod_l V(X_l)^{n_l}$ and append $D'$ once.
Exactly one indicator is one, so \lem{lem:boolean} gives the
desired local answer modulo $p^a$. Apply Chinese remaindering
of hosts with empty hosts at unused primes. Taking the $N$-fold
products of tables costs a fixed power of their explicit size,
all template operations depend only on parameters, and the
simultaneous search terminates because $d\in\resid$. This proves
\thm{thm:boolean}. \hfill$\square$

\subsection{Replacing a large input power by small ones}\label{sec:witt}
We return to the Boolean construction of \sect{sec:boolean}.
Its proof with $N=p^{a+\nu_p(|\Aut(H)|)-1}$ always gives the
desired identity. Its direct implementation can take too long.
Here we implement just the part of this high power read by the
final query.

\begin{theorem}\label{thm:witt}
For every $d\in\resid$, $d>1$, the numerical reduction to one
ordinary host with answer $(m/d)\clk_j(X)\bmod m$ holds under
either of the following hypotheses.
\begin{enumerate}
\item The number of connected components of a pattern in the
class is bounded, ignoring isolated vertices.
\item For every $p^a\Vert m$ with $p\mid d$, one has
$2e(p,d)\ge a$, or equivalently $\nu_p(d)\le\lfloor a/2\rfloor+1$.
\end{enumerate}
There is no rank or symmetry hypothesis. In particular
\cor{cor:boolean} holds for arbitrary classes if no prime
cube divides $m$, and for connected patterns at every modulus.
For every $d\in\resid$ without any extra hypothesis, two
nonadaptive ordinary instances suffice to recover a clique
count modulo $d$.
\end{theorem}
The hypotheses can be applied separately at each prime, as can
\thm{thm:boolean}. For a prime power, $D\in\resid$
always holds, so two requests suffice for the whole numerical
equivalence. In general the numerical problem with input divisor
$d\in\resid$ is equivalent to counting copies modulo $m$ with
one query to cliques and at most two queries to copies. For the
single fixed clique modulus $D$, two requests per active prime
suffice even if $D\notin\resid$.

\subsubsection{Finite rings and power sums}
The output only depends on certain additive functions of the input
power. We show that a bounded list of these functions can be preserved
by combining smaller powers.

All rings in the next lemma are commutative with identity.
An additive observation is an additive group homomorphism
$\lambda:R\to\mathbb Z/p^a\mathbb Z$.

\begin{lemma}\label{lem:witt}
Let $t\ge1$ and $b=at+a-1$.
Let $R$ be a finite ring and $\lambda_1,\ldots,\lambda_t$ a list
of additive observations. For any $n\ge0$ there exist
$r_0,\ldots,r_{b-1}\in R$ such that simultaneously for every
$x\in R$ and every $j$,
\begin{equation}\label{eq:compress}
        \lambda_j(x^{p^n})=
          \lambda_j\left(\sum_{i=0}^{b-1}r_i x^{p^i}\right).
\end{equation}
One may take $b=a$ when $t=1$. The coefficients can be found
from finite tables.
\end{lemma}
\begin{proof}
Pass to $R/p^aR$ since the observations vanish on $p^aR$.
For any integer weights $n_x$ put $s_l=\sum_x n_x x^l$.
We use the power-sum identities for the big Witt vectors
\cite[Proposition 14]{hesselholt-witt}. For completeness, uniquely factor the
series
\[
       \prod_x(1-xz)^{-n_x}=\prod_{l\ge1}(1-u_l z^l)^{-1}
\]
by matching its coefficients successively. Take the formal
logarithmic derivative $zF'(z)/F(z)$ on both sides. No
division by integers is involved and this gives
\[
           s_{p^i}=\sum_{h=0}^{\min(i,a-1)}
                        p^h u_{p^h}^{\,p^{i-h}} .
\]

Give each of $t$ lists of weights its own variables $u_{j,h}$
for $u_{p^h}$, $0\le h<a$. Form the universal row vectors
\[
  \mathbf s_i=
   \left(\sum_{h=0}^{\min(i,a-1)}
          p^h u_{j,h}^{\,p^{i-h}}\right)_{1\le j\le t}
       \quad\text{over }\quad
  A=(\MZ{p^a})[u_{j,h}:1\le j\le t,\ 0\le h<a].
\]
Let $L$ be substitution of the $p$-th power for each variable.
For $i\ge a-1$ it carries $\mathbf s_i$ to $\mathbf s_{i+1}$.
For any $y\in A^t$, $L^t y$ lies modulo $p$ in the span of
$y,Ly,\ldots,L^{t-1}y$. Indeed over $A/pA$ the polynomial
\[
        \prod_{v\in\F_p^t}\left(z-\sum_j v_j y_j\right)
\]
is monic of degree $p^t$, vanishes at every $y_j$, and has only
$p$-power exponents. For the latter fact start with $z$ and add
coordinates one at a time. An additive polynomial $P(z)$ changes
to $P(z)^p-P(y_j)^{p-1}P(z)$ when adjoining coordinate $j$.

Put $v_i=L^i\mathbf s_{a-1}$. Inductively $v_{rt}$ is a
combination of its predecessors plus $p^r y$ for some $y$,
starting with $r=0$. Apply $L^j$ for $0\le j\le t$.
Modulo $p^{r+1}$ the error $p^r L^t y$ is a combination of
the preceding $t$ errors by the previous paragraph. Subtract
those relations, obtaining the assertion for $r+1$. At $r=a$
the error is zero. Applying $L$ successively now puts every
$\mathbf s_i$ in the span of the first $b$ rows. For $t=1$ the
first $a$ rows successively generate every $p^h u_{1,h}$,
so $b=a$ works directly.

Finally consider the subgroup of the arrays on pairs $(x,j)$
obtained by the right side of \eqref{eq:compress} as the $r_i$
vary. A vector belongs to this subgroup if every character
trivial on the subgroup is trivial on the vector. This follows
by decomposing the finite abelian quotient into cyclic groups.
Write a character as scalar product with integer weights
$n_{x,j}$ modulo $p^a$. Triviality on our subgroup means
\[
           \sum_j\lambda_j\left(r\sum_x n_{x,j} x^{p^i}\right)=0
                   \qquad(r\in R,\quad 0\le i<b).
\]
The inner sums form a specialization of the universal row
vectors. Since $r$ ranges over the ring, the same identities
hold for all rows in their $R$-span, in particular for row $n$.
This proves \eqref{eq:compress}. Lift the coefficients back to
$R$ if necessary.
\end{proof}

\subsubsection{A finite ring of partite inputs}
To apply the power-sum lemma to hosts, we represent each input by a
vector of counts. Ring addition and multiplication then correspond to
two explicit constructions on hosts.

Fix $p,a,e,F$ and the templates $T_i,n_i$ from \sect{sec:boolean}.
Use the connected coloured sources $(A,\phi)$ through order
$k$. The vector of their homomorphism counts on a partite
input, reduced modulo $p^M$ with
\[
                         M\ge a-1+c+\nu_p(k!),\quad M\ge a,
\]
is additive under disjoint union and multiplicative under
partite product. The attainable vectors form a finite ring $R$.
The singleton full input is the identity. Additive inverses
are implemented by $p^M-1$ repetitions. Moreover the ring and
representatives for every element are computable. The connected
literal image factorization expresses every vector as a linear
combination of the evaluation vectors on coloured hosts through
order $k$. Indeed connected images suffice and the coloured
copy matrix there is unimodular. Enumerate these combinations
modulo $p^M$. All of this uses only parameter time.

Write $x$ for the vector of $X$ and $\chi(x)$ for the coordinate
of $(F,\mathrm{id})$ reduced further modulo $p^a$. Write
\[
          \Phi(x)=\prod_i Z(X\times T_i)^{n_i},
                      \qquad V=\Phi(1).
\]
This is a homomorphism from addition in $R$ to multiplication
of units in the component ring modulo $p^a$. It is well defined
because a valid cyclic quotient of a connected source is
connected. Its strong maps into the partite product are counted
by summing over the part maps. The precision $M$ covers exact
Burnside division and the full unit exponent \eqref{eq:exponent}.
The second part of the proof of \lem{lem:boolean}, retaining the
input $X$ in the exponent, gives
\[
            \Phi(x)\equiv U_F^{\chi(x)}\pmod{p^e}.
\]
Indeed the only surviving maps at this precision are the
isomorphisms to $F$, and each contributes the assignment count.
It follows that $V^{p^a}=1$, using $W_0^2=0$ as in
\sect{sec:boolean}, and
\begin{equation}\label{eq:deviation}
            \Phi(x)=V^{\chi(x)}(1+E(x)),\qquad E(x)\in p^e\ring .
\end{equation}
In particular the entire image group has exponent dividing $p^a$.

With $n=a+\nu_p(|\Aut(H)|)-1$, the unrestricted identity of
\lem{lem:boolean} is
\[
        \Phi(x^{p^n})=V^\epsilon
                 \qquad\text{when }\chi(x)\equiv\epsilon\in\{0,1\}
                                                   \pmod p .
\]
This identity is used only as a specification. For any fixed
list length $t$, the right side of \eqref{eq:compress} can be
implemented with powers at most $p^{b-1}$, a constant independent
of the pattern. Multiply each such power of $X$ by the template
representing $r_i$ and take a disjoint union. There is no need
to evaluate the vector $x$ on the actual input.

\subsubsection{What the output reads}
We identify which additive functions suffice to recover the copy
count. Their number determines how far we can reduce the input power
and when one host suffices.

First suppose the total number of components is bounded. The
group $\Phi(R)$ has bounded order since the number of monomials
in the component ring is at most two to the number of components.
Use the coordinates of a cyclic group decomposition of $\Phi(R)$,
each embedded additively in $\MZ{p^a}$, as a bounded list of
observations composed with $\Phi$. By \lem{lem:witt} a bounded
input power suffices for \emph{the whole group element}.
Consequently the last part of \sect{sec:boolean} gives the
desired host.

To ignore isolated vertices, remove them first. For any pattern
$J$ with $s$ extra isolated vertices, the multiplier on a host
of order $n\ge |V(J)|$ is $\binom{n-|V(J)|}s$. As a rational
polynomial in the host order, multiplying by it does not increase
the required width beyond a possible width one from isolated
vertices in the homomorphism expansion. More explicitly, take
the integral orbit combination for $J$ dropping terms divisible
by a specified prime power. Its product with this binomial
polynomial is integer-valued on all hosts, including the smaller
ones by the integer polynomial binomial convention. At smaller
orders the dropped terms were multiples of that prime power
as well. The resulting rational homomorphism combination has
sources given by cyclic quotients of retained terms with extra
isolates. Their widths are bounded whenever the retained widths
are bounded, by conservation and $\subw\le f(\emb)$. Conversion
back to orbits preserves boundedness by the same argument.
Thus simultaneous unboundedness persists on removing isolates.
Store each original pattern in the enumeration and put its
isolates back as in \sect{sec:split-power}.

Now let $2e\ge a$ without any bound on component count.
All products of two error terms of \eqref{eq:deviation} are
zero. In particular $E$ is additive. With $D'$ the padding in
\sect{sec:boolean}, use just three additive observations on $R$,
\[
 \chi(x),\qquad [t^H]Z(D')E(x),\qquad
                   [t^H]Z(D')W_0E(x).
\]
They determine $[t^H]Z(D')\Phi(x)$ since
$V^uE(x)=(1+uW_0)E(x)$. Importantly, the observations add
across \emph{all} the indicator inputs and their prescribed
multiplicities. Replace each formal high power by the construction
of \lem{lem:witt}, take the prescribed sum in the partite input
ring, apply $\Phi$ and append $D'$ once. The result at the
requested coefficient is unchanged. This proves both
one-host statements, combining primes by the construction of
\sect{sec:local-host}.

\paragraph{Two blocks of digits.}
For each $p^a\Vert m$ with $p\mid d$, let $r=\nu_p(d)$.
Split the required $r$ digits into two blocks, each of length
at most $\lfloor a/2\rfloor+1$, possibly empty. For either
query let $d'$ use the respective block lengths as exponents.
Then $d'\mid d$ and $d'\in\resid$. Use the construction just
proved at the precision $e(p,d')$. To specify the scalar for
each block, use \emph{all} indicators of the original residues
modulo $p^r$ as in \sect{sec:boolean}. For each possible residue
choose the repetition count giving $m/d'$ times its block read
as a base-$p$ integer, at that prime power. Empty blocks request
zero, and a query with $d'=1$ may be omitted. Both queries are
fixed before seeing either answer. Division by $m/d'$ and
Chinese remaindering recover the original digits. The searches
can also use a common pattern because increasing the initial
precisions only weakens the joint requirement. This finishes
the proof of \thm{thm:witt}. \hfill$\square$

\Needspace{17\baselineskip}
\paragraph{Example at modulus 32.}
Suppose that $\omega_2$ is unbounded, so that all five binary
digits are requested. For the input clique count $z$ put
\[
          z\equiv u+8v\pmod{32},\qquad 0\le u<8,\quad 0\le v<4 .
\]
The two block lengths are three and two. The first request
uses $d'=8$ and $e=3$, the second $d'=4$ and $e=4$.
Both satisfy $2e\ge5$. Use the same 32 indicator inputs in
both, one for each possible value of $z\bmod 32$. In the first
construction assign the indicator for $l$ the desired output
$4(l\bmod 8)$, and in the second assign it $8\lfloor l/8\rfloor$.
For example, the indicator for $29$ is given outputs $20$
and $24$. The two ordinary answers are therefore
\[
              A=4u\bmod32,\qquad B=8v\bmod32 .
\]
Take representatives in $\{0,\ldots,31\}$. Then $A/4+B$ is
the requested residue. This explains why the upper digits
can be recovered without first seeing the lower ones.

\paragraph{Scope of the result.}
The two queries have the same pattern if desired. The
argument for one query when $2e\ge a$ uses vanishing products
of two errors in \eqref{eq:deviation}. For $2e<a$ these products
can affect the answer. We leave open whether the numerical
reduction for every $d\in\resid$ can always use one ordinary
host at the requested precision.

\section{Width bounds and exact homomorphism counts}\label{app:G}
\subsection{Fractional upper bounds at every rank}\label{sec:lift}
A single large edge can cover many deleted vertices. Charging for a
fractional cover of the deletion set gives width bounds that remain
useful even when the rank grows.

Write $P=\Primal(H)$ and set
\[
  \sigma_p(H)=\min_{S}\rho_H^*(S),
\]
where $S$ runs over the same deletions as for $s_p$. At odd primes
this is the fractional co-independent edge-cover number of
\cite{bbdrw}. The extra singleton scopes do not affect the minimum,
since isolates need never be deleted and a singleton at any other
vertex is dominated by an actual edge.

\begin{proposition}\label{prop:upper}
At every rank
\[
  d_p(H)\le
  \begin{cases}
     3s_2(H)+2 &p=2,\\
     s_p(H)&p>2 ,
   \end{cases}
 \qquad
  \om(H)\le
  \begin{cases}
     3\sigma_2(H)+3 &p=2,\\
     \sigma_p(H)+1&p>2 .
   \end{cases}
\]
\end{proposition}
\begin{proof}
Every image under a strong vertex- and edge-surjective map has a
primal vertex cover given by the image of one for $P$. A graph with
a cover of size $s$ has a decomposition with one bag per remaining
vertex containing that vertex and the cover. Thus
$d_p(H)\le\vc(P)$ by \eqref{eq:d}. Similarly a fractional
cover of such a set projects to a fractional cover of its image,
by summing weights on coincident edges. In a packed bramble the
members meeting this image have total weight bounded by that
cover cost. Those avoiding it are singletons on an independent set,
so have total weight at most one. This proves both odd-prime bounds.

At two we extend the matching algorithm of \cite{cdh} using an integer lift. Average the indicators of all minimum splitting
sets of $P$. Take the vertices of average at least $1/3$ as $D$.
Each three-vertex path has total average at least one, so $P-D$
is a matching with isolates. Also $|D|\le3s_2(H)$ and $D$ is
invariant under $\Aut(H)$. Alternatively, for the fractional
bound, average an optimum deletion and its optimum fractional
cover under $\Aut(H)$. Take the same threshold on deletion
probabilities. The new $D$ is again invariant and splitting,
and tripling the averaged edge weights covers $D$. Thus
$\rho_H^*(D)\le3\sigma_2(H)$. We use the two choices separately.

For any nonempty $U$ off $D$ its \emph{mask} is the family
\[
           M_U=\{A\subseteq D: U\cup A\in E(H)\}.
\]
It can contain the empty set. All nonempty traces off $D$ here
have size one or two. An isolated vertex of $P-D$ has a vertex
mask $M$, possibly empty. Each matched pair has an unordered pair
of endpoint masks $M,N$ and a nonempty pair mask $L$.

Fix an injection $\iota$ of $D$ into the host meeting all requirements
wholly in $D$. On the unused vertices let $a_i(M)$ assert that
$\{i\}\cup\iota(A)$ is a host edge for every $A\in M$, and define
$b_{ij}(L)$ similarly for the pair. Use variables $x_M$ and
$y_{\{M,N\},L}$ for the two types of components, using unordered
multisets for the endpoint masks. Let $m$ be the monomial of their
required multiplicities. Set
\[
 \begin{split}
 u_i&=1+\sum_M a_i(M)x_M,\\
 W_{ij}&=\sum_{\{M,N\},L} b_{ij}(L)y_{\{M,N\},L}
 \big(a_i(M)a_j(N)+\bk{M\ne N}a_i(N)a_j(M)\big).
 \end{split}
\]
Form the symmetric matrix $T$ with diagonal $u_i^2$ and off-diagonal
$W_{ij}$. Modulo two inverse permutations cancel in $\det T$ except
for involutions. The result is the square of the sum over matchings
of the product of the $W_{ij}$ on matched pairs and $u_i$ at
uncovered vertices. Equal endpoint masks give one orientation,
unequal ones give both. Thus the integer $[m^2]\det T$ lifts the
parity of literal extensions.

This integer is invariant under renaming by the group induced on
$D$ by $\Aut(H)$. That group acts freely on injections, and the
placements of $D$ associated to a given literal copy form one orbit.
Sum over placements and divide by the induced group order over the
integers. This counts extension parities once per orbit, even for
even group order.

To see the width, the matrix $T-I$ has entries of positive degree
wherever nonzero. Newton's identities express the desired coefficient
rationally by traces of its powers up to $\deg(m^2)$. In each product
of traces the summation indices lie on disjoint cycles of positions
with diagonal steps permitted. Their graph has treewidth at most
two. Add $D$ to every bag. Distinctness of the placed vertices,
exclusions of these images, and all hyperedge tests fit in the
resulting bags. Expand restrictions by inclusion--exclusion and
identify positions subject to equalities within a bag. Such an
identification preserves connectedness of their bag subtrees.
When interpreting a hyperedge test on a set of positions include
the required pairwise distinctness. A forced collision in an edge
gives zero, otherwise each term is a strong homomorphism count.
This gives a lift of width at most $|D|+2$ as required.

For the fractional bound keep all positive hyperedge tests in
this expansion. In each term contributing to $m^2$, every original
hyperedge wholly on $D$ is tested, and for every original edge
$e$ meeting a small component, some test includes all of $e\cap D$.
Indeed a factor using the corresponding variable carries its
entire mask, and every required type occurs. Diagonal decisions
and exclusions are imposed by equalities or inequalities, without
negating these tests. Thus the anchor positions $D$ still have
a fractional cover of cost at most $3\sigma_2(H)$ in each source.
Off $D$ the traces have treewidth at most two, by the same cycle
decompositions with $D$ removed. Apply \lem{lem:anchor} with
$w=3$.
\end{proof}

\subsection{A structural bound for powers of two}\label{sec:power-two}

The next result extends the bounds of \sect{sec:lift} to
higher powers. The odd-prime inequalities are independent of
the modulus. The issue at two is to handle the repeated components
left by a matching-split deletion.

Let $h(1)=2$ and $h(e)=16e+120$ for integers $e\ge2$.

\begin{theorem}\label{thm:precision-bounds}
For every simple hypergraph, every $e\ge1$ and every odd prime $p$,
\[
\begin{array}{ll}
 d_{2^e}(H)\le 3s_2(H)+h(e),&
 \omega_{2^e}(H)\le 3\sigma_2(H)+h(e)+1,\\
 d_{p^e}(H)\le s_p(H),&
 \omega_{p^e}(H)\le \sigma_p(H)+1 .
\end{array}
\]
The two odd-prime upper bounds also hold at every modulus with
the odd-prime deletion parameters.
\end{theorem}

By \prop{prop:upper} and its proof we need only consider $2^e$
with $e\ge2$. We use the matching approach of \cite{cdh},
expanding the sum over matchings into connected terms. The leaf
bound of Kleitman and West \cite{kw91} will control the powers
of two in these terms. For the fractional bound we must retain
enough positive hyperedge tests in the expansion.

\subsubsection{Divisibility of a connected term}
We show that connected terms of large treewidth vanish at the
requested precision even after division by their symmetry factors.
Let $C$ be a connected loopless multigraph with possible marks
at the vertices. A mark counts once in the positive degree $d_v$.
Edges count with multiplicity. Simple degree, paths and treewidth
ignore marks and multiplicity. Let $\Aut_I(C)$ act on vertices,
edges and marks preserving their kinds and all incidences. In
particular parallel edges can be permuted. Write
\[
           \theta(C)=\frac{\prod_v(d_v-1)!}{|\Aut_I(C)|}.
\]
The $2$-adic valuation on rationals subtracts the valuation of
the denominator.

\begin{lemma}\label{lem:theta}
For $e\ge1$, if $\tw(C)>16e+120$ then $\nu_2(\theta(C))\ge e$.
\end{lemma}
\begin{proof}
We first reduce any $C$ of width above two to an unmarked $B$
of minimum simple degree at least three, with the same width and
$\theta(C)/\theta(B)$ integral.

\paragraph{Pruning.}
First remove all marks simultaneously. Since an ordinary
neighbour remains at every vertex, the ratio of the two $\theta$
values is a product of the integers $\binom{d_v-1}{b_v}$,
where $b_v$ is the mark count, times a subgroup index. Indeed
the group fixing the underlying vertices and edges has order
$\prod_v b_v!$, and the induced group on the unmarked incidences
is a subgroup of their full automorphism group.

More generally, restrict
to an invariant vertex set inducing a connected graph on at
least two vertices. For each retained vertex $v$ first fix all
$b_v$ incident edges going outside the set in the kernel of this
restriction. The index divides $\prod_v b_v!$, paid for by
the same factorial ratios. Visit removed vertices from the
boundary outwards. A previously fixed incident edge with one
fixed end fixes its other end. At each new vertex the index of
fixing all remaining edges divides $(d_v-1)!$. This fixes
everything and proves integrality.

Prune all simple leaves simultaneously, and also prune the
interiors of maximal chains of simple degree-two vertices that
return to a common endpoint of simple degree at least three.
Reconsider the degrees after each operation. These invariant
prunings remove trees or cycles attached at one vertex. They
preserve width above two, since the removed parts can be restored
using bags of size at most three. A connected graph of width
above two has a vertex of simple degree at least three.

\paragraph{Chains with distinct ends.}
Once no pruning applies, compress all maximal chains between
vertices of simple degree at least three. Include direct edges.
Replace a chain $P$ of successive multiplicities $m_1,\ldots,m_l$
by a bundle of $c_P=\min_i m_i$ edges, adding multiplicities
at common endpoints. The underlying graph is a minor, and a
bag containing the endpoints permits restoring the chain with
bags of size three. The treewidth is unchanged. For each chain
\[
     \frac{c_P!\prod_{i<l}(m_i+m_{i+1}-1)!}{\prod_i m_i!}
            \in\mathbb Z .
\]
Cancel one minimum bundle and assign each other bundle to the
adjacent internal vertex one step towards this minimum.
The factorial assigned there is divisible by the bundle factorial.

The old vertex group restricts into the new one. Its kernel can
only permute chains between the same endpoints with identical
multiplicity lists read from a fixed end. A reversal cannot fix
two distinct endpoints. For an endpoint pair let $n_\tau$ count
chains of list $\tau$ and $M=\sum_P c_P$. The remaining ratio
\[
            \frac{M!}{\prod_P c_P!\prod_\tau n_\tau!}
\]
is integral by grouping labelled objects in bundles of the
specified types, unordered within a type. This accounts for
the kernel as well as the edge permutations. The retained
degrees did not increase. Thus the whole $\theta$ ratio is
integral. Each nontrivial operation reduces the number of
vertices and repeating gives $B$.

\paragraph{Paying for symmetries of $B$.}
Put $n=|V(B)|$ and let $\delta$ be its minimum degree including
multiplicity. Begin at a vertex of degree $\delta$ and take
an order with connected prefixes. If $r_i$ counts edges at $v_i$
towards earlier vertices, then
\[
   \nu_2(\theta(B))\ge
      -\log_2(n\delta)+\sum_{i>1}\left\lfloor
                                      \frac{r_i-1}{2}\right\rfloor .
\]
Fixing the first vertex costs index at most $n$, then fixing
its edges costs an index dividing $\delta!$. At each subsequent
vertex the edges towards earlier vertices have already been fixed.
The index of fixing the rest divides $(d_{v_i}-r_i)!$. At least
$\lfloor(r_i-1)/2\rfloor$ of the consecutive factors left in the
numerator are even.

If $\delta\ge8$, the sum is at least
$(|E(B)|-2(n-1))/2\ge n(\delta-4)/4+1$. The last bound minus
$\log_2\delta$ is increasing for $\delta\ge8$. If $\delta<8$,
choose a spanning tree with at least $n/4+2$ leaves \cite{kw91}.
After the first vertex take the remaining internal vertices
in connected order, then the remaining leaves in random order.
Each of these leaves already has its tree neighbour present
and has two other distinct simple neighbours. Both precede it
with probability at least $1/3$. Thus some order gives a sum
at least $n/12$. In either case
\[
                    \nu_2(\theta(B))\ge n/12-\log_2(8n).
\]
For $n\ge16e+120$ this is at least $e$. The bound increases in
$n$ there, and at $n=16e+120$ its excess over $e$ is positive
at $e=1$ and increasing. This proves the lemma.
\end{proof}

\subsubsection{Integer weights on singletons and pairs}
Expanding the matching sum into connected terms lets us apply
the divisibility bound even when components repeat.
On a set $X$ take singleton polynomials $a_i$ and symmetric pair
polynomials $W_{ij}$ with $W_{ii}=0$, all integral with zero
constant term. The matching sum
\[
  Z_*=\sum_{M\text{ matching on } X}
            \prod_{ij\in M}W_{ij}\prod_{i\notin V(M)}(1+a_i)
\]
has the formal expansion
\begin{equation}\label{eq:cluster}
 Z_*=\exp\left(\sum_{C\ {\rm connected}}
 (-1)^{\sum_v(d_v-1)}\theta(C)
       \sum_{\phi:V(C)\to X}
          \prod_v a_{\phi(v)}^{b_v}
          \prod_{uv\in E(C)}W_{\phi(u)\phi(v)}\right)
\end{equation}
where $b_v$ is the mark count and the outer sum uses isomorphism
types. Indeed, take $i$ ordered singleton slots and $j$ ordered
pairs of slots with ordered ends. Count injective assignments and
divide by $i!j!2^j$. Partition inversion on the slots groups them
into vertices with signed weights $(-1)^{d_v-1}(d_v-1)!$.
A singleton becomes a mark and a pair an edge. Loops vanish.
The slot group acts transitively on the partitions yielding a
fixed incidence type, with stabilizer $\Aut_I(C)$. Identical
connected components bring one further factorial denominator
per multiplicity, giving the exponential. Each bounded degree
requires only finitely many terms.

For $e\ge2$ retain only connected $C$ of width $\le h(e)$ in
the exponent, obtaining $Z_{\le h}$. The dropped sum $R$ has
coefficients in $2^e\Zloc$ by \lem{lem:theta}, where $\Zloc$
is the ring of rationals with odd denominator. As
$\nu_2(j!)\le j-1$ for $j\ge1$, the series $\exp(-R)$ is one
modulo $2^e$ in this ring. Therefore
\[
                 Z_{\le h}=Z_* \exp(-R)\equiv Z_*\pmod {2^e}.
\]
This handles powers of two in denominators due to repeated
components even though the retained connected sum itself may
have nonintegral coefficients.

\subsubsection{Hyperedge masks}
To recover copies from the truncated matching sum, we encode the
edges meeting the deletion set in the matching weights.
Reuse the invariant splitting set from \sect{sec:lift}, writing
it as $D_0$. Take $|D_0|\le3s_2$ for the treewidth bound or
$\rho_H^*(D_0)\le3\sigma_2$ for the fractional bound.
For each injection $\iota$ of $D_0$ preserving all edges within it,
let $X$ be the unused host vertices. Use the same masks and type
variables as in \sect{sec:lift}, writing $T_*$ for their prescribed
monomial. In the matching sum $Z_*$ put $a_i=u_i-1$ and use
the same $W_{ij}$. Thus $a_i$ chooses a singleton and $W_{ij}$
chooses a decorated pair.
The coefficient $[T_*]Z_*$ counts literal extensions of the
placement. In particular equal endpoint masks give one orientation.
Unequal masks give different literal edge sets. Both this coefficient
and $[T_*] Z_{\le h}$ are invariant over the rationals under
precomposition by the group $\Lambda$ induced on $D_0$ by $\Aut(H)$,
by renaming the masks. The group acts freely on injections and
the placements for a given literal copy form exactly one orbit.
Thus
\[
         \frac1{|\Lambda|}\sum_\iota [T_*] Z_{\le h}
\]
takes values in $\Zloc$ and gives the desired residue. The
average is a sum over one placement per orbit, so an even
denominator here costs no precision.

Expand the coefficient by \eqref{eq:cluster}. For each resulting
product of connected terms use a decomposition of their disjoint
union with bags of size at most $h(e)+1$, adjoining $D_0$ to
every bag. The empty union uses one bag. All inequalities between
anchors, exclusions of anchor values, and positive edge requirements
fit into bags. Expand inequalities by inclusion--exclusion. Identifying
positions in a common bag preserves connectedness of their bag
subtrees. Repeated positive tests collapse, and an identification
within a required edge gives zero. This yields a rational combination
of strong homomorphism counts with primal width $\le |D_0|+h(e)$.

For the fractional choice retain \emph{every} positive test.
An edge wholly on $D_0$ is tested directly. For every other edge
some mask in a factor of $T_*$ tests an edge containing the image
of all its anchor vertices. Assign the corresponding covering
weight to one such test. This covers the images of $D_0$ at the
same cost. The trace off those images still has bags of size at
most $h(e)+1$. To obtain an integer-valued lift, multiply the
combination by a common odd multiple of the odd parts of its
coefficient denominators. Its values are then both dyadic
rationals and in $\Zloc$, hence integers. Multiply once more by
an integer inverse of that odd multiplier modulo $2^e$. Apply
\eqref{eq:d} and \lem{lem:anchor} to these two lifts. This proves
\thm{thm:precision-bounds}. \hfill$\square$

\paragraph{A list bound at every rank.}
In the list model the upper exponent is at most
$3\sigma_p(H)+O_A(1)$ for $p=2$ in the matching-split case
and $p=3$ in the vertex-cover case. Use the fractional choice
of invariant set from \sect{sec:power-two}, with threshold $1/2$
and factor two for a vertex cover. Keep only placements on the
set $D_0$ that extend on each individual pattern edge to a
listed host edge. There are at most
$(k!n)^{\rho_H^*(D_0)}$ such placements, by the fractional cover
bound of Grohe and Marx in the form of \cite[Lemma 2]{modsub-agm}.
Indeed for a uniform
random such placement, write its entropy as a sum of conditional
entropies in a fixed order. The entropy on any edge intersection
is at least the sum of those terms there, by conditioning on
fewer variables, and is at most $\log(k!n)$. The same holds for
singleton guards. Multiply by fractional covering weights and sum.
Exponentiating proves the claim. The filtering involves only the
fixed edge list and no input weights.

\subsection{What the second digit detects on nine vertices}\label{sec:design}
Two hosts agree on all exact strong homomorphism counts from sources
of treewidth at most two. We show that the second digit of a copy
count distinguishes them at both $p=2$ and $p=3$.
Abbreviate $\{x,y,z\}$ by $xyz$. Take the two
three-uniform patterns
\[
           R=\{012,234,345\},\qquad P=\{014,124,234\}.
\]
\begin{center}
\begin{tikzpicture}[x=1.03cm,y=.95cm,
  vtx/.style={circle,fill=white,draw=ink,minimum size=13pt,
      inner sep=0pt,font=\scriptsize}]
\begin{scope}[shift={(-.4,.4)}]
\draw[draw=accent,fill=pale,thick] (.56,0) ellipse [x radius=1.04,y radius=.99];
\draw[draw=ink,fill=ink,fill opacity=.09,thick] (1.87,0) ellipse [x radius=1.07,y radius=1.03];
\draw[draw=warm,fill=warm,fill opacity=.1,thick] (3.17,0) ellipse [x radius=1.05,y radius=1];
\foreach \x/\y/\i in {0/.44/0,0/-.44/1,1.21/0/2,2.52/.44/3,2.52/-.44/4,3.8/0/5}
\node[vtx] at (\x,\y) {$\i$};
\node[ink] at (1.87,-1.47) {$R$};
\end{scope}
\begin{scope}[shift={(6.3,0)}]
\draw[draw=accent,fill=pale,thick,rounded corners=3pt]
  (-.94,-.49)--(1.50,-.49)--(2.1,1.8)--(1.34,1.8)--cycle;
\draw[draw=ink,fill=ink,fill opacity=.09,thick,rounded corners=3pt]
  (.68,-.46)--(2.68,-.46)--(2,1.88)--(1.36,1.88)--cycle;
\draw[draw=warm,fill=warm,fill opacity=.1,thick,rounded corners=3pt]
  (1.86,-.49)--(4.30,-.49)--(2.02,1.8)--(1.26,1.8)--cycle;
\foreach \i in {0,...,3}\node[vtx] at (1.12*\i,0) {$\i$};
\node[vtx] at (1.68,1.32) {$4$};
\node[ink] at (1.68,-1.07) {$P$};
\end{scope}
\end{tikzpicture}
\end{center}

Label the points $(i,j)$ of $\F_3^2$ by $3i+j$. Take the twelve
affine lines and also their images under the permutation with
image list $(7,0,4,1,5,8,2,3,6)$. The two lists are disjoint.
Call their union $G_0$. Obtain $G_1$ by a Pasch trade \cite[Section 1]{pasch},
\[
   \{048,057,345,378\}\quad\longmapsto\quad
   \{045,078,348,357\}.
\]
Both hosts have 24 triples, vertex degree eight and pair codegree
two throughout. Write $T$ for the sum of the numbers of triangles
in all vertex links. This is zero on $G_0$ since each link is
the union of two disjoint matchings. On $G_1$ the only one has
centre 3 and outer vertices $1,4,8$, by checking the nine links.
The actual copy counts are
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrcc@{}}
\toprule
Pattern & $G_0$ & $G_1$ & First digit & Two digits\\
\midrule
$R$ & 216 & 222 & $0,0\bmod 2$ & $0,2\bmod 4$\\
$P$ & 72 & 69 & $0,0\bmod 3$ & $0,6\bmod 9$\\
\bottomrule
\end{tabular}
\end{center}
To count $P$, count four-vertex paths in the links. Each link
is two-regular, so each of its edges gives one path with that
middle edge unless it is in a triangle. This gives $72-3T$.
For $R$, choose its middle triple $B$ and its last triple $C$
meeting in two vertices. There are $24\cdot3=72$ choices.
Write $B=\{c,x,y\}$, $C=\{f,x,y\}$. The first triple must
contain $c$ and avoid $C$. By inclusion--exclusion there are
$8-3\cdot2+1=3$ choices plus the indicators of $cfx$ and $cfy$.
Summed over the ordered pairs, these indicators give $6T$.
Each link triangle supplies an ordered pair of its three triples
and the remaining triple supplies the indicator. Thus the answer
is $216+6T$.

Both hosts agree on \emph{all} exact strong counts from sources
of primal treewidth at most two. A nontriple edge gives zero.
Otherwise use a width-two elimination order. Each eliminated
vertex has at most two remaining neighbours including fill.
Its message depends only on equality of those neighbours.
Indeed an outstanding triple gives exactly two choices if they
are distinct, zero otherwise, and earlier factors then see only
distinctness. Without such a triple the number of choices of
each equality type is determined by the order nine. This
induction proves agreement. In \sect{sec:information} we identify
the exact information cutoffs for general patterns.

\Needspace{10\baselineskip}
\subsection{How many digits do small sources determine?}\label{sec:information}
A gcd of orbit coefficients tells us exactly which digits the
bounded-width counts determine, generalizing the preceding example.
For exact counts on graphs, Arvind et al.\ \cite[Corollary 3.3 and Theorem 3.5]{sparse-arvind}
bound the Weisfeiler--Leman dimension by the maximum treewidth
of an image and classify cycles and paths at dimension two.
Neuen \cite[Theorem 3]{sparse-neuen} proves the converse bound. For related support methods see
\cite[Lemma 4]{modsub-seppelt} and \cite[Lemma 3.6]{cdm}.
We give an integer lattice identity that also controls the
test for a zero residue.

Write $G\sim_w G'$ for equality of all exact strong counts from
hypergraphs of primal treewidth at most $w$. Set
\[
      g_w(H)=\gcd\{ |c_H(F)|:\tw(F)>w\},
\]
using zero for an empty gcd. Take $\nu_p(0)=\infty$ in this section.
\begin{theorem}\label{thm:gcd}
For every $w\ge0$,
\[
  \gcd_{G\sim_w G'}|\Sub(H,G)-\Sub(H,G')|=g_w(H).
\]
Thus the largest divisor of $m$ whose residue is determined is
$\gcd(m,g_w(H))$. At $p^a$ exactly $\min(a,\nu_p(g_w(H)))$
initial digits are determined. The least nonnegative treewidth
threshold determining the residue modulo $m$ is $d_m(H)$ from
\eqref{eq:d}. The least threshold for deciding if this residue
is zero is the same.
\end{theorem}

Consequently $d_m(H)+1$ is the least positive number of counting
logic variables whose equivalence suffices, for either task.
Use the finite vocabulary of edge sizes of $H$, with all
orderings of each edge in its symmetric irreflexive relation.
By \cite[Theorem 21]{djr}, equivalence with $w+1$ variables
means agreement of homomorphism counts from all relational
structures of treewidth at most $w$. A tuple repeating a vertex
gives zero. Otherwise suppress orders and duplicates, obtaining
the strong count with the same primal graph. The proofs below
work in this vocabulary since images and the hosts constructed
for witnesses use just the permitted sizes.

\begin{corollary}[Graphs]\label{cor:wl}
For simple graphs the least $w$ such that $w$-WL equivalent
hosts agree on $\Sub(H,\cdot)\bmod m$ is $d_m(H)$. The same
holds for the zero test. We use ordinary colour refinement
for $w=1$ and equality of orders for $w=0$.
\end{corollary}
\begin{proof}
Dell, Grohe and Rattan \cite[Theorem 3]{modsub-dgr} characterize
$w$-WL equivalence by equality of the exact graph homomorphism
counts from graphs of treewidth at most $w$. At zero the
equivalence follows directly. Apply \thm{thm:gcd} with just
the binary edge relation, or use the order alone for an
edgeless pattern.
\end{proof}

\subsubsection{Two incidence charges and an integral lattice}
To rule out further digits, we use two charges to vary the
high-width orbit counts while preserving all low-width counts.
Fix an order cutoff $k$. Use all types through $k$ as coordinates
of the vector $\mathbf o(G)=(O_A(G))_A$.
\begin{lemma}\label{lem:lattice}
The integer span of $\mathbf o(G)-\mathbf o(G')$ over $G\sim_w G'$
is precisely the lattice of vectors vanishing on all coordinates
of treewidth $\le w$. On the connected coordinates alone, each
such vector is the actual difference of one pair of equivalent
hosts.
\end{lemma}
\begin{proof}
The zero conditions hold by Burnside and cyclic projection.
For $F$ of width above $w$ with connected components $F_1,\ldots,F_s$,
choose a prime $q>k$. For each component with an edge take the two
ordinary incidence hosts $T_j^0,T_j^1$ from the charge equations
on $F_j$, without reserving any root, with one initial value per
part. For an isolated vertex take one vertex and the empty host.
Consider
\[
 v_F(q)=\sum_{\varepsilon\in\{0,1\}^s}
     (-1)^{\sum_j\varepsilon_j}
          \mathbf o\left(\bigsqcup_{j=1}^s T_j^{\varepsilon_j}\right).
\]
Pair the summands along an index with $\tw(F_j)>w$. The two
hosts there agree on all required strong counts, by the
incidence argument. Any differing connected strong count would
give a conserving projection to $F_j$ and hence treewidth above
$w$. Adding a common summand preserves agreement on connected
sources, and then on disjoint unions by multiplication.

For each $F_j$ with edges, a differing connected orbit count from
a source of order through $|V(F_j)|$ forces a Burnside quotient
covering every part and every index. Thus the source is $F_j$,
the permutation is the identity and the difference is
$q^{\sum_{e\in E(F_j)}|e|-|V(F_j)|-|E(F_j)|+1}$. This includes
a singleton with its unary edge. The isolated-vertex case gives
one at that vertex. For a disconnected source the orbit identity
on disjoint host sums assigns a submultiset of the source components
to each summand. In the alternating sum each slot must have a
difference and so must use at least $|V(F_j)|$ vertices. At
equality the only possibility in that slot is $F_j$. There is
no ordering factor for repeated components. Thus through order
$|V(F)|$ the vector $v_F(q)$ is zero except at $F$, where it is
a power of $q$.

Choose two distinct primes above $k$. The two leading entries
are coprime. An integer combination gives a one there, and
descending induction on order removes all higher entries since
the low-width entries are already zero. This proves the lattice
assertion. On connected coordinates disjoint union is additive.
Reversing pairs for negative coefficients and taking disjoint
unions realizes the asserted differences exactly.
\end{proof}

\begin{proof}[Proof of \thm{thm:gcd}]
Apply the integral row $c_H$ to \lem{lem:lattice} for $k=|V(H)|$.
This gives the gcd and all the residue assertions. For the zero
test suppose $d_m(H)>w$. There is a relevant connected $F$ of
treewidth above $w$ in the component ring modulo $m$. Take an
equivalent pair with difference one on this connected coordinate
and zero on all other connected coordinates through $k$. By
\eqref{eq:product} the quotient of their profiles is $U_F\ne1$.
Append to both hosts enough copies of the second to put the
profiles at $U_F$ and $1$, using the common unit exponent. Choose
a monomial of $U_F-1$ of greatest weight, then greatest edge count.
Append its complementary components to both hosts. The counts
are now nonzero and zero modulo $m$ by the padding argument, while
equivalence is preserved. The converse follows from determining
the full residue.
\end{proof}

\clearpage
\subsection{Two short cycles}\label{sec:short-cycles}
We use the gcd criterion to settle the remaining moduli for
cycles of lengths eight and nine under $2$-WL. Werby
\cite[Theorems 1.1--1.3 and discussion after Theorem 1.1]{werby}
classifies cycle and path parity and proves failure at every
modulus $m\ge2$ for cycles of length at least ten.

\begin{corollary}\label{cor:cycles}
For $m\ge2$, $2$-WL determines the number of copies of $C_8$
modulo $m$ exactly when $m$ divides $33$. For $C_9$ it does so
exactly when $m=2$. The same criteria apply to testing for zero.
\end{corollary}

\begin{proof}
Apply partition inversion as in \lem{lem:noloss}, allowing edges
to coincide. A partition of the indexed cycle positions into
independent sets gives a closed walk covering its quotient $F$.
Counting traversals with multiplicity gives an Eulerian multigraph.

If $\tw(F)>2$, at least four vertices have simple degree at least
three. Indeed, eliminating a vertex of degree at most two and joining
its neighbours never increases the remaining degrees. If this
emptied the graph, reversing the steps would give width at most two.
Those four vertices each have even multidegree at least four.
At length eight this forces $K_4$ with a perfect matching doubled.
At length nine on four vertices the three extra traversals of $K_4$
form a star by parity. With five vertices suppress the vertex of
multidegree two. A pendant excursion would leave just seven steps,
so its neighbours are distinct. Suppression preserves width above
two since a bag covering the new edge lets us restore the vertex
in a bag of size three. Thus we subdivided a traversal of the
length-eight multigraph. The simple result is either $K_4$ with
one edge subdivided ($S$) or $K_4$ with a two-edge path added
parallel to an edge ($T$).

Let $n_F$ count partitions giving $F$. The fibre sizes, half
the multidegrees, give their common partition weight $\mu$.
\[
\begin{array}{ccrrrr}
\toprule
j &F& n_F &\mu&|\Aut(F)|& c_{C_j}(F)\\
\midrule
8&K_4&22&1&24&33\\
9&K_4&78&-2&24&-208\\
9&S&99&1&4&22\\
9&T&99&1&4&22\\
\bottomrule
\end{array}
\]

To reproduce the first two counts, fix the doubled edges on four
named vertices. Let $R(x,M)$ count walks from $x$ back to vertex
$1$ using exactly the remaining multiset $M$. Set
$R(x,\varnothing)=\bk{x=1}$ and otherwise use
\[
 R(x,M)=\sum_{y:\,xy\in M}R(y,M-\{xy\}),
\]
once per distinct neighbour. Starting at $1$ gives $44$ with
a doubled matching and $156$ with a doubled star centred at $1$.
For the matching there are three choices and four starts.
For the star there are four centres, and the centre occupies
three of nine positions, so allowing all starts gives a factor
of three by cyclic symmetry. Divide by $4!$ to forget names.
For each of $S,T$ choose the new singleton position in nine ways,
then a length-eight partition on the remaining positions.
Exactly half have the prescribed kind of traversal at that gap
by rotation, giving $9\cdot22/2=99$.

By \eqref{eq:quot}, lower widths cannot contribute on converting
to orbits. A proper cyclic quotient of $K_4,S,T$ of width above two
would have to be $K_4$ from a swap of nonadjacent twins. The only
such swap, in $S$, leaves a pendant vertex. Thus \eqref{eq:burn}
gives $c_{C_j}(F)=n_F\mu|\Aut(F)|/(2j)$. The gcds are $33$ and $2$.
Apply \thm{thm:gcd} and \cor{cor:wl}.
\end{proof}

\finishnote

@misc{euclid,
  author = {{OpenAI}},
  title = {{Euclidean geometry in the asymptotic spectrum of tensors}},
  year = {2026},
  url = {https://github.com/openai/math/blob/92b516ef8e2abf66c3db7aa31438d3010bc7956f/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}
}

@misc{anthropic,
  author = {{Claude (Anthropic)}},
  title = {{VP} \(\ne\) {VNP} over every field},
  year = {2026},
  url = {https://github.com/anthropics/formal-math/blob/918c8e2778aee18b0283dc5a33ed39ab3cd63a96/vp-vnp/paper.pdf},
  note = {\href{https://github.com/anthropics/formal-math/tree/918c8e2778aee18b0283dc5a33ed39ab3cd63a96/vp-vnp/Paper}{Formalization}}
}

@inproceedings{cdm,
  author = {Radu Curticapean and Holger Dell and D{\'a}niel Marx},
  title = {Homomorphisms are a good basis for counting small subgraphs},
  booktitle = {Proceedings of the 49th Annual ACM SIGACT Symposium on Theory of Computing (STOC 2017)},
  pages = {210--223},
  year = {2017},
  eprint = {1705.01595},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1705.01595}
}

@inproceedings{cdh,
  author = {R. Curticapean and H. Dell and T. Husfeldt},
  title = {{Modular counting of subgraphs: Matchings, matching-splittable graphs, and paths}},
  booktitle = {European Symposium on Algorithms (ESA)},
  year = {2021},
  url = {https://arxiv.org/abs/2107.00629}
}

@inproceedings{cm,
  author = {Radu Curticapean and D{\'a}niel Marx},
  title = {Complexity of Counting Subgraphs: Only the Boundedness of the Vertex-Cover Number Counts},
  booktitle = {55th Annual IEEE Symposium on Foundations of Computer Science (FOCS 2014)},
  year = {2014}, pages = {130--139},
  url = {https://arxiv.org/abs/1407.2929}
}

@misc{friedman,
  author = {J. Friedman},
  title = {{A proof of Alon's second eigenvalue conjecture and related problems}},
  year = {2004},
  url = {https://arxiv.org/abs/cs/0405020}
}

@article{fractures,
  author = {N. Peyerimhoff and M. Roth and J. Schmitt and J. Stix and A. Vdovina and P. Wellnitz},
  title = {{Parameterized counting and Cayley graph expanders}},
  journal = {SIAM Journal on Discrete Mathematics},
  volume = {37},
  year = {2023},
  pages = {405--486},
  url = {https://pure.mpg.de/rest/items/item_3510341_3/component/file_3516237/content}
}

@article{iwata-matching-pfaffian,
  author = {Satoru Iwata},
  title = {A {Pfaffian} formula for matching polynomials of outerplanar graphs},
  journal = {Optimization Methods and Software},
  volume = {36},
  pages = {332--336},
  year = {2021},
  url = {https://doi.org/10.1080/10556788.2020.1769620}
}

@inproceedings{sparse-neuen, author={Daniel Neuen}, title={Homomorphism-Distinguishing Closedness for Graphs of Bounded Tree-Width}, booktitle={STACS}, pages={53:1--53:12}, year={2024}, url={https://doi.org/10.4230/LIPIcs.STACS.2024.53}}

@article{sparse-bramble,author={Paul D. Seymour and Robin Thomas},title={Graph searching and a min-max theorem for tree-width},journal={Journal of Combinatorial Theory, Series B},volume={58},year={1993},pages={22--33},url={https://thomas.math.gatech.edu/PAP/search.pdf}}

@article{sparse-arvind,author={V. Arvind and Frank Fuhlbr{\"u}ck and Johannes K{\"o}bler and Oleg Verbitsky},title={On {Weisfeiler--Leman} invariance: Subgraph counts and related graph properties},journal={Journal of Computer and System Sciences},volume={113},year={2020},pages={42--59},url={https://arxiv.org/abs/1811.04801}}

@article{modsub-gr,
  author = {Leslie Ann Goldberg and Marc Roth},
  title = {{Parameterised and Fine-Grained Subgraph Counting, Modulo 2}},
  journal = {Algorithmica},
  volume = {86},
  pages = {944--1005},
  year = {2024},
  eprint = {2301.01696},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2301.01696}
}

@article{modsub-cfi,
  author = {Jin-Yi Cai and Martin F{\"u}rer and Neil Immerman},
  title = {An optimal lower bound on the number of variables for graph identification},
  journal = {Combinatorica},
  volume = {12},
  pages = {389--410},
  year = {1992},
  url = {https://doi.org/10.1007/BF01305232}
}

@misc{modsub-roberson,
  author = {David E. Roberson},
  title = {Oddomorphisms and homomorphism indistinguishability over graphs of bounded degree},
  howpublished = {arXiv:2206.10321},
  year = {2022},
  url = {https://arxiv.org/abs/2206.10321}
}

@inproceedings{modsub-cfi-count,
  author = {Radu Curticapean},
  title = {{Count on CFI graphs for \#P-hardness}},
  booktitle = {Proceedings of the 2024 Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
  year = {2024}, pages = {1854--1871},
  eprint = {2305.04767},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2305.04767}
}

@inproceedings{modsub-dgr,
  author = {Holger Dell and Martin Grohe and Gaurav Rattan},
  title = {{Lov{\'a}sz Meets Weisfeiler and Leman}},
  booktitle = {45th International Colloquium on Automata, Languages, and Programming (ICALP)},
  year = {2018},
  pages = {40:1--40:14},
  url = {https://doi.org/10.4230/LIPIcs.ICALP.2018.40}
}

@inproceedings{modsub-seppelt,
  author = {Tim Seppelt},
  title = {{Logical Equivalences, Homomorphism Indistinguishability, and Forbidden Minors}},
  booktitle = {48th International Symposium on Mathematical Foundations of Computer Science (MFCS)},
  pages = {82:1--82:15},
  year = {2023},
  url = {https://doi.org/10.4230/LIPIcs.MFCS.2023.82}
}

@misc{bbdrw,
  author={Marco Bressan and Julian Christoph Brinkmann and Holger Dell and Marc Roth and Philip Wellnitz},
  title={{The Parametrised Complexity of Counting Small Sub-Hypergraphs}},
  howpublished={SODA 2026, full version arXiv:2506.14081v3},
  year={2026}, url={https://arxiv.org/abs/2506.14081v3}
}

@article{beigel-gill,
 author={Richard Beigel and John Gill},
 title={Counting classes: thresholds, parity, mods, and fewness},
 journal={Theoretical Computer Science},
 volume={103}, number={1}, pages={3--23}, year={1992},
 url={https://doi.org/10.1016/0304-3975(92)90084-S}
}

@misc{bg,
  author={Karl Bringmann and Egor Gorbachev},
  title={{Separations Between Submodular-Like Graph Widths}},
  howpublished={arXiv:2611.17307}, year={2026}, url={https://arxiv.org/abs/2611.17307}
}

@misc{djr,
  author={Anuj Dawar and Tom{\'a}{\v s} Jakl and Luca Reggio},
  title={{Lov{\'a}sz-Type Theorems and Game Comonads}},
  howpublished={LICS 2021, full version arXiv:2105.03274},
  year={2021}, url={https://arxiv.org/abs/2105.03274}
}

@misc{fkz,
  author={Austen Z. Fan and Paraschos Koutris and Hangdong Zhao},
  title={{The Fine-Grained Complexity of Boolean Conjunctive Queries and Sum-Product Problems}},
  howpublished={arXiv:2304.14557v2}, year={2023}, url={https://arxiv.org/abs/2304.14557v2}
}

@misc{hesselholt-witt,
 author={Lars Hesselholt},title={{Lecture notes on Witt vectors}},
 howpublished={Lecture notes, Proposition 14},
 url={https://math.mit.edu/~larsh/papers/s03/wittsurvey.pdf}
}

@inproceedings{jr,
  author={Manas R. Joglekar and Christopher M. R{\'e}},
  title={{It's All a Matter of Degree: Using Degree Information to Optimize Multiway Joins}},
  booktitle={ICDT}, year={2016}, pages={11:1--11:17},
  url={https://doi.org/10.4230/LIPIcs.ICDT.2016.11}
}

@article{kw91,
 author={Daniel J. Kleitman and Douglas B. West},
 title={Spanning trees with many leaves}, journal={SIAM Journal on Discrete Mathematics},
 volume={4}, number={1}, pages={99--106}, year={1991},
 url={https://www.dwest.web.illinois.edu/pubs/manyleaf.pdf}
}

@misc{lanzinger,
  author={Matthias Lanzinger},
  title={{FPT iff PTIME for Homomorphism Problems on Sparse-Incidence and Bounded-Independence Patterns}},
  howpublished={arXiv:2609.21840v2}, year={2026}, url={https://arxiv.org/abs/2609.21840v2}
}

@article{marx,
  author={D{\'a}niel Marx},
  title={Tractable hypergraph properties for constraint satisfaction and conjunctive queries},
  journal={Journal of the ACM}, volume={60}, number={6}, pages={42:1--42:51},
  year={2013}, url={https://arxiv.org/abs/0911.0801}
}

@misc{modsub-agm,
  author = {Albert Atserias and Martin Grohe and D{\'a}niel Marx},
  title = {Size bounds and query plans for relational joins},
  year = {2017}, eprint = {1711.03860}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1711.03860}
}

@misc{modsub-atg,
  author = {{OpenAI}},
  title = {{Arithmetic tensor geometry}},
  year = {2026},
  url = {https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}
}

@misc{sharp,
  author={Mahmoud {Abo Khamis} and Ryan R. Curtin and Benjamin Moseley and Hung Q. Ngo and XuanLong Nguyen and Dan Olteanu and Maximilian Schleich},
  title={{Functional Aggregate Queries with Additive Inequalities}},
  howpublished={arXiv:1812.09526v4}, year={2020}, url={https://arxiv.org/abs/1812.09526v4}
}

@article{lieb68,
 author={Elliott H. Lieb}, title={A theorem on {Pfaffians}},
 journal={Journal of Combinatorial Theory}, volume={5}, number={3},
 pages={313--319}, year={1968}, url={https://doi.org/10.1016/S0021-9800(68)80078-X}
}

@article{gjl,
 author={Alessandro Giuliani and Ian Jauslin and Elliott H. Lieb},
 title={A {Pfaffian} formula for monomer--dimer partition functions},
 journal={Journal of Statistical Physics}, volume={163}, number={2},
 pages={211--238}, year={2016}, url={https://arxiv.org/abs/1510.05027}
}

@misc{werby,
 author={Timothy Werby},
 title={The parity of the number of {$L$}-cycles, {$L\ge 3$}, is determined by the
  2-dimensional {Weisfeiler--Leman} test exactly for {$L\in\{3,4,5,6,7,9\}$}},
 howpublished={Hexagon 2612.02863v3}, year={2026},
 url={https://hexagonmath.org/2612.02863v3}
}

@article{pasch,
 author={M. J. Grannell and G. J. Lovegrove},
 title={Identical twin {Steiner} triple systems},
 journal={Australasian Journal of Combinatorics}, volume={66}, number={1}, pages={130--141}, year={2016},
 url={https://grannell.net/Papers/twins.pdf}
}
\end{document}